\documentclass[11pt,a4paper,abstract=true,headinclude=true,
  headings=normal,numbers=noenddot,bibliography=totoc]{scrartcl}
\areaset{161mm}{248mm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem}
\usepackage{microtype}
\usepackage[automark,headsepline=.3pt]{scrlayer-scrpage}
\usepackage{xcolor}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{link}{HTML}{185969}
\hypersetup{colorlinks=true,allcolors=link,pdfdisplaydoctitle=true,
  pdftitle={Relative and Additive Resource Augmentation for n-Fold Integer Programs},
  pdfsubject={Parameterized algorithms and lower bounds for block-structured integer programming},
  bookmarksnumbered=true,bookmarksdepth=2}
\clearpairofpagestyles
\automark{section}
\ihead{\headmark}
\ohead{\pagemark}
\setkomafont{pageheadfoot}{\normalfont\small}
\setkomafont{pagenumber}{\normalfont\small}
\setkomafont{title}{\normalfont\LARGE\bfseries}
\setkomafont{captionlabel}{\bfseries}
\setkomafont{caption}{\small}
\setcapindent{0pt}
\setlist{leftmargin=1.8em,topsep=4pt,itemsep=3pt,parsep=0pt}
\allowdisplaybreaks[1]
\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\mx}[1]{\lVert #1\rVert_{\max}}
\newcommand{\rel}{\mathrel{\diamond}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}{Example}[section]

\title{Relative and Additive Resource\\
       Augmentation for \texorpdfstring{$n$}{n}-Fold Integer Programs}
\author{%
  Hua Chen\thanks{School of Mathematical Sciences, Zhejiang University of Technology, chenhua\_by@zju.edu.cn, \url{https://orcid.org/0000-0002-2315-5254}}
  \and
  Lin Chen\thanks{College of Computer Science and Technology, Zhejiang University, chenlin198662@gmail.com, \url{https://orcid.org/0000-0003-3909-4916}}
  \and
  Klaus Jansen\thanks{Kiel University, kj@informatik.uni-kiel.de, \url{https://orcid.org/0000-0001-8358-6796}}
  \and
  Björn Schumacher\thanks{Kiel University, bsch@informatik.uni-kiel.de, \url{https://orcid.org/0009-0002-2448-4794}}
  \and
  Guochuan Zhang\thanks{College of Computer Science and Technology, Zhejiang University, zgc@zju.edu.cn, \url{https://orcid.org/0000-0003-1947-7872}}
}
\date{}
\begin{document}
\maketitle
\vspace{-4em}

\begin{abstract}
An $n$-fold integer program has $r$ rows coupling its blocks of variables
and at most $s$ local rows in each block. We ask which rows can remain
exact when the objective value must be at least as good as the exact
optimum. For relative error $\eps$ we require nonnegative coefficients
and bounds only in the rows that may be relaxed. Relaxing all rows
gives a deterministic algorithm in time
$(2/\eps)^{O(r+s)}N^{O(1)}$, where $N$ is the binary input length.
At block width $t$ we can keep all local rows exact in time
$2^{O(t)}(2/\eps)^{O(r)}N^{O(1)}$.
For additive error we allow signed matrices and bound the violation
of each row by $\eps$ times its largest absolute coefficient.
If all rows may be relaxed, we obtain fixed-parameter algorithms in either
$(r,s,1/\eps)$ or $(r,t,1/\eps)$. Keeping local rows exact now gives
NP-hardness even at width three with both matrices common.
For either error measure, a common coupling matrix lets us keep
the coupling rows exact in time $f(t,1/\eps)N^{O(1)}$.
Unless $\mathrm{FPT}=\mathrm{W[1]}$, there is no
$2^{o(d\log d)}N^{O(1)}$ algorithm for additive error with
$d=r+s$, even at fixed accuracy with all rows relaxed and both
matrices common and zero-one. We obtain
simultaneous relative and additive guarantees for makespan and machine
covering on unrelated machines with few job types.
\end{abstract}

\section{Introduction}\label{sec:intro}

Suppose that a factory has to assign every job to a machine. Each machine
has a time budget. Increasing these budgets by five percent may be
acceptable, whereas leaving five percent of the jobs unassigned would
defeat the purpose of the schedule. There is also a choice of scale.
An hour of overtime on a machine with a long shift might be modest
relative to the shift, yet large compared with the processing time of
any single job. Which of these allowances is needed to find an
assignment as inexpensive as the best one meeting the original budgets?

We study this question for integer programs in which the variables
come in blocks. A block can describe the decisions on one machine.
The time budgets are then local to the blocks, while the equations
counting the jobs couple the blocks. Other applications reverse the roles.
A producer might have to respect the material supply at each of its
plants exactly, but be allowed a small shortfall in the total output.
We show that this reversal changes the parameter dependence and can
even change the complexity at constant dimensions.

\subsection{The model and the guarantee}

Consider the following generalized $n$-fold integer program
(cf.~\cite[Eq.~(5)]{EHK}).
\begin{align}
 \text{minimize or maximize}\quad &\sum_{i=1}^n c_i^T x_i
                         &&\tag{IP}\label{eq:main-ip}\\
 \text{subject to}\quad &b_0^-\le\sum_{i=1}^n D_i x_i\le b_0^+
                         &&\tag{D}\label{eq:main-D}\\
 &b_i^-\le A_i x_i\le b_i^+ &&(i=1,\ldots,n)\tag{A}\label{eq:main-A}\\
 &0\le x_i\le u_i,\quad x_i\in\Z^t &&(i=1,\ldots,n).\tag{B}\label{eq:main-B}
\end{align}
The $r$ \emph{coupling rows} in~\eqref{eq:main-D} use
$D_i\in\Q^{r\times t}$. The $s$ \emph{block rows}, also called
\emph{local rows}, in~\eqref{eq:main-A} use $A_i\in\Q^{s\times t}$.
The width is $t$. Shorter blocks and fewer rows can be accommodated
by fixed zero variables and redundant rows. A common coupling matrix
means $D_i=D$ for every $i$, so the coupling system depends only on
$\sum_i x_i$. Likewise a common block matrix means $A_i=A$.
Bounds and objective coefficients may still vary by block.

Each row has its own bounds. Omit infinite endpoints and discard
rows without a finite endpoint.
We write $v\rel b$ for one of $v\le b$, $v=b$ or $v\ge b$.
An equality counts as one row. The variable upper bounds are
nonnegative integers or $+\infty$. We also allow prescribed
nonnegative integer lower bounds in the algorithms. We call the product
of the variable intervals the \emph{box}. All finite data are rational.
The linear objective may have either sign in either optimization
direction.

\paragraph{Two measures of violation.}
Fix a rational $0<\eps<1$. In the main results we choose
$\eps_D,\eps_A\in\{0,\eps\}$ for the coupling and block rows,
respectively. In the refinements we can choose the tolerance for
each row separately. A row at tolerance zero
is \emph{protected}, meaning that it must hold exactly in its
original sense. Write $a^Tx$ for a row's left-hand side, including
all its blocks in the case of a coupling row. Set
\[
  \Delta_a=\|a\|_\infty,\qquad
  \Delta=\max_a\Delta_a=\max_i\{\mx{A_i},\mx{D_i}\},
\]
where $\mx M$ is the largest absolute entry, with value zero for an
empty matrix. At tolerance $\eta$ the admissible row is
\begin{equation}\label{eq:tolerance}
 b^- - \eta\,\sigma(a,b^-)\ \le\ a^Tx\ \le\
 b^+ + \eta\,\sigma(a,b^+).
\end{equation}
Only finite endpoints occur in this formula. We use three scales.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Error measure & $\sigma(a,b)$ & Assumptions on relaxed rows\\
\midrule
Relative & $b$ & Nonnegative coefficients and bounds\\
Additive & $\Delta$ & Arbitrary signs\\
Row-wise additive & $\Delta_a$ & Arbitrary signs\\
\bottomrule
\end{tabular}
\end{center}
These sign assumptions apply to relaxed rows unless stated otherwise.
At tolerance zero the original bounds apply, so the coefficients
and finite bounds of a protected row may have either sign.
The additive algorithms give
the stronger row-wise guarantee, so they also apply with the global
scale $\Delta$. Our additive hardness proofs allow the larger global
scale. This distinction matters because increasing a coefficient
in another row can increase $\Delta$ without changing $\Delta_a$.
For an equation the respective tests are $|a^Tx-b|\le\eta b$
and $|a^Tx-b|\le\eta\Delta_a$ in the relative and row-wise models.

\paragraph{No objective loss.}
Integrality and the box are always exact. When the original instance is
feasible with finite optimum $\OPT$, the algorithm must return a point
satisfying the permitted row bounds, of cost at most $\OPT$ for
minimization or profit at least $\OPT$ for maximization. The relaxed
point may improve on $\OPT$. With zero objective this gives a feasibility
test. It returns an admissible point or correctly reports that the exact
system is infeasible. Either answer is allowed if the exact system is
infeasible but the relaxed system has a solution. We make no claim
about detecting an unbounded objective.

\begin{example}\label{ex:scales}
Choose binary $x_i,y_i$ with $x_i+y_i=1$ for $i=1,2$ and maximize
$7x_1+4x_2$ subject to $5x_1+2x_2\le6$. The exact optimum is seven.
At $\eps=1/6$, relative error permits the load seven and profit eleven.
The additive allowance is only $5/6$, so the integral load still cannot
exceed six. In the other direction, the equation $x+10y=1$ admits
$(0,0)$ at the same additive tolerance, even with row-wise scaling.
Relative error forces equality. Thus neither scale dominates the other.
\end{example}

\paragraph{Running time.}
The blocks are listed explicitly. Write $N$ for the total binary input
length, including the tolerance, and $d=r+s$. We count bit operations.
In $f(k)N^{O(1)}$ the function is computable and the exponent of $N$
is absolute. We call such a running time fixed-parameter tractable
(FPT) in $k$. The letter $f$ can denote different functions at
different occurrences. Our algorithms are deterministic. All lower
bounds use effective little-$o$ notation as specified in
Section~\ref{sec:accuracy-lower}.

\subsection{Previous work}

Exact algorithms for $n$-fold integer programming commonly use the
row counts and the largest absolute integral coefficient as
parameters~\cite{EHK,CEHRW}. For fixed values of these parameters,
Jansen, Lassota and Rohwedder~\cite{JLR} obtained near-linear dependence
on the number of variables. A binary-encoded coefficient can be
exponentially large in its encoding length. Even one equation on
binary variables can represent Subset Sum~\cite{karp}.

The location of large coefficients matters. For a common coupling
matrix, Cslovjecsek et al.~\cite[Theorem~5.1]{CKLPP} obtain exact
optimization parameterized by the local dimensions and the local
coefficient bound. Neither the number of coupling rows nor their
coefficients enter the parameter. Ligthart~\cite[Theorem~3]{Ligthart26}
also handles separable convex objectives in this setting. Varying
coupling matrices can already encode Subset Sum at width
two~\cite[p.~6]{CKLPP}. With large local coefficients, Chen, Chen
and Zhang~\cite{CCZ} show that exact feasibility is NP-hard even for common
matrices $A=(1,1,\Delta)$ and $D=(1,0,0)$. Theorem~\ref{main:negative}
addresses the corresponding optimization problems under augmentation
with a promise of exact feasibility.

Brinkop, Chen, Chen, Jansen and Zhang~\cite[Theorem~1]{BCCJZ}
obtained additive error $\eps\Delta$ with no objective loss for
integer programs parameterized by the total number of equations
and $1/\eps$. In an $n$-fold system this number can be $r+ns$.
Their Theorem~2 gives relative error for nonnegative $n$-fold
equations in time $f(r,s,t,1/\eps)N^{O(1)}$. Their Theorem~3 keeps
local choices exact and permits additive error on coupling equations,
with a parameter bounding the magnitudes of the possible local
solutions in addition to the dimensions and accuracy. They ask whether
additive approximation is possible for general $n$-fold systems.
We answer this question when both families may be relaxed and show
why the magnitude restriction matters if local choices must be exact.

For the more general $4$-block problem, Eisenbrand and
Rothvoss~\cite{ER26} preserve the local equations and incur no
objective loss. Their additive allowance on the coupling equations
is a function of the dimensions and coefficient bounds, with no
accuracy parameter.

For unrelated machines, the formulation in~\cite[Section~1.1]{BCCJZ}
uses a block per job and parameterizes by the number of machines.
We use a block per machine and parameterize by the number of job
types, with multiplicities encoded in binary. Kouteck\'y and
Zink~\cite{KZ} study exact scheduling in this high-multiplicity model.
Jansen and Maack~\cite{JM19} give approximation schemes for few
\emph{machine} types and discuss the question of few \emph{job} types.
We compare the guarantees for the latter parameter in
Section~\ref{sec:scheduling}.

\subsection{Main results}\label{sec:results}

Both programs have $n$ blocks of width $t$, with $r$ coupling rows
given by $D_i\in\Q^{r\times t}$ and $s$ local rows per block given by
$A_i\in\Q^{s\times t}$. Block $i$ has objective vector $c_i$ and
variable upper bounds $u_i$. All inequalities are componentwise.
Equal row bounds specify an equation, and infinite endpoints are omitted.
Write $d=r+s$, $N$ for the binary input length including the tolerance,
and $f$ for a computable function that may vary between bounds.

Fix a rational $0<\eps<1$ and choose $\eps_D,\eps_A\in\{0,\eps\}$
for the coupling and local rows, respectively. A zero tolerance keeps
that family exact. Setting both to zero gives the original program.

Suppose the original program has finite optimum $\OPT$. A feasible
solution of the relaxed program incurs \emph{no objective loss} if
its cost is at most $\OPT$ for minimization or its profit is at least
$\OPT$ for maximization. It need not be optimal for the relaxed program.

Relative augmentation scales the lower and upper bounds separately.
\begin{equation}\tag{Rel}\label{eq:rel-ip}
\begin{aligned}
 \text{minimize or maximize}\quad &\sum_{i=1}^n c_i^T x_i\\
 \text{subject to}\quad &(1-\eps_D)b_0^-\le\sum_{i=1}^n D_i x_i
                                      \le(1+\eps_D)b_0^+\\
 &(1-\eps_A)b_i^-\le A_i x_i\le(1+\eps_A)b_i^+
                                      &&(i=1,\ldots,n)\\
 &0\le x_i\le u_i,\quad x_i\in\Z^t    &&(i=1,\ldots,n).
\end{aligned}
\end{equation}
\begin{theorem}[Relative augmentation]\label{main:positive}
Suppose each relaxed row has nonnegative coefficients and nonnegative
finite bounds. Rows kept exact may have coefficients and bounds of
either sign. We can find a feasible solution of~\eqref{eq:rel-ip}
with no objective loss in the following cases.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For $(\eps_D,\eps_A)=(\eps,\eps)$ the running time is
$(2/\eps)^{O(r+s)}N^{O(1)}$.
\item For $(\eps_D,\eps_A)=(\eps,0)$ we keep all block rows exact
even when the $A_i$ have entries of either sign. The running time is
\mbox{$2^{O(t)}(2/\eps)^{O(r)}N^{O(1)}$}.
\item For $(\eps_D,\eps_A)=(0,\eps)$ and $D_i=D$ for all $i$ we
satisfy all coupling rows exactly in time $f(t,1/\eps)N^{O(1)}$.
The common matrix $D$ may have entries of either sign, and the
nonnegative block matrices $A_i$ may vary with~$i$.
\end{enumerate}
\end{theorem}

For additive augmentation we use the largest absolute coefficient
in each row. Let $\Delta_0\in\Q^r$ and $\Delta_i\in\Q^s$ be the
vectors of these maxima for the coupling rows and the local rows of
block $i$, respectively. A coupling row spans all $n$ blocks, so
\[
 (\Delta_0)_j=\max_{1\le i\le n,\,1\le\ell\le t}|(D_i)_{j\ell}|,
 \qquad
 (\Delta_i)_j=\max_{1\le\ell\le t}|(A_i)_{j\ell}|.
\]
The resulting row-wise additive program is
\begin{equation}\tag{Add}\label{eq:add-ip}
\begin{aligned}
 \text{minimize or maximize}\quad &\sum_{i=1}^n c_i^T x_i\\
 \text{subject to}\quad &b_0^- - \eps_D\Delta_0\le\sum_{i=1}^n D_i x_i
                                      \le b_0^+ + \eps_D\Delta_0\\
 &b_i^- - \eps_A\Delta_i\le A_i x_i\le b_i^+ + \eps_A\Delta_i
                                      &&(i=1,\ldots,n)\\
 &0\le x_i\le u_i,\quad x_i\in\Z^t    &&(i=1,\ldots,n).
\end{aligned}
\end{equation}
\begin{theorem}[Additive augmentation]\label{main:additive}
Allow arbitrary signs in the matrices and row bounds. We can find
a feasible solution of~\eqref{eq:add-ip} with no objective loss in
the following cases.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For $(\eps_D,\eps_A)=(\eps,\eps)$ the running time is
$f(r,s,1/\eps)N^{O(1)}$ or $f(r,t,1/\eps)N^{O(1)}$.
\item For $(\eps_D,\eps_A)=(0,\eps)$ and $D_i=D$ the running
time is $f(t,1/\eps)N^{O(1)}$.
\end{enumerate}
\end{theorem}

Since every entry of $\Delta_0,\ldots,\Delta_n$ is at most the
largest absolute matrix entry $\Delta$, Theorem~\ref{main:additive}
also gives additive error at most $\eps\Delta$ in every relaxed row.

\paragraph{The role of signs.}
Nonnegativity prevents cancellation. In an equation $a^Tx=b$ with
$a,x\ge0$, each term is at most $b$. With signed coefficients,
$Mx-(M-1)y=1$ holds at $x=y=1$ for arbitrarily large $M$, yet the
relative allowance remains $\eps$. The row-wise additive allowance
$\eps\Delta_a=\eps\|a\|_\infty=\eps M$ scales with the coefficients.
Corollary~\ref{cor:signed-ratio} permits signed relaxed rows with
$b>0$ by treating a bound on $\Delta_a/b$ as an additional parameter.
Without such a bound, relative augmentation is NP-hard for $r=s=1$,
$t=2$ and fixed accuracy even with one negative coefficient in a
relaxed coupling row (Section~\ref{sec:hardness}).
Protected rows need no sign restriction because we solve the local
constraints exactly in Theorem~\ref{main:positive}(ii) and preserve
the totals that determine the coupling rows in part~(iii).

\paragraph{Width and row counts.}
Theorem~\ref{main:positive}(i) allows arbitrarily many variables in
each block. For a fixed tolerance its running time is singly exponential
in the number $r+s$ of rows affecting a block. Part~(ii) removes $s$
from the parameter list. For equations it extends the relative guarantee
of~\cite[Theorem~2]{BCCJZ} to signed block matrices while keeping
the block equations exact. In part~(iii) even $r$ may be large.

When all rows may be relaxed, Theorem~\ref{main:additive}(i) lets us
use the smaller of the block row count and the width. The same choice
is possible for relative error by keeping all block rows exact when
$t<s$. What happens when we require one family to remain exact?

\begin{theorem}[Hardness at constant accuracy]\label{main:negative}
Choose one of $\le$, $=$ or $\ge$ for the coupling rows and,
independently, one of these three senses for the block rows. For
each of the nine pairs, the following no-loss problems are NP-hard
at $\eps=1/4$, even on exactly feasible instances with nonnegative
data in the constraints, both with finite upper bounds and with
nonnegativity alone.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item For either measure, keeping one family exact and relaxing the
other is hard at unrestricted width, even for $n=r=s=1$.
\item For either measure, keeping the coupling row exact and
relaxing the block rows is hard for varying $D_i$, even with a
common $A$, $r=s=1$ and $t=2$.
\item With common positive $A,D$ and $r=s=1$, keeping both families
exact is hard for $t\le3$. The same holds if the coupling row
alone may incur additive error $\eps\Delta$.
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering\small
\caption{No objective loss for entire row families. For relative error
we require nonnegative data only in the relaxed rows. Each entry gives
a time factor multiplying $N^{O(1)}$ or a hardness result at constant
parameters. In the first row $k=\min\{s,t\}$.}\label{tab:answers}
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcc@{}}
\toprule
Rows allowing error & Coupling matrix & Relative & Additive\\
\midrule
Both families & May vary & $(2/\eps)^{O(r+s)}$ & $f(r,k,1/\eps)$\\
Coupling only & May vary & $2^{O(t)}(2/\eps)^{O(r)}$ & NP-hard\\
Block only & Common & $f(t,1/\eps)$ & $f(t,1/\eps)$\\
Block only & May vary & NP-hard & NP-hard\\
Neither & Common or varying & NP-hard & NP-hard\\
\bottomrule
\end{tabular*}
\end{table}

Table~\ref{tab:answers} applies whether the block matrices are common
or vary by block. In the hardness entries it suffices
to use a common block matrix. The statements concern the worst case
in each class, with $r,s\ge1$. For example, in pure packing with
nonnegative row bounds and zero variable lower bounds, the all-zero
choice is feasible. The hardness result then concerns the quality
of the objective.

\paragraph{Selected exact rows.}
A useful refinement is to count distinct columns on the protected
rows. Let $h_D$ count the distinct nonzero columns of the horizontal
concatenation $[D_1\ \cdots\ D_n]$ restricted to the protected
coupling rows. Let $r_0$ count the other coupling rows.
Write $B_0$ for the maximum absolute coefficient of a protected
local row after reducing it to primitive integral coefficients,
or zero if there is none. For either error measure we obtain time
\[
  f(r_0,h_D,B_0,\min\{s,t\},1/\eps)N^{O(1)} .
\]
This covers, for example, exact coupling with a few distinct matrices.
For relative error and relaxed coupling we can instead use the largest
number of distinct protected local columns within a connected
component of a block, without bounding their entries.
Sections~\ref{sec:selection} and~\ref{sec:transfer} give these
refinements. Part (iii) of Theorem~\ref{main:negative} shows why
bounding both column counts alone does not suffice.

\paragraph{Dependence on the parameters.}
Write $E=1/\eps$. Unless $\mathrm{FPT}=\mathrm{W[1]}$, for both
measures the all-row problem excludes times
\[
  2^{o(d)}N^{O(1)}\ \text{at fixed accuracy},
  \qquad f(d) E^{o(d)}N^{O(1)}\ \text{at variable accuracy}.
\]
It also excludes $2^{o(d\log d)}N^{O(1)}$ on suitable families with
$E$ polynomial in $d$. For additive error the same exclusion holds
at fixed accuracy, even with common zero-one matrices. When one family
must remain exact, neither measure admits time $2^{o(t)}N^{O(1)}$
even for a single block with one row of each kind and $\eps=1/4$.
Section~\ref{sec:lower} specifies how these results apply to $r$, $s$
and $t$ separately and gives the precise quantifiers.
Table~\ref{tab:lower} compares the bounds.

\paragraph{Scheduling.}
For unrelated machines and $t$ job types we obtain approximation
schemes in time $f(t,1/\eps)N^{O(1)}$ for both makespan minimization
and machine covering. For instance, if a schedule of makespan $T$
exists, machine $i$ receives load at most
$T+\eps\min\{T,\max_j p_{ij}\}$, where $p_{ij}$ is the time for
one job of type $j$ on that machine. For each objective, a single
assignment meets both error guarantees. We give the algorithms in
Section~\ref{sec:scheduling}.

\subsection{How the algorithms work}\label{sec:ideas}

\paragraph{Keep only information that another block needs.}
In Example~\ref{ex:scales}, once we decide whether $x_1$ or $y_1$
equals one, all that matters to the second block is the load and
profit of the first choice. The same principle works with many
variables. While assigning one block we keep track of the local
rows and the coupling rows. After checking the local rows we
can forget their values. If two choices have the same recorded
loads, we keep the cheaper one. This simple rule explains why
we can protect the objective even though we lose some accuracy
in the loads.

\paragraph{Postpone rounding.}
An exact table of loads can be enormous. Divide each relaxed row
with positive target by that target. Its nonnegative contributions
can now be compared with one.
Only a bounded number of choices are needed to account for the
large contributions to these unit requirements. We separate them
into different groups of a partition. For the small contributions we
can afford to keep mixtures of choices. We combine the groups in
a tree, recording averages so that errors at the leaves do not
accumulate at every level. At the end we solve one linear program
for all the mixtures together. With $r$ totals to preserve, at most
$r$ choices still need rounding at a vertex. Rounding just these
choices to cheap alternatives keeps the error small. If the local
rows must remain exact, we ask a fixed-dimensional integer program
to find the cheapest permitted choice within a block.

\paragraph{Correct a total without losing the objective.}
Suppose $\sum_i x_i=n/10$ with $n$ a multiple of ten and
$x_i\in\{0,1\}$. The fractional assignment $x_i=1/10$ is close
to integral everywhere. Rounding to the nearest integer loses
the entire required sum. Instead we keep track of a small number
of integer totals and reserve a few blocks for corrections. A change
that is small in the coupling rows can be expensive in these blocks.
We therefore charge each ordinary choice for the correction it
will require.

To see why there is room for a correction, take several candidate
solutions and move each a little toward the others. Averaging
preserves the sum of their costs. If we can make each candidate
nearly integral while preserving that sum, at least one will meet
the desired cost bound. The simultaneous interpolation lemma in
Appendix~\ref{sec:sim-interp} makes this precise. The algorithm
in Section~\ref{sec:joint} uses a second optimization problem to
find one affordable candidate. For large width we retain integer
totals only for classes of similar columns and recover the original
variables at the end.

\paragraph{Change the scale of a row.}
A row with a small right-hand side can have very large signed
coefficients. The joint rounding argument controls changes in the
row through its coefficients. By adding a fixed quantity to both
sides, we can make the new right-hand side equal to the largest
absolute coefficient. Spreading the added term over a sufficiently
large fixed integer keeps its coefficient small. This gives
additive error without repeating the rounding argument.

\section{Preliminaries}\label{sec:pre}

We minimize a signed cost, negating the coefficients for a maximization
problem. All boxes will be finite during the algorithms. We first give
a bound that is valid before we change any rows or objectives.

\begin{lemma}[Finite boxes]\label{lem:cap}
One can compute finite integer upper bounds of polynomial encoding
length in polynomial time from the constraints alone. Imposing them
preserves feasibility and the optimum of every linear objective
with a finite optimum.
\end{lemma}
\begin{proof}
Translate finite lower bounds to zero, clear denominators and add
nonnegative integer slacks for the inequalities, including the finite
upper bounds. For this proof only, write the resulting system as
$Hz=b$, $z\in\Z_{\ge0}^p$. Add a zero equation if needed so that
there are $m\ge1$ equations. Put
\[
 L=\max(1,\mx H),\qquad J=m!L^m,\qquad
 B=\|b\|_\infty+pLJ .
\]
Choose a lexicographically least optimum, using the zero objective for
feasibility. It exists since the objective can be scaled to be integral.
The columns indexed by $z_j\ge J$ are independent. Otherwise choose a
minimal dependence among them. For rank $k$ use signed $k$-row minors
on independent rows to obtain a nonzero integral kernel vector with
entries of magnitude at most $k!L^k\le J$. For a zero column use the
corresponding unit vector. We can add or subtract this vector without
violating nonnegativity. One direction improves either the objective
or the lexicographic order, a contradiction.

Fix the smaller coordinates. The remaining right-hand side has norm at
most $B$. For the independent columns select a nonsingular square
submatrix on suitable rows. Its determinant has absolute value at least
one, so Cramer's rule bounds each remaining coordinate by
$m!L^{m-1}B$. Thus $\max\{J,m!L^{m-1}B\}$ suffices before undoing the
translation. All these quantities have polynomial bit length.
\end{proof}

\paragraph{Rows with two endpoints.}
Split a row with two distinct finite endpoints into its lower and
upper inequalities. A single equation needs no such split. This at
most doubles the row counts and does not change either additive scale.
Duplicating a row on the protected part of the coupling matrix leaves
the partition into equal columns unchanged. Constant rows can be
tested against their original endpoints and then discarded. Failure
of any such test certifies exact infeasibility.

\paragraph{Reduction of the rows.}
The coefficients and bounds of a protected row may have either sign.
Clear denominators using a common positive multiplier across all
blocks of a coupling row. For an exact local row divide by the
greatest common divisor of its coefficients.
Round the resulting target down for an upper bound and up for a lower
bound. For an equation a nonintegral target excludes feasibility.
These operations preserve the exact integer points. Use $B_0$ as
defined in Section~\ref{sec:results} after this reduction.

\begin{lemma}[Normalization]\label{lem:normalize}
For nonnegative relaxed rows with nonnegative targets there is a
polynomial-time preprocessing that preserves every exact integer
solution and yields the following properties.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item The remaining relaxed rows have one positive integer target
$b_\circ\ge\max\{1,B_0\}$ and integer coefficients between zero and
$b_\circ$.
\item The number of distinct nonzero protected coupling columns does
not increase. All boxes and protected constraints are respected on
return to the original instance.
\item A relative error $\eps$ in the new relaxed rows gives at most
the same relative error in the original rows at unchanged cost.
\end{enumerate}
\end{lemma}
\begin{proof}
Leave the protected rows unchanged. In a relaxed row, an upper
bound or equality with target zero forces each variable
with positive coefficient to zero. A lower bound of zero is automatic.
Make the implied fixings, rejecting any conflict with the box, and
discard these rows. Divide the remaining relaxed rows by their
positive targets. We call an upper inequality a \emph{packing row}
and a lower inequality a \emph{covering row}.

In a packing row or equality, any normalized coefficient greater
than one forces the corresponding variable to be zero in an exact
integer solution. Fix those variables, check their lower bounds and set the offending
coefficients to zero in the relaxed rows. In a covering row, cap
every normalized coefficient at one. This preserves exact
feasibility on nonnegative integers. If the coefficient of a positive variable was
capped, it alone supplies the whole demand. Otherwise the load is
unchanged. Restoring those coefficients can only help the covering
row. Take $b_\circ$ to be the product of the remaining positive
denominators times $\max(1,B_0)$. Multiply each normalized row by
$b_\circ$. This constant has polynomial bit length because the bit
lengths of the factors add. The tolerance on such a row is precisely
$\eps b_\circ$, which gives $\eps b$ in its original units.
\end{proof}

\paragraph{Algorithmic primitives.}
We use polynomial-time rational linear programming, including
optimization over a well-described rational polytope given a strong
separation oracle, and the converse implication~\cite{GLS}.
Here a description bound is an upper bound on the bit lengths of
the inequalities needed to define the polytope. We justify these
bounds for the implicit systems below.

For integer programming in fixed dimension, the classical algorithms
of Lenstra and Kannan~\cite{Lenstra,Kannan} give fixed-parameter
tractability. We use the deterministic algorithm of
Luo~\cite[Theorem~1.1]{Luo26} for rational mixed integer linear
optimization. With $k$ integer variables and input length $L$ it
takes $2^{O(k)}L^{O(1)}$ bit operations, even with additional
continuous variables. For pure integer programming, Letwin, Reis
and Rothvoss~\cite[Corollary~1.2]{LRR26} give randomized algorithms
with singly exponential dependence on $k$, and Aggarwal and
Morolia~\cite[Theorem~1.1]{AM26} give a deterministic algorithm
with this dependence.

\section{Relative error with relaxed coupling rows}\label{sec:selection}

Suppose we can choose one assignment in each block. What information
about a block is needed by the rest of the instance? Only its cost and
its contributions to the coupling rows. We prove a selection lemma for
this situation. It will also solve the smaller problem of choosing
individual variables \emph{inside} a block. This second use permits an
arbitrary number of variables when every block row can be relaxed.

\subsection{Selecting one option per group}

Suppose there are $u$ groups. For each group $i$ there is a finite set
$\mathcal X_i$ of options and a finite set $\mathcal Y_i\supseteq \mathcal X_i$.
An option in $\mathcal X_i$ satisfies all original restrictions within
the group, while $\mathcal Y_i$ permits the specified internal errors.
Each option $x$ has rational cost $c_i(x)$ and nonnegative
rational contribution vector $a_i(x)\in\R^q_{\ge0}$. These data and a
description of a single option have polynomial bit length, with a known
bound. We also know a common denominator of polynomial bit length
for all costs. We normalize each of the $q$ aggregate constraints
to have target one. An exact selection consists of one $x_i\in \mathcal X_i$ per group with
\[
           \sum_{i=1}^{u} a_{ij}(x_i)\ \rel_j\ 1
              \qquad (j=1,\ldots,q),
\]
where $\rel_j$ is one of $\le$, $=$ or $\ge$. Our goal is to
minimize $\sum_i c_i(x_i)$. A group representing a block can use
exact block constraints to define $\mathcal X_i$ and relaxed ones to define
$\mathcal Y_i$. The algorithm need only recover a single option in $\mathcal Y_i$
for each group.

\paragraph{The query to a group.}
Fix $0<\eta\le1/2$ and put $\sigma=\eta/16$. A query specifies
a group $i$, rational numbers $\beta$ and $\pi_1,\ldots,\pi_q$ of
either sign, and optional nonnegative rational lower and upper
bounds on each $a_{ij}(x)$. Its objective is
\[
             \beta c_i(x)+\pi^T a_i(x).
\]
We require the following guarantees.
\begin{enumerate}
\item Every returned option lies in $\mathcal Y_i$. It meets each specified
lower bound $l$ with factor $1-\sigma$ and each specified upper
bound $b$ with factor $1+\sigma$.
\item Whenever an option in $\mathcal X_i$ meets the specified bounds exactly,
the query returns an option with objective value at most the minimum
over those exact options. Otherwise it may also report failure.
\end{enumerate}
We assume a deterministic implementation of the query. For explicit
lists one can simply minimize over the exact options by inspection.

\begin{lemma}[Selection with implicit options]\label{lem:selection}
Under these assumptions there is a deterministic algorithm that
selects one option in each $\mathcal Y_i$ with relative error at most $\eta$
in the $q$ aggregate rows, or correctly reports the absence of an
exact selection. Whenever an exact selection exists, the returned
cost is at most the minimum cost of an exact selection.
Let $L$ denote the input length, including the explicitly listed
group descriptions and the accuracy. The number of queries and the additional bit work
are at most
\begin{equation}\label{eq:select-time}
                  (2/\eta)^{O(q)}L^{O(1)} .
\end{equation}
All queries have bit length polynomial in $L$.
\end{lemma}

For $q=0$ we minimize cost separately in each group. Assume $q\ge1$
from now on. We separate the few groups that make large contributions,
use linear programming for the small ones, and defer rounding the
linear programs until the groups have been combined. This limits the
number of choices affected by the last rounding to $q$. At fixed
accuracy, we must combine the groups using only
$2^{O(q)}$ table entries up to polynomial factors.

\subsection{Separating the large contributions}

Fix an optimal exact selection for the analysis. In a packing row or
equality, record each selected contribution in full. For a covering
row distribute one unit among its selected contributions without
exceeding any of them. One way to do this is to scan the groups and
record the smaller of the remaining demand and the current contribution.
Write $w_{ij}$ for the recorded amount. In each row the sum of the
recorded amounts is at most one. For covering it is exactly one, even
if the actual sum is much larger.

As an example, suppose a covering row has three contributions
$3/5$, $7/10$ and $4$. In this order we record $3/5$, $2/5$ and
zero. The last group contributes four units, yet the first two
already cover the row. This distinction between an actual and a
recorded contribution allows us to bound the number of groups
that have to be considered individually.

Put $\theta=\eta/(16q)$.
Call a group \emph{large for this selection} if $w_{ij}>\theta$ in
at least one row $j$. Otherwise call it small. Then
\[
 |\{i:i\text{ is large}\}|\le h_0:=\lceil q/\theta\rceil .
\]
Indeed, each large group accounts for more than $\theta$ in the total
$\sum_{ij}w_{ij}\le q$. The algorithm does not know this set of groups.

Trying every subset of $h_0$ groups would introduce the parameter
$h_0$ in the exponent of $u$. We use color coding, as in the
$n$-fold algorithm of Jansen, Lassota and Rohwedder~\cite{JLR}.
We enumerate a small family of maps.
For one map there is at most one large group in each class. The
dynamic program can then choose this group separately in each
class.

\begin{lemma}[Partitioning the group indices]\label{lem:hash}
Let $K$ be the smallest power of two greater than $h_0^2$.
There is an explicitly enumerable family of at most
$1+2uK$ maps from the groups to $K$ classes such that every set
of at most $h_0$ groups is separated by some map. Separation means
that the selected groups belong to different classes.
\end{lemma}
\begin{proof}
If $u\le K$, put each group in its own class. Otherwise represent
the indices $0,\ldots,u-1$ by $l=\lceil\log_2 u\rceil$ bits.
Let $b=\log_2 K$. Over the field of two elements, enumerate the
$b$ by $l$ matrices with entry $z_{a-c}$ in row $a$, column $c$.
There are $2^{b+l-1}\le 2uK$ choices of the diagonal bits.
Use the product of the matrix with the index vector as its class.

For a fixed nonzero difference vector, let $c_0$ be its first nonzero
position. In row $a$ the output bit is $z_{a-c_0}$ plus a sum of bits
with strictly smaller indices. Thus as $a$ increases, a new independent
bit enters at each step. For a uniformly chosen matrix the product
is therefore uniform over the $K$ classes. A given pair collides
with probability $1/K$. For at most $h_0$ indices the probability
of any collision is at most $\binom{h_0}{2}/K<1$.
\end{proof}

We try every map. Within each class we allow one distinguished group,
or none, and treat all other groups in that class by convex combinations.
We enumerate the possible designations separately within each class.
This takes the sum of the numbers of designations over the classes.

\subsection{Linear programming with implicit options}\label{sec:weakoracle}

A small group contributes $q$ recorded amounts and one cost. We
shall need convex combinations of such vectors. Since our queries
can relax their constraints, a linear programming procedure must
distinguish the vectors used to certify existence from those it
can actually return.

\begin{lemma}\label{lem:relaxed-lp}
For $i=1,\ldots,v$ let $P_i\subseteq Q_i$ be finite sets of rational
vectors in $\R^p$ with a known polynomial bit bound. Suppose
that for each $\pi\in\Q^p$ an algorithm returns a point $z_i\in Q_i$ with
$\pi^T z_i\le\min_{z\in P_i}\pi^Tz$ whenever $P_i$ is nonempty.
If $P_i$ is empty it may fail or return a point of $Q_i$.
Let $C$ be a nonempty closed rational box of finite extent.
There is a procedure which either
\begin{enumerate}
\item gives, for every $i$, a convex combination of polynomially many
points of $Q_i$, with the sum of these combinations in $C$, or
\item correctly states that no choice of points in
$\operatorname{conv}(P_i)$ has sum in $C$.
\end{enumerate}
It uses a polynomial number of calls on polynomial-length inputs and
polynomial additional bit work. The bounds depend only on $v$, $p$,
the encoding of $C$ and the bit bound on an individual point.
\end{lemma}
\begin{proof}
Consider vectors $v'=z_1+\cdots+z_v-y$ where $y$ is a vertex of $C$.
Call the collection formed with $z_i\in P_i$ the inner collection
and that formed with $z_i\in Q_i$ the outer collection. A sum of
convex combinations belongs to $C$ precisely when zero belongs to
the convex hull of the corresponding collection. For the forward
direction take the product distribution on the choices, including
a convex decomposition of $y\in C$ into box vertices. The reverse
direction follows by taking the individual marginal combinations.

Look for a vector $\pi$ satisfying $\pi^Tv'\ge1$ for every vector of
the inner collection. At a proposed $\pi$, call the given procedure
on every group and maximize $\pi^Ty$ over $C$ by endpoint choices.
A failed group certifies the second outcome. Otherwise put
$v'=z_1+\cdots+z_v-y$ for the computed choices.
If $\pi^T v'\ge1$, the inequality holds for the entire inner collection,
so zero cannot lie in its convex hull. If $\pi^T v'<1$, keep this
particular outer vector with its decomposition. If $v'=0$, return
this decomposition immediately. Otherwise use its inequality as a cut.
An outer cut can exclude a separator for the inner collection.
We only need to certify infeasibility for the cuts we actually collect.

For precision, we give the termination argument for this use of the
ellipsoid method \cite{GLS}. Only the cuts actually supplied need to
be considered. All their coefficients have a common polynomial bit
bound. If any collection of these inequalities is feasible, the
inequalities with right-hand side two are feasible by scaling.
They have a solution of norm at most $2^P$ for a polynomial $P$
in the dimension and the bit bound. For example, minimize an auxiliary
bound on the absolute values of the coordinates, take a vertex, and
apply Cramer's rule to its independent tight constraints. Increase $P$
so it also bounds the logarithm of every cut normal's norm. The ball
of radius $2^{-P-1}$ around that solution then satisfies the inequalities
with right-hand side one and lies within the starting ball of radius
$2^{P+2}$. The standard rational ellipsoid volume bound therefore
implies that after polynomially many unsuccessful cuts the recorded
inequalities themselves are infeasible. Each central cut through a
query point contains the feasible side of the recorded inequality.
If the inequalities recorded at termination were feasible, the ball
just constructed for them would lie in every ellipsoid, contradicting
the final volume bound. This argument allows the procedure to choose
different outer vectors at different queries.

Infeasibility of the recorded inequalities means that zero is in the
convex hull of their normals. Otherwise strict separation from zero,
followed by rescaling, gives a feasible vector. Solve the polynomial-size
linear program for a convex combination giving zero, and retain the
marginals of its recorded decompositions. This gives the first outcome.
\end{proof}

\subsection{Computing the options for one class}\label{sec:classlp}
For each undistinguished group we define vectors consisting of $q$
recorded amounts and one cost. An \emph{inner} vector is obtained from
$x\in \mathcal X_i$ as follows.
\begin{itemize}
\item In a packing row or equality require $a_{ij}(x)\le\theta$ and
record $a_{ij}(x)$.
\item In a covering row record either zero or $\min\{a_{ij}(x),\theta\}$,
independently for each covering row.
\item The last coordinate is always $c_i(x)$.
\end{itemize}
These endpoints suffice for the convex hull. Indeed, any prescribed
intermediate amounts in covering rows can be obtained by independent
convex combinations between their two endpoints for the same option.
In particular, each small group of the fixed optimum admits the
recorded vector $(w_i,c_i(x))$ in this convex hull.

An \emph{outer} vector is obtained from an option $x\in \mathcal Y_i$.
Each recorded amount $w_j$ lies in $[0,(1+\sigma)\theta]$. In a
packing row or equality it must equal $a_{ij}(x)$. In a covering row
it belongs to $\{0,\theta,a_{ij}(x)\}$ and satisfies
$a_{ij}(x)\ge(1-\sigma)w_j$. The last coordinate is the original cost.
These finite sets contain the corresponding inner sets.

A \emph{price vector} here simply means the coefficient vector
$\pi$ of the linear objective used in Lemma~\ref{lem:relaxed-lp}.
The signs of its entries are unrestricted. For example, an entry
can be negative when the current test favors larger contributions
to a covering row.

\begin{lemma}\label{lem:smallprice}
For these vectors the hypothesis of Lemma~\ref{lem:relaxed-lp} can be met using at most
$3^q$ calls per group and price vector.
\end{lemma}
\begin{proof}
Keep the upper restrictions $\theta$ on the packing and equality
contributions. For each covering row try three possibilities.
Record zero with no restriction, record $a_{ij}(x)$ subject to
$a_{ij}(x)\le\theta$, or record $\theta$ subject to
$a_{ij}(x)\ge\theta$. For any fixed combination of possibilities,
the price is a linear combination of the cost and actual contributions
plus a known constant. Query the group, adding back that constant
before comparison. The permitted errors give precisely the bounds
required of an outer vector. Every inner endpoint is covered by one
of the cases with exact restrictions. Taking a minimum over returned
vectors proves the assertion. If none are returned the inner set is empty.
\end{proof}

\paragraph{Two vectors per class.}
We now form a list for each class. We store the contribution of the
distinguished group and that of the remaining groups separately.
The former comes from a single option. The latter may be a sum of
convex combinations. In the table that combines the classes we shall
need only the sum of two rounded vectors and the associated cost.
We retain the separate assignments to recover a solution at the end.

We combine classes by averaging, so we first multiply every recorded
amount by $K$, the number of classes from Lemma~\ref{lem:hash}.
Let $\lambda_0$ be the largest power of two at most $\eta^2/4096$.
If we used this spacing for every vector, a single coordinate could
require $K/\lambda_0$ steps. Instead we vary the spacing with the
sum of the entries. The number of possible spacings
will grow only logarithmically with~$K$.

Let $v$ be the scaled vector of recorded totals in one part of a
class for the optimal exact selection. Thus $v\ge0$
and $\|v\|_1\le qK$. Let $w$ be the smallest power of two at least
$\max(1,\|v\|_1/q)$. Round each entry of $v$ down to a multiple of
$\lambda_0 w$, obtaining a vector $g$. Then
\begin{equation}\label{eq:short-box}
 1\le w\le K,\qquad
 g\in(\lambda_0w)\Z_{\ge0}^q,\qquad
 \|g\|_1\le qw,\qquad
 w=1\ \text{or}\ \|g\|_1\ge qw/4 .
\end{equation}
Indeed, for $w>1$ the original sum exceeds $qw/2$, and the loss
does not exceed $q\lambda_0w$. The algorithm enumerates precisely
the pairs $(w,g)$ satisfying \eqref{eq:short-box}, with $w$ a power of two.
For each $w$ there are at most
$\binom{q+\lfloor q/\lambda_0\rfloor}{q}\le(e(1+1/\lambda_0))^q$
vectors by counting nonnegative integer tuples with a bounded sum.

For each choice of a distinguished group, including no such group,
enumerate a separate pair $(w,g)$ for each of the two parts.
For each pair put
\[
        L_j=g_j/K,\qquad R_j=(g_j+\lambda_0w)/K.
\]
\begin{enumerate}
\item For the distinguished group ask for a minimum cost with the
upper bound $R_j$ on each packing or equality contribution and the
lower bound $L_j$ on each covering or equality contribution.
For an empty part use only $(1,0)$ and cost zero.
\item For all other groups together ask that the sum of each recorded
amount lie in $[L_j,R_j]$. Apply Lemmas~\ref{lem:relaxed-lp}
and~\ref{lem:smallprice} using an upper threshold on the sum of costs
as the last coordinate of the box. A valid lower bound on that sum
is minus the number of groups times a known bound on absolute costs.
Again use only $(1,0)$ for an empty part.
\item Combine any two successful answers for this designation.
The option for the class has vector $a=g^{(1)}+g^{(2)}$, where the
superscripts refer to the two parts. Its cost is the sum of the
returned costs, using the actual fractional cost in the second part.
Store the two pairs, the integral option and the fractional lists.
For equal vectors $a$, keep a least-cost realization over all
designations.
\end{enumerate}

In step 2 multiply costs by their common denominator and search over
integer thresholds for the cost. Test a valid upper bound first. If
it fails, skip this pair. Otherwise keep the returned solution and
set the lower endpoint one below the known lower bound on costs.
Test the floor of the midpoint while the endpoints differ by more
than one. On success store the solution and replace the upper
endpoint by the tested threshold. On failure replace the lower
endpoint by that threshold.

Consider a choice of one exact option per group whose recorded sums
lie in the prescribed box, including any allowed intermediate amounts
on covering rows. Let $c^*$ be its integer cost. Every threshold
at least $c^*$ succeeds by Lemma~\ref{lem:relaxed-lp}. The lower
endpoint therefore stays strictly below $c^*$, since we change it
only on failure. When the endpoints differ by one, the upper endpoint
cannot exceed $c^*$. No monotonicity on smaller thresholds is required.
Convert the fractional cost back to the original units before
adding it to the cost of the distinguished group.

\subsection{Combining the class lists}\label{sec:short-dp}

For each of the $K$ classes we now have a finite list of vectors
and costs. We want one option per class. Write $G=K^{-1}\sum a$ for
the average of the chosen vectors. Both versions of the dynamic
program keep a cheapest realization of each attainable label $Y$
and guarantee $\|Y-G\|_\infty\le\eta/8$ for that realization.
From the last table we choose a cheapest entry satisfying
\begin{equation}\label{eq:short-root}
 Y_j\le1+\eta/4\quad\text{for all rows},\qquad
 Y_j\ge1-\eta/4\quad\text{for equalities and covering rows}.
\end{equation}
The first test also applies to recorded amounts in covering rows.
Actual covering contributions may be much larger. If no entry passes,
skip the current map.

\paragraph{Exact sums when $1/\eta>q+1$.}
Process the classes in order. Start with the zero vector at cost
zero. At each step add one list vector to a stored sum, add its
cost, and keep a cheapest realization of each new sum. Discard
sums exceeding $K$ in any coordinate. Since the vectors are
nonnegative, this procedure retains the minimum cost of every
attainable final sum in $[0,K]^q$. For these sums use $Y=G$ in
\eqref{eq:short-root}. The number of sums at a step is at most
\[
          (1+K/\lambda_0)^q=(2/\eta)^{O(q)},
\]
since $K=O(q^4/\eta^2)$ and $q<1/\eta$. We will see that the
comparison selection has $G_j\le1$ for every~$j$.

\paragraph{Exact averaging when $1/\eta\le q+1$.}
In this case the preceding count could contain a factor $q^{O(q)}$.
We instead combine the lists in a binary tree. Every internal label
is \emph{exactly} the mean of the two child labels, so it suffices to
test errors at the leaves. The key is to allow higher precision in
some coordinates while controlling the sum of their precision indices.
Put
\[
  \lambda_\ell=\lambda_0\,2^{-4\ell}\qquad(\ell=0,1,\ldots).
\]
We have $K$ positions, called \emph{original slots}, one per class.
Temporarily fix one vector in $\lambda_0\Z_{\ge0}^q$ from each class
list. We shall repeatedly divide the
slots into two sets of equal cardinality. A vector can be divided
between the children. Once we divide the vector of a slot, we replace
it by zero in that slot and pass its contributions separately. A vector
passed in this way, or any of its later parts, is called a
\emph{vector fragment}. Fragments occupy no original slots. This
distinction ensures that the height remains $\log_2 K$ regardless of
the number of divisions. We permit at most six fragments at a node.

At a node $v$ with $h$ original slots let $\mathcal V_v$ denote the
list of their vectors and the current fragments, counting multiplicities.
Write
\[
             A_v=\frac{1}{h}\sum_{a\in\mathcal V_v}a.
\]
There are no fragments at the root. When $h\ge2$, pair the original
slots in increasing order of their indices. Separately pair the fragments, padding their
list by one zero if needed. The zero used for padding can be discarded
after the split. Order the slot pairs first and the fragment pairs
second, using lexicographic order on the fragment vectors.
In an ordinary split each pair contributes one member to the left child
and the other to the right child. Each child then has $h/2$ original
slots. We allow the following additional operation on one pair.

Suppose that the vectors of the pair are $a$ on the left and $b$ on
the right. Move $a$ from left to right, coordinate by coordinate in
order, in steps of $\lambda_0$. Then move $b$ from right to left in
the same fashion. We may stop at any intermediate position. For a pair
of original slots, keep their indices on their initial sides for this
transfer, mark both slots empty and pass the pieces
of $a$ and $b$ as fragments. For a pair of fragments, the pieces are
the new fragments of that pair. Each child receives at most two
fragments from this pair and at most three from the other pairs.
At most one coordinate of one vector is divided into two positive
parts. The vectors in the two lists always sum to the original total,
so that $A_v=(A_L+A_R)/2$ for the children $L,R$ of $v$.

We further restrict the ordinary splits to a small family. Choose
an initial orientation of all pairs from a fixed family of four-wise
independent unbiased signs. Starting there, reverse the orientations in
order, one pair at a time. Include every resulting ordinary split and
allow intermediate transfers during each reversal. In particular,
the choice of the ordinary orientations and of the pair being moved
is from a family of size $h^{O(1)}$, irrespective of the vectors.
The construction and the proof of the next lemma appear in
Appendix~\ref{sec:haar}.

\begin{lemma}[Exact averaging with bounded total precision]\label{lem:haar}
Suppose $K\le(2q/\eta)^{16}$ and $\|\sum_{a\in\mathcal V_{\mathrm{root}}}a\|_1\le 4qK$.
There is a tree of the allowed partitions and a vector $Y_v$ at each
node such that, with $C=2^{26}$,
\begin{align}
  Y_v&=(Y_L+Y_R)/2 &&\text{at every internal node},\label{eq:haar-mean}\\
  \|Y_v-A_v\|_\infty&\le\eta/8,\qquad
  \|Y_v\|_1\le Cq &&\text{at every node},\label{eq:haar-size}\\
  Y_{v,j}&\in\lambda_{\ell_j}\Z\quad(1\le j\le q),\qquad
  \sum_{j=1}^q \ell_j\le Cq &&\text{at every node},\label{eq:haar-precision}
\end{align}
where the indices $\ell_j$ are nonnegative integers that may depend on
$v$. Small negative entries of $Y_v$ are permitted.
\end{lemma}

Our value of $K$ satisfies
$K\le2(16q^2/\eta+1)^2\le(2q/\eta)^{16}$. The lemma supplies
labels from the root to the leaves for fixed vectors. To choose
the vectors, our algorithm computes its tables from the leaves to
the root.

\paragraph{The table with exact averaging.}
We now let the algorithm choose the vector in each slot. When we divide
a class vector between two subtrees, we pay for its entire option once. The empty slot that
remains has no further cost. The fragments remember where the
contributions of the chosen option have gone.

First specify the possible fragments. Write a vector as a sequence of
units of length $\lambda_0$, in order of coordinate index. A unit
in position $j$ of the vector represents $\lambda_0$ times the
$j$th unit vector. Each fragment passed in an intermediate transfer
is a consecutive subsequence of this sequence. A consecutive
subsequence of a fragment is again a consecutive subsequence of
the original vector. Thus two endpoints and an original list vector
suffice to represent any fragment. The sequence length is at most
$2qK/\lambda_0$ by \eqref{eq:short-box}. Include the zero vector.
Use as fragment data just the resulting vectors, keeping multiplicities
and a fixed ordering for pairing.

A table is indexed by the following information.
\begin{itemize}
\item An ordered list of $h$ slot identities, each marked either
as still requiring a choice or as already replaced by zero.
\item A list of at most six incoming fragments.
\item A label $Y$ satisfying the norm and lattice restrictions of
\eqref{eq:haar-size} and \eqref{eq:haar-precision}. The distance
test involving $A_v$ is used only at a leaf.
\end{itemize}
The value is the minimum cost of the choices still required by the
list of slots, subject to the partition, averaging and leaf tests
below. Incoming fragments have already been paid for. A missing
entry has value $+\infty$.

At $h=1$ try every option of the remaining slot, or just zero with
cost zero if it has been replaced. Add the incoming fragments to its
vector. Require the result to be within $\eta/8$ of $Y$ in every
coordinate. At $h>1$ try the allowed pair orientations and reversals
described above. If the intermediate transfer involves two
original slots, choose the options of those slots now, using zero for
any replaced slot. Add their costs, mark both slots as replaced, and
try every allowed transfer position. The resulting pieces enter the
two child lists as fragments. On a transfer of incoming fragments
there is no extra cost. All ordinary pairs are distributed without
any new choice of vectors. Look up both child entries for all pairs
of labels $Y_L,Y_R$ with $Y_L+Y_R=2Y$, adding their values. Keep a
minimum and retain the decisions and pointers attaining it.

At the root all slots require a choice and there are no fragments.
Take the cheapest finite entry passing~\eqref{eq:short-root}.

By induction on $h$ this recurrence computes the stated minimum.
The lists passed to the children are determined by the parent
decisions. They concern disjoint sets of slots still requiring a
choice. Every choice is paid for exactly once, either when it is
split or when its slot reaches a leaf. In particular a split cannot
combine parts from two different options of the same slot. A
traceback yields the chosen class options, hence their integral
choices and fractional lists. Since transfers conserve the vector
sum, averaging the leaf errors shows that every entry with a
realization satisfies $\|A_v-Y\|_\infty\le\eta/8$.

\subsection{Why a single final rounding suffices}

For a successful map, either table gives an integral choice in each distinguished
group and a convex combination of outer vectors for every remaining
group. Call the latter groups the fractional part of the solution,
even if some already use a single vector. Combine these lists across
\emph{all} classes. For each of the $q$ coordinates fix the aggregate
recorded amount of this fractional part to its current value.
Minimize total cost over the listed vectors, with nonnegative
coefficients summing to one in each group and the $q$ prescribed
aggregate equalities. A feasible solution is known. Compute an optimal
vertex of this polynomial-size linear program. If there are $v$ groups
in the fractional part, the matrix has rank at most $v+q$.
There are at most $v+q$ positive variables and at least one per group.
At most $q$ groups therefore have two or more positive variables.
This is the simplex case of the vertex bound for block-structured
linear programs~\cite[Lemma~5 of the full version]{CEHRW}.
In every such group choose a least-cost option among its positive
variables. This cannot increase total cost. The absolute change in
each recorded total is at most $q(1+\sigma)\theta$.

For example, if $q=2$ and there are 100 groups in this last linear
program, a vertex uses at most 102 positive coefficients. Since
each group uses at least one, at most two groups have to be rounded.
The same reasoning would give up to two roundings \emph{per class}
if we solved the linear programs separately. This explains why
we retained the convex combinations in the earlier computation.

\begin{lemma}[Cost and feasibility of the selection]\label{lem:select}
If an exact selection from the $\mathcal X_i$ exists, some map gives a
solution of cost at most its optimal cost. For every map returning
a solution, one option of $\mathcal Y_i$ is selected per
group and every row has its required relative error $\eta$.
\end{lemma}
\begin{proof}
\textbf{Comparison with the optimum.}
Choose a map separating its large groups, and designate precisely
these groups. Use the pairs $(w,g)$ from rounding the scaled recorded
amounts of this optimum. The distinguished options meet the
unrelaxed bounds. In the other groups the recorded amounts belong
to the inner convex hulls. The threshold argument therefore supplies
a class option at no greater cost. Retaining the cheapest realization
of a class vector preserves this comparison and the vector sum.
Write $G=K^{-1}\sum g$, summing
over the $2K$ parts. In every row $G_j\le1$. For any set of class
options, \eqref{eq:short-box} gives
\begin{equation}\label{eq:sum-w}
       \sum w\le 2K+\frac{4K}{q}\|G\|_1 .
\end{equation}
Indeed, each of the $2K$ parts with $w=1$ contributes one,
and for $w>1$ we have $w\le4\|g\|_1/q$. Since all coordinates
are nonnegative, $\sum\|g\|_1=K\|G\|_1$. For the comparison
solution the right-hand side of~\eqref{eq:sum-w} is at most $6K$.
For any row requiring a lower bound, the original recorded total
was one. Rounding the comparison vectors down loses at most
$(\lambda_0/K)\sum w\le6\lambda_0$ from that total, so
$G_j\ge1-6\lambda_0$. In the exact sum table
all the comparison sums survive the cutoff. For the averaging table
the total norm of the slot vectors is at most $qK$, so
Lemma~\ref{lem:haar} gives a root label within $\eta/8$ of $G$.
In both cases $6\lambda_0\le\eta/8$ ensures that
\eqref{eq:short-root} holds. Keeping minimum costs and rounding
the final linear program preserve the comparison.

\smallskip\noindent\textbf{Guarantees for any accepted entry.}
Here $G$ is the average of the chosen class vectors.
By \eqref{eq:short-root} and $\|G-Y\|_\infty\le\eta/8$,
$G_j\le1+3\eta/8$ everywhere, and $G_j\ge1-3\eta/8$ in each row
requiring a lower bound. Now \eqref{eq:sum-w} gives $\sum w\le8K$.
For an upper bound the distinguished contributions are at most
$(1+\sigma)R_j$ per part, and the fractional recorded totals are at
most $R_j$ per part. For a lower bound the distinguished contributions
are at least $(1-\sigma)L_j$, and the fractional recorded totals
are at least $L_j$ per part. Recall that in covering rows the actual
contribution of each outer option is at least $1-\sigma$ times its
recorded amount. Write $T_j$ for the final actual total. Including
the possible change $E=q(1+\sigma)\theta\le\eta/8$ in the last
rounding, we have
\[
 \begin{aligned}
 T_j&\le(1+\sigma)(1+3\eta/8+8\lambda_0)+E\le1+\eta
              &&\text{for an upper bound},\\
 T_j&\ge(1-\sigma)(1-3\eta/8-E)\ge1-\eta
              &&\text{for a lower bound}.
 \end{aligned}
\]
Every option belongs to $\mathcal Y_i$. In the first inequality we used
$\sum R_j=G_j+(\lambda_0/K)\sum w\le G_j+8\lambda_0$,
where the sum is over the parts. In the second we used
$\sum L_j=G_j$. The linear program across classes preserves the
total of each recorded coordinate up to the last step. Its rounding
therefore contributes $E$ only once. Separate rounding could
multiply $E$ by $K$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:selection}]
Take the cheapest output over all maps, reporting failure if none
returns a solution. Lemma~\ref{lem:select} proves the guarantees.
We bound the total number of operations and queries.

There are $K=O(q^4/\eta^2)$ classes. The sum of the numbers of
possible designations over all classes is $u+K$. The bounds on
\eqref{eq:short-box}, the $3^q$ choices for pricing, and the
polynomial bit complexity of Lemma~\ref{lem:relaxed-lp} show that
the total length of the slot lists is at most $(2/\eta)^{O(q)}$
times a polynomial in $L$, even after multiplying by the number of
maps. These bounds and the count of exact sums suffice when
$1/\eta>q+1$.

For the other case, the number of possible lists of at most six
fragments satisfies the same bound, since two endpoints in a list
vector describe each fragment.
We count labels using $C=2^{26}$ as in Lemma~\ref{lem:haar}.
There are at most $\binom{Cq+q}{q}$ precision vectors.
For fixed indices $\ell_j$ write
$|Y_j|/\lambda_0=z_j+f_j$ with $z_j$ integral and $0\le f_j<1$.
There are at most $\binom{\lfloor Cq/\lambda_0\rfloor+q}{q}$
choices of the $z_j$, at most $2^{4\sum_j\ell_j}$ possibilities
for the fractional parts, and at most $2^q$ sign choices. The
product of these bounds is $(2/\eta)^{O(q)}$.

To count slot lists start with the one root list. For each list
of length $h>1$ try all possible numbers of fragments, the polynomial
family of pair orientations and the index of the last or current
reversal. The child slot identities and zero marks depend only on
these choices and the side of the child. Fix the orders of the
slot pairs independently of vector values. There are $h^{O(1)}$
child lists to consider, regardless of the vector options or the
position of a transfer within a pair. This preliminary enumeration
uses at most
\[
             \prod_{i=1}^{\log_2 K}(2^i)^{O(1)}
                =2^{O(\log^2(2K))}
\]
lists. Process them in order of increasing length, tabulating
\emph{all} fragment and label data for each list. This prevents
multiplication of the numbers of fragment lists along a path.
Each transition enumerates only a constant number of vectors and
labels, and at most $1+4qK/\lambda_0$ transfer positions for the
chosen pair. Empty classes use zero cost. Each sum of costs involves
at most $u$ nonempty classes with polynomial-length rational values.
Only the final traceback requires a linear program across classes,
using lists from at most $u$ groups.

Since $1/\eta\le q+1$ in this case, we have
$2^{O(\log^2(2K))}=2^{O(\log^2(q+1))}=2^{O(q)}$.
Thus both versions satisfy~\eqref{eq:select-time}. In either version
all query bounds and grid indices have polynomial bit length.
The ellipsoid queries in Lemma~\ref{lem:relaxed-lp} have polynomial
bit length as well. A basic solution on the returned vectors gives
convex coefficients of polynomial bit length, so fractional costs
and their sums over at most $u$ nonempty classes have polynomial
bit length. Traceback returns the actual choices in the same time.
\end{proof}

\subsection{Application to blocks and exact components}\label{sec:short-time}

Inside a block, join two variables if they have nonzero coefficients
in a common exact block row. Include isolated variables as singleton
components. Each nonconstant exact block row involves just one
connected component. Let $k$ be the largest number of variables in
a component, and let $s_0$ be the largest number of relaxed block
rows in a block.

\begin{corollary}[Exact local components]\label{cor:components}
Allow relative error $\eps$ on all coupling rows and on any subset
of the block rows. Suppose these relaxed rows have nonnegative
coefficients and nonnegative finite bounds. We can keep the remaining
block rows exact, with arbitrary signs in their coefficients and
bounds, and incur no objective loss in time
\[
        2^{O(k)}(2/\eps)^{O(r+s_0)} N^{O(1)}.
\]
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:cap} to the original instance and retain the
same finite boxes throughout, even for queries with a different
objective. Put $\eta=\min\{\eps,1/2\}$. Split distinct finite
endpoints into two inequalities and keep an equality as one row.
Check constant rows directly. Keep the protected local rows in their
original units, including those with target zero. The following
normalization applies only to relaxed rows and to query bounds on
their contributions. Divide by each positive target to obtain target
one. For target zero, an upper bound or equality forces each term
to zero, and a lower bound is automatic, as in Lemma~\ref{lem:normalize}.
Impose the resulting fixings in the boxes and reject conflicting
lower bounds.

First apply Lemma~\ref{lem:selection} to the blocks as groups,
with at most $2r$ aggregate rows and tolerance $\eta$. In each
block, $\mathcal X_i$ consists of the assignments meeting its original
rows and box. In $\mathcal Y_i$ the protected rows and box remain
exact, and the relaxed block rows admit error $\eta$.
The normalized coupling loads $\bar D_i x_i$ are nonnegative since
$D_i$ and $x_i$ are nonnegative.
A query to this block has signed linear objective
\[
       \beta c_i^T x_i+\pi^T\bar D_i x_i
                   =(\beta c_i+\bar D_i^T\pi)^T x_i .
\]
The query adds at most $4r$ inequalities on the coupling contributions.

To answer the query, apply Lemma~\ref{lem:selection} within the block,
now with the components as groups. The aggregate rows consist of at most
$2s_0$ relaxed block constraints and at most $4r$ additional
inequalities. Use tolerance $\eta/16$. For each component let both
option sets be its integer assignments satisfying its exact rows
and bounds. Every protected block row lies within one component,
so its coefficients and bounds enter only the constraints defining
these options. The contributions passed to the selection algorithm
come from the relaxed block rows and the coupling loads. Restricting
these nonnegative linear forms to a component preserves nonnegativity.
Each query to a component is therefore an integer linear program in
at most $k$ variables with a signed linear objective.
By~\cite[Theorem~1.1]{Luo26} we can solve it exactly in time
$2^{O(k)}N^{O(1)}$. For a single variable this amounts to intersecting
integer intervals and choosing the better endpoint if the
intersection is nonempty.

An exact assignment meeting the block query bounds corresponds to an
exact selection of component options, and conversely. Hence a successful
inner invocation preserves the required price comparison whenever such
an assignment exists. It respects the exact rows and box and meets
the new bounds and relaxed block rows with error $\eta/16$. A failure
excludes an exact assignment for this query. These are precisely the
guarantees needed by the outer invocation. The known boxes give
polynomial bit bounds for all options and their contributions. For
each invocation the product of its linear cost denominators is a common
denominator of polynomial bit length. There are only two levels of
queries, so multiplying the two bounds in~\eqref{eq:select-time} and
the time per component query gives the stated running time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:positive}\textup{(i) and (ii)}]
When every row may be relaxed we have $k=1$ and $s_0\le s$.
When all block rows must be exact we have $k\le t$ and $s_0=0$.
Substitution in Corollary~\ref{cor:components} proves both bounds.
In part (ii) we can also answer each outer query directly by integer
optimization in at most $t$ variables. We impose the original block
rows and the query bounds exactly. Only the coupling loads enter
Lemma~\ref{lem:selection} as contributions, so the $A_i$ may have
entries of either sign.
\end{proof}

\section{Joint rounding with protected constraints}\label{sec:joint}

The algorithm in this section can handle arbitrarily large
coefficients on protected coupling rows. We count the distinct
columns on these rows across all blocks. On protected local rows we use a bound on the reduced
coefficients as in Lemma~\ref{lem:normalize}.

\begin{theorem}\label{thm:joint}
Suppose every unprotected row has the same positive integer target
$b_\circ$ and integer coefficients of absolute value at most
$b_\circ$. All coefficients and all protected row bounds may have
either sign. Let $r_0$ count
the unprotected coupling rows and let the integer $h_D$ bound the number of
distinct nonzero columns on the protected coupling rows. Suppose
the protected local rows have integral data after reduction, with
coefficient magnitudes bounded by an integer $B_0\le b_\circ$.
Use $B_0=0$ if there are no such rows.

For finite integer boxes, including fixed coordinates, and arbitrary
linear costs, we can return an integer point in the boxes that
satisfies every protected row, violates each remaining row by at
most $\eps b_\circ$ in its prescribed sense, and incurs no objective
loss, or correctly report exact infeasibility. The two running time
bounds are
\[
 f(r_0,t,B_0,h_D,1/\eps)\,N^{O(1)}
 \qquad\text{and}\qquad
 f(r_0,s,B_0,h_D,1/\eps)\,N^{O(1)} .
\]
Here $s$ counts all local rows in a block, including protected ones.
\end{theorem}

We prove both bounds with one algorithm. Its first step chooses
which sums of variables to keep integral in each block. With bounded
width we use each variable separately. With few local rows we group
columns whose contributions differ little and retain the sum in
each group. Either choice gives a projection of bounded dimension.

The main difficulty is that a small change in an aggregate constraint
can require a large, expensive change in individual variables. We
choose a few blocks whose possible changes span all directions of
aggregate change. We charge the other blocks for the corrections they
will require in these designated blocks. A first relaxation tests
whether the designated blocks can move as far as expected.
If the test fails we restrict their feasible regions and repeat
the choice. Otherwise we obtain several solutions that certify
room to make the corrections.
Simultaneous interpolation, proved in Appendix~\ref{sec:sim-interp},
shows that one can reserve this room and still meet the cost bound.
A second relaxation then finds one such solution directly.
The rest of this section gives the construction and proves
Theorem~\ref{thm:joint}.

\subsection{Representing the coupling rows and the blocks}

Negate the objective if necessary to minimize cost and clear its
denominators. Translate each box to have lower bound zero, adjusting
targets and the constant cost accordingly. We keep $b_\circ$ as
the error scale throughout. The translation changes no residual or
coefficient. We work at an integral cost threshold $C$. A successful
test must produce an admissible point of cost at most $C$. A failed
test must exclude every exact solution of cost at most $C$.
The cost threshold and the optimum in the proof refer to the
translated instance with the constant term removed.

Turn each unprotected coupling inequality into an equation by adding
a nonnegative integer slack with coefficient $1$ for an upper bound
and $-1$ for a lower bound. If $b$ is its translated target and
$v_{\min},v_{\max}$ are the extrema of the row over the boxes,
$\max(0,b-v_{\min})$ and $\max(0,v_{\max}-b)$ suffice as the respective
upper bounds. Put these zero-cost variables in a separate block with
zero protected coupling columns. Pad blocks by fixed zeros as needed
to width $T=\max(1,t,r_0)$. Write $P_i$ for the real polytope cut
out by the local rows and box in block $i$, and $A_i$ for its local
row matrix. A block with $P_i=\varnothing$ excludes exact feasibility.
The unprotected coupling equations are now $\sum_i V_i x_i=b$.

Let $D^*$ have as its columns the distinct nonzero columns of the
coupling matrix restricted to the protected rows, in a common order.
Write $e\le h_D$ for their number. For each variable the corresponding
column of $X_i$ is the unit vector indexing its column in $D^*$,
or zero if that column is zero. Thus $X_i x_i$ records one sum of
variables for each nonzero column. Define $\mathcal B\subseteq\R^e$
by imposing the protected coupling rows on $D^*v$, with their translated
targets. It suffices to keep $\sum_i X_i x_i\in\mathcal B\cap\Z^e$.
We use two maps
\[
 V'_i=\begin{pmatrix} V_i\\ X_i\end{pmatrix},
 \qquad
 W_i=\begin{pmatrix} V_i/b_\circ\\ X_i\end{pmatrix}.
\]
Their common number of rows is $m=\max(1,r_0+e)$, with a zero row
added if necessary. We have $\mx{W_i}\le1$. Our nominal real points
will meet the coupling conditions exactly. If rounding changes the
aggregate $X$ image by less than one in each coordinate and both
images are integral, they agree. Multiplying the unchanged total by
$D^*$ preserves every protected coupling left-hand side, regardless
of the signs or magnitudes of the entries of $D^*$.

\paragraph{Column classes.}
We use the idea of grouping nearby columns and preserving integral
class sums from Brinkop et al.~\cite{BCCJZ}. Here the columns in a
class must also agree on the protected rows.
Set $K_0=4\max(1,s+r_0)$ and $\eta=\eps/(32K_0)$.
Within each block, columns in the same class may differ by at most
$\eta b_\circ$ in each remaining entry.
Write $H_G x_G=\sum_{k\in G}x_k$ for the sum in a class $G$,
using subscripts $G$ to restrict vectors or matrices to the class.
For every class we will need access to
\begin{equation}\label{eq:joint-images}
 A_{iG}x_G,\qquad V'_{iG}x_G,\qquad H_G x_G,\qquad c_{iG}^Tx_G .
\end{equation}
We use two representations. In each, $p$ bounds the
number of classes per block and $d_0$ bounds the dimension of a
linear map $\pi_i$ from which all quantities in~\eqref{eq:joint-images}
can be recovered linearly.
\begin{itemize}
\item For the first bound of Theorem~\ref{thm:joint} use singleton
classes and the identity map, with $p=d_0=T$. No subdivision is
necessary, regardless of $s$.
\item For the second bound divide $[-b_\circ,b_\circ]$ into
$\lceil2/\eta\rceil$ equal intervals, assigning boundary points
consistently. Group columns by their intervals on the unprotected
rows and by their exact entries on protected rows. We may take
\[
 p=\lceil2/\eta\rceil^{s+r_0}(1+2B_0)^s(1+h_D).
\]
Use the map collecting~\eqref{eq:joint-images} for all classes,
with $d_0=p(s+m+2)$.
\end{itemize}
Both maps send integer points to integer points. We use the same
notation for the linear forms on the original variables and the
corresponding forms on projected points.

\begin{lemma}\label{lem:gc-iterate}
Let a real point lie in the boxes and have integer class sums.
One can make all variables integral while preserving the class
sums and boxes, without increasing the cost. The absolute change
in any local or coupling row is at most
$K_0\eta b_\circ=\eps b_\circ/32$. This bound holds also for the
contribution of each block to each coupling row. All protected
left-hand sides remain unchanged. Given a rational point this
takes polynomial time.
\end{lemma}
\begin{proof}
With singleton classes there is nothing to do. Otherwise
keep the class sums, the current left-hand sides of the unprotected
coupling rows, and initially all local left-hand sides and the contribution of
each block to each unprotected coupling row. Fix integral entries
and restrict the others to their floor and ceiling. Take a vertex
of minimum cost, repeat the fixing and restrictions, and discard
the local equations and the equations on individual coupling
contributions of any block with at most $K_0$ remaining fractional
entries. Reoptimize after each removal. In a discarded block, at
most $K_0$ entries can still move, each by at most one unit in total.
Since each class sum stays fixed, subtracting its representative
column bounds the change in each discarded row by $K_0\eta{b_\circ}$.

When no further removal is possible, let $F$ be the number of
fractional entries at a vertex. There are at most $F/2$ class
equations involving them, since no class contains a single
fractional entry. Each active block has more than $K_0$ fractional
entries. The active blocks thus contribute at most
$(s+r_0)F/(K_0+1)$ independent rows on these entries. At a vertex
the equations have rank $F$ on the fractional entries, since a
nonzero kernel direction would allow a small perturbation in both
directions within the unit intervals. Hence
\[
 F\le r_0+F/2+(s+r_0)F/(K_0+1)\le r_0+3F/4,\qquad F\le4r_0\le K_0.
\]
Within each class round the requisite number of cheapest fractional
entries up and the others down. This minimizes the cost on the
current unit intervals with that class sum. Subtracting the class
representatives gives the same error bound for the coupling rows
and for all still active equations. A protected left-hand side is
a linear function of the preserved class sums. All earlier optimizations
preserved feasibility of the preceding point, so no cost increased.
The new variable bounds have integer endpoints of polynomial
bit length. Each removal discards one block's equations permanently,
so there are at most linearly many linear programs.
\end{proof}

\subsection{Rounding the sums in several solutions}\label{sec:joint-samples}

We will combine $q$ sample solutions into $q$ new solutions,
preserving the total cost over all of them. The combination weights
may depend on the block and the output. Different variables in
a single class may have very different costs, so preserving the
total of the class over the outputs does not by itself preserve cost.
We give two ways to keep the total of each original variable.

Here is an example of the extra coordinates in the first construction. Two
variables in one class have values $(3,1,3)$ and $(2,1,2)$
in three samples. Each variable contributes one unit in all
three samples. The first contributes two further units, and
the second one further unit, in samples one and three only.
We can therefore keep one sum for the two units common to all
samples and one sum for the three remaining units. In a convex
combination of the samples the latter sum is shared by the
variables in the ratio $2:1$. If we round the latter sum in
each output, retain its total over the three outputs and split
each rounded sum in the same ratio, then the total of each
variable is preserved as well.

\begin{lemma}\label{lem:gc-layers}
Let $u_i^1,\ldots,u_i^q$ be integer samples in the box of block
$i$. One can construct, for each block, at most
$P=p(2^q-1)$ extra real coordinates, denoted collectively by $Y_i$,
with integer values in the samples, and a matrix $U_i$ with $m$
rows and entries of magnitude at most one, with the following
property.

For each $i,j$ let $(x_i^j,Y_i^j)$ be a convex combination of
the extended samples in block $i$. Suppose the integer vectors
$y_i^j$ satisfy, for $0<\tau<1$ and $0<\nu<1$,
\begin{align*}
 \|y_i^j-Y_i^j\|_\infty&\le\tau,&
 \sum_{j=1}^q y_i^j&=\sum_{a=1}^q Y_i(u_i^a),&
 \left\|\sum_iU_i(y_i^j-Y_i^j)\right\|_\infty&\le\nu .
\end{align*}
Here $Y_i(u_i^a)$ denotes the coordinates assigned to sample $a$.
There are real points $v_i^j$ in the original boxes with integer
class sums such that
\begin{align*}
 \sum_{j=1}^q v_i^j &=\sum_{a=1}^q u_i^a,&
 \|A_i(v_i^j-x_i^j)\|_\infty&\le P\tau b_\circ,\\
 \|W_i(v_i^j-x_i^j)\|_\infty&\le P\tau,&
 \left\|\sum_iW_i(v_i^j-x_i^j)\right\|_\infty&\le\nu .
\end{align*}
On a protected local row the bound improves to $B_0P\tau$.
In particular the sum of the costs over the outputs equals the
sum of the original sample costs.
\end{lemma}
\begin{proof}
Fix a block and suppress its index.
For coordinate $k$ write the distinct positive values among
$u_k^1,\ldots,u_k^q$ in increasing order and prepend zero,
obtaining
$0=d_{k0}<d_{k1}<\cdots<d_{k m_k}$. For each $1\le b\le m_k$
create a variable of width $w_{kb}=d_{kb}-d_{k,b-1}$, with the
same column and cost as $k$. It takes its full width in the samples
with indices in
$S_{kb}=\{a:u_k^a\ge d_{kb}\}$ and zero elsewhere.
Its sum with the other variables of coordinate $k$ recovers that
coordinate in every sample. These new variables can be varied
independently within their intervals because the sum of their
widths is at most the original upper bound.

Group these variables by the original column class and the nonempty
subset $S_{kb}$. There are at most $p(2^q-1)=P$ groups. For a group $G$ put $M_G=\sum_{(k,b)\in G}w_{kb}$.
Add the group sum as an extra coordinate $Y_G$, and put
\[
 U_G=\frac{1}{M_G}\sum_{(k,b)\in G}w_{kb}W_{\cdot k}.
\]
In particular $| (U_G)_a|\le1$ for each row $a$.
All the variables of $G$ take their full widths in exactly the
same samples. Hence in every convex combination the amount in
variable $(k,b)\in G$ is exactly $w_{kb}Y_G/M_G$.

In output $j$ replace this last amount by $w_{kb}y_G^j/M_G$.
Since $0\le Y_G^j\le M_G$ and $\tau<1$, integrality gives
$0\le y_G^j\le M_G$. The new group sum is $y_G^j$. Since each
class is a union of groups, its sum is integral as well. Recombine
the variables for each original coordinate to obtain $v^j$.
The sum condition on $y_G^j$ ensures that every original coordinate
has its original sum over the outputs. The sum of absolute changes
in one group is exactly $|y_G^j-Y_G^j|$. Thus its contribution to
a local row changes by at most $\tau b_\circ$, or $B_0\tau$ on a
protected row. Its change under $W$ is $U_G(y_G^j-Y_G^j)$.
Summing gives the individual bounds. By the assumed aggregate
bound on the $U_i$ images, the total change under $W$ is at
most $\nu$ in each coordinate.
\end{proof}

For the comparatively few designated blocks we need a second way to
round the sum in a class of columns. In these blocks all outputs
use the same matrix of interpolation coefficients.

\begin{lemma}\label{lem:gc-assign}
Let $u^1,\ldots,u^q$ be real vectors in a box $[0,w]$, each with
integer coordinate sum $h_a=\sum_k u_k^a$. Suppose
$\bar u^j=\sum_a\Lambda_{ja}u^a$ with $\Lambda$ doubly stochastic.
Let $y_j$ be integers with
\[
 \sum_j y_j=\sum_a h_a,\qquad
 |y_j-\sum_k\bar u_k^j|\le\tau,\quad q\tau<1 .
\]
There are vectors $v^j\in[0,w]$ of sums $y_j$ such that
$\sum_j v^j=\sum_a u^a$ and $\|v^j-\bar u^j\|_1\le2q\tau$
for every~$j$.
\end{lemma}
\begin{proof}
For each subset of $l$ output indices the corresponding sum of
the entries of $\Lambda h$ is at most the sum of the $l$ largest
$h_a$. Indeed the coefficients on $h_a$ lie in $[0,1]$ and sum to
$l$. The same inequality holds for $y$, since both sides are then
integral and the change is less than one. In particular $y$ is
nonnegative, by considering complements of singletons.

Put $s_k=\sum_a u_k^a$. The sum of the $l$ largest $h_a$ is at
most $\sum_k\min(lw_k,s_k)$ by the original matrix of entries.
Consequently a transportation table with row sums $y_j$, column
sums $s_k$ and entry bounds $[0,w_k]$ exists. Indeed these are
exactly the cut conditions in the network with capacity $y_j$ from
the source to row $j$, capacity $w_k$ from that row to column
$k$, and capacity $s_k$ from the column to the sink. For a fixed
set of $l$ rows on the source side, taking the cheaper side for
each column gives the displayed sum in addition to the capacities
of the rows on the sink side.

Compare such a table with the table $\bar u$. Orient each increase
from its row to its column and each decrease in reverse, with
weight equal to the absolute difference. Remove directed cycles
by canceling a minimum weight around each cycle. This leaves the
required differences in the margins unchanged and moves entries
towards their previous feasible values. The remaining flow splits
into simple paths between rows, of total weight at most $q\tau$
since each row imbalance has magnitude at most $\tau$. No path
uses more than two edges at one row. The total change in any
row is therefore at most $2q\tau$ as claimed.
\end{proof}

\subsection{Rounding a mixture of options at controlled prices}
\label{sec:cvg-round}

We next give a procedure used in both relaxations. Each block outside
the designated set, called an ordinary block, must choose one option. An option has a signed price $p_i$,
a vector $w_i$ with entries in $[-2,2]$, and possibly other,
larger, coordinates. The relaxation constrains sums of these
coordinates and can require some sums to be integral. An option
set is a bounded mixed integer linear system. We assume that
linear optimization over it, also with extra linear restrictions,
is available. Section~\ref{sec:joint-implementation} verifies
this assumption and explains how we solve the relaxations.

Fix $0<\delta<1$. We allow convex combinations of options
independently in each ordinary block, with additional restrictions
depending on a finite set of guesses. Two properties are needed.
\begin{enumerate}
\item Every choice of one option per block that we need to retain
is feasible in at least one of the relaxations if it satisfies the
aggregate conditions. It suffices to retain assignments of polynomial
bit length, up to a parameter factor, as shown in
Section~\ref{sec:joint-implementation}.
\item Given a feasible mixture in any relaxation, we can select
one option per block so that the sum of prices does not increase
and the sum of the $w_i$ changes by at most $\delta$ in each
coordinate. The other sums may change. The price formula and
the designated blocks will account for these changes.
\end{enumerate}
If there are no ordinary blocks both conclusions are immediate.

We will use two subdivisions. The first assigns a label
to each option so that the vectors $w_i$ of options with the
same label are close. It allows us to choose the
cheapest option with a given label in a few blocks. The second subdivision is finer.
It allows us to transfer a fraction of an option to a different
block while controlling both its vector and its additional
price. We explain below why the total weight transferred is
bounded independently of the number of blocks.

\paragraph{Labels and price guesses.}
Let $d_1\ge1$ bound the number of aggregate coordinates, including
the coordinates of $w$ and the price, before introducing the
label totals below. Use a regular grid to cover the common box
of $w$ by $P'$ closed boxes of side at most
$\eta'=\delta/(4(d_1+1))$. Each box is a label, and an option on a
boundary may take any compatible label. For each nonempty label $c$
of block $i$ compute its minimum price $b_{ic}$ and an attaining
option. The additional price $p_i-b_{ic}$ is nonnegative.
Guess $H_0=0$ if all additional prices in the assignment to be
retained are zero. Otherwise guess a power of two $H_0$ such that
the largest additional price belongs to $[H_0/2,H_0]$, and a block
$i_0$ and label $c_0$ attaining such a price. The price bit bound
below ensures polynomially many guesses times a parameter factor.

Restrict all additional prices to at most $H_0$. For $H_0>0$ force
the specified block to use $c_0$ with additional price at least
$H_0/2$, and give this block its own group. Put $J'=2P'd_1$.
Subdivide the box of each label times $[0,H_0]$ by a regular grid into closed fine boxes of
side at most $\delta/(4J')$ on the $w$ coordinates and $H_0/(4J')$
on the additional price. Omit the price coordinate for $H_0=0$.
Group the remaining ordinary blocks by the lists of fine boxes
attainable by their restricted options, one list per label.
The number of groups depends only on $d_1$ and $1/\delta$, since
these bound the number of fine boxes. In particular the subdivision
of $[0,H_0]$ uses at most $4J'$ intervals even for very large $H_0$.

\paragraph{Integral label totals.}
Allow convex combinations of restricted labeled options in
each block, imposing the aggregate conditions on the averages.
Require the total weight of each label in each group to be
integral. With the correct guesses, any assignment to be retained
uses one label per block, so these conditions hold.

Fix the aggregate values of a feasible mixture, including all
label totals, and take a basic solution on a finite support of
options, with one normalization equation per block. We claim
that at most $J'$ block-label weights are fractional, where
each weight sums the option weights for that pair. To see this,
use in each group the bipartite graph of the fractional weights, with blocks
on one side and labels on the other. All incident degrees are at
least two by integrality of margins. In a component with $a$ blocks,
$b'\le P'$ labels and $e$ edges there are $\ell'=e-a-b'+1\ge1$
independent margin-preserving changes, by taking a spanning tree.
Since $2a\le e$, we have $e\le2P'\ell'$. In each perturbation
keep the option proportions within a block-label pair fixed.
The sum of these dimensions is at most $d_1$, as otherwise a
nonzero two-sided perturbation would keep the aggregate values
as well. This proves the bound.

\paragraph{Selecting individual options.}
Keep the integral block-label weights fixed. For the other
pairs use a minimum-cost transportation problem on their
fractional support with prices $b_{ic}$ and both margins fixed.
The old weights are feasible, so the weighted sum of label
minima cannot increase. An optimal
vertex is integral by the same graph argument with no additional
rows. For each group and label, transfer the old
fractional weights to the blocks newly receiving that label.
For each portion of an option transferred, use a receiving option
in its original fine box. Equality of the lists guarantees such
an option. At most $J'$ units are moved, so the aggregate $w$
changes by at most $\delta/4$ per coordinate and total additional
price increases by at most $H_0/4$. For $H_0>0$ replace the reserved
block's mixture by its stored minimum-price option for $c_0$.
This block was untouched by the transportation. The lower
bound $H_0/2$ was a requirement only in the relaxation. We may
now drop it, since the stored option meets the original local
conditions and the label restriction. The replacement
saves at least $H_0/2$ and changes each aggregate coordinate of
$w$ by at most $\eta'$. For $H_0=0$ the additional prices were
zero throughout.

Each block now uses a single label. Minimize total price over
the remaining finite supports at a vertex with the new sum of
$w$ fixed. At most $d_1$ blocks still mix options, since each such block
allows an independent two-sided change before fixing the aggregate.
Choose a cheapest supported option in each of them. The price
does not increase and the aggregate $w$ changes by at most $d_1\eta'$
per coordinate. Thus $\delta/4+(d_1+1)\eta'\le\delta$ proves all
claims. The restrictions arising from guesses of additional prices
were needed only to construct the relaxation.

\subsection{Directions for correcting the coupling totals}

We return to the block projections. Both relaxations use the
following parameters. The number of samples is $q=2md_0+1$.
With $P=p(2^q-1)$ as in Lemma~\ref{lem:gc-layers}, let
\[
 \nu=\eps/32,\qquad
 \tau=\frac{\min\{\eps,1/\max(1,B_0)\}}{128mqP}.
\]
Use the denominator bound $Q$ of Lemma~\ref{lem:sim-interp}
for $q$ samples,
$P$ integer coordinates, $2m$ real aggregate coordinates,
$m$ bounded aggregate coordinates, at most $m$ designated
blocks and tolerances $\tau,\nu$. The precise maps will be
specified below. Unused rows are zero. Finally set
\[
 \gamma=\frac1{128p d_0Q},\qquad
 L=\lceil 2/\gamma\rceil,\qquad
 \delta=\min\{\gamma/m,\tau/(2mL),\nu\}.
\]
In particular $q\tau<1$. These parameters are all fixed before
examining the numerical ranges in the instance.

\paragraph{Residues.}
Branch on the residue of the integral vector $\sum_i X_i x_i$
modulo $Q$, using at most $Q^e$ branches. The samples within
one branch will all have this residue. The common weights specifying
the aggregate images in~\eqref{eq:si-images} have denominator
dividing $Q$. Interpolating these sums therefore preserves integrality,
even though the actual weights within ordinary blocks may be real.
No residue condition is needed
for the output.

Within one branch maintain polytopes $C_i\subseteq\pi_i(P_i)$,
initially equal to the full projections. We retain all exact
solutions of cost at most $C$ in the branch. Reject an empty
$C_i$. We use linear programming with the original variables
to optimize on the projections and to lift projected points.
Whenever we choose a representative or reference point we
can take a vertex in the corresponding extended description.

\paragraph{A basis of directions.}
We construct a $2$-approximate barycentric spanner by the determinant
exchanges of Awerbuch and Kleinberg~\cite[Proposition~2.5]{AK}.
From the sets
$V'_i(C_i-C_i)$ choose a basis $B=(B_1,\ldots,B_\ell)$ of the span
of their union such that every element of the union has basis
coordinates of magnitude at most two. Start with independent
members by testing for a nonzero projection outside the current
span, using linear programming on each $C_i$. Then replace a
basis element whenever the corresponding absolute coordinate can
exceed two on some set, taking a maximizing difference of vertices.
The absolute determinant on a fixed set of $\ell$ independent rows
more than doubles at each replacement. The determinant bit bounds
proved below give a polynomial number of replacements times a
parameter factor.

Each basis vector is $B_j=V'_{i_j}d_j$, where $d_j$ is a difference
of two points of $C_{i_j}$. Store both endpoints and their
representatives in the original boxes. Designate the distinct
blocks $i_j$, calling all other blocks ordinary. At most
$\ell\le m$ blocks are designated, even if some contribute
several directions.
If $\ell=0$ the aggregate $V'$ image is constant. Test it
directly and minimize cost independently in each block with
$x_i\in P_i$, $\pi_i(x_i)\in C_i$ and integer class sums. If the threshold
is reached apply Lemma~\ref{lem:gc-iterate}. If any test fails
discard the branch. These independent
problems need only $p$ integer variables per block.

For $\ell>0$ denote by $R$ the map adding the directions $d_j$
in the corresponding designated projections, so that a change
$R\theta$ there changes the sum of the $V'$ images by $B\theta$.
Let $H$ denote the map extracting all class sums from
the designated projections. Put $R_H=HR$. For an ordinary block, with $r_i\in C_i$
fixed, write
\[
   B t_i(x_i)=V'_i x_i-V'_i r_i,\qquad
   \|t_i(x_i)\|_\infty\le2
      \quad (\pi_i(x_i)\in C_i).
\]

\paragraph{Two cases for a designated class.}
For a designated class $G$ inspect the two original representatives
of each direction $d_j$ in its block. For a pair of representatives
$u^+,u^-$ compute
$\sum_{k\in G}\max(0,u_k^+-u_k^-)$, in both orders.
Call the class large if some such number $D_G$ is at least $L$.
Otherwise call it small. These names refer only to this test.
For each large class choose a witnessing pair and put
\[
   (e_G)_k=\max(0,u_k^+-u_k^-)/D_G\quad(k\in G),\qquad
   g_G=c_{iG}^T e_G .
\]
The vector $e_G$ has sum one. If a box point uses both
representatives with coefficients at least $\gamma$ in a convex
combination, its coordinates in $G$ can be changed by
$\lambda e_G$ for any $|\lambda|\le\gamma D_G$ within the box.
Indeed the available amount downwards on coordinate $k$ is at
least $\gamma u_k^+$ and the available amount upwards is at
least $\gamma(w_k-u_k^-)$, where $w_k$ is its upper bound.
Both amounts are at least $\gamma D_G(e_G)_k$.
The cost of this change is $g_G\lambda$. Set $g_G=0$ for the
small classes. Write $g$ for the vector of all these $g_G$,
indexed by classes of designated blocks.

For a small class, the restriction of each stored difference to
that class in the original coordinates has $\ell_1$ norm less
than $2L$. Thus a correction $R\theta$ with
$\|\theta\|_\infty\le\delta$ changes its projected sum by
at most $2Lm\delta\le\tau$. Its local and unprotected coupling contributions
change by at most $\tau{b_\circ}$, and its $X$ contributions by
at most $\tau$. On a protected local row the bound is
$B_0\tau$. These estimates do not bound the change in cost.
We will leave the actual variables on this class unchanged
during the corrections, and charge their unchanged cost.

\paragraph{Charging for the corrections.}
Let $c_L$ denote the functional adding the cost coordinates of
the large designated classes only. In each ordinary option we use
a nominal point $x_i\in P_i$ with $\pi_i(x_i)\in C_i$, and a box point
$z_i$ with integral class sums, whose cost is charged.
Write $p_*$ for the number of classes in the designated blocks,
counting each block separately. Thus $p_*\le mp$.
In an ordinary option introduce an integer vector $k_i$ such that
\[
             f_i=R_Ht_i(x_i)-k_i\in[0,1]^{p_*}.
\]
Use the bounded vector and the price
\begin{align}
  w_i&=(t_i(x_i),f_i,W_i(z_i-x_i)),\notag\\
  p_i&=c_i^Tz_i-(c_L-g^TH)R t_i(x_i)-g^T k_i .
           \label{eq:gc-price}
\end{align}
The aggregate program requires the ordinary sum of the $k_i$ to be integral.
For a single option one may always choose $k_i$ by taking floors.
A mixture can have fractional average $k_i$ in individual blocks.
If rounding the ordinary mixtures changes the sum of the $w_i$ by
$(E,F,G')$ and the sum of $k_i$ by $K$, then
\begin{equation}\label{eq:gc-arithmetic}
                 R_H E=K+F,\qquad K\text{ is integral}.
\end{equation}
We will use $\|E\|_\infty,\|F\|_\infty,\|G'\|_\infty\le\delta$.
Rounding changes the ordinary $V'$ image by $BE$, so we will
subtract $RE$ from the designated projections. Their class sums
then change by $-R_HE$. Subtracting $K$ from the intended integer
sums instead leaves a discrepancy of only $F$ by~\eqref{eq:gc-arithmetic}.
For a small designated class $|K_G|\le\tau+\delta<1$, hence
$K_G=0$.

To explain the price formula, suppose that $a_*$ is a nominal
designated projection and $\zeta$ its intended vector of integer
class sums. On the large classes charge
\begin{equation}\label{eq:gc-charge}
      c_L a_*+g^T(\zeta-Ha_*) .
\end{equation}
When the correction replaces $a_*$ by $a_*-RE$ and $\zeta$ by
$\zeta-K$, this charge changes by
$-(c_L-g^TH)R E-g^T K$. That change plus the change in the
ordinary costs is precisely the change in the sum of the
ordinary prices. Equivalently, writing
$p_i=c_i^Tz_i-c_LRt_i(x_i)+g^Tf_i$ makes the identity explicit,
\[
  \text{change in total price}
    =\text{change in ordinary cost}-c_LRE+g^TF,
       \qquad F=R_HE-K .
\]
The separate cost on the small classes stays fixed. Thus rounding
at nonincreasing total price suffices.

For example, suppose there is one correction direction and
$R_H=2a$ for a single variable of unit cost seven.
For arbitrarily large $a$, the errors $E=1/a$ and $F=0$ require
an integer correction of $-2$. This saves fourteen. The ordinary
costs may increase by ten while the total price still decreases by four.

\subsection{Finding samples and reserving room for corrections}

\paragraph{First relaxation.}
Use the procedure of Section~\ref{sec:cvg-round} for the ordinary
options, with the vectors and prices in~\eqref{eq:gc-price}.
In this first relaxation require $x_i=z_i\in P_i$,
$\pi_i(x_i)\in C_i$ and integer class sums in ordinary options.
For each designated block require its entire projected point
in $C_i$ to be integral. This is possible
for every exact witness since its projection is integral. Impose on the averages the nominal
coupling equations and membership of the aggregate $X$ image
in $\mathcal B$ and the prescribed integral residue class.
Impose the cost threshold on the original costs, and the
integrality requirement on the ordinary sum of $k_i$.
The sum of the $t_i$ is determined by the aggregate $V'$ image
of the ordinary blocks because $B$ has independent columns and
the reference points are fixed. Thus the original costs can be
recovered from the aggregate coordinates and the prices. The
bounded vectors $w_i$ in the first relaxation have zero last
component.

Let $\mathcal M$ denote the union of these relaxations over all
price guesses. Every exact solution of cost at most $C$ in this
residue class is retained. If the union is empty, discard the
branch. Otherwise let $S_i$ be the set of projected points of
designated block $i$ attained in $\mathcal M$. Each such set is
finite by boundedness and integrality. Optimization over the
union gives linear optimization over $S_i$.

\paragraph{Shrinking a designated polytope when necessary.}
For each designated $i$ take a basis of differences
\[
  v_{ij}=a_{ij}^+-a_{ij}^-,\qquad a_{ij}^\pm\in S_i,
       \qquad 1\le j\le l_i\le d_0 ,
\]
for the span of $S_i-S_i$, with all coordinates of every difference
in this basis of magnitude at most two. The determinant replacement
algorithm for $B$ applies, using optimization over $S_i$ in place
of optimization over $C_i$. Store a complete solution of
$\mathcal M$ for each of the two endpoints of every difference.
The solutions for different endpoints need not be the same.
Requiring all designated blocks to attain their individual
extreme values simultaneously could make the coupling equations
infeasible.
If the affine hull of $S_i$ is smaller than that of $C_i$, intersect
$C_i$ with the affine hull of $S_i$, using also a point of $S_i$
when $l_i=0$. Restart with the new projections, recomputing
the basis $B$, the designated blocks and their prices.

Otherwise express points of $C_i$ in the basis $v_{ij}$ relative to
any point of $S_i$. When $l_i=0$ no further test is required.
If the width of $C_i$ in any of these coordinates exceeds $8d_0$,
intersect $C_i$ with the box $[-2,2]^{l_i}$ in these coordinates,
and restart. Every point of $S_i$ survives. This step reduces
the volume of $C_i$ in its affine hull by at least a factor of two.
Indeed, a slab of width four contains at most four times the maximum
section volume perpendicular to its coordinate, in these coordinates.
Joining a maximizing section to points on the two supporting
hyperplanes gives two cones of total volume equal to the full width
times that section volume divided by $l_i$. The ratio of volumes
is therefore at most $4l_i/(8d_0)\le1/2$. Volume ratios are invariant
under the coordinate change.

When no reduction applies we have
\begin{equation}\label{eq:cvg-width}
 d\in C_i-C_i\quad\Longrightarrow\quad
 d=\sum_{j=1}^{l_i}\theta_j v_{ij},\quad |\theta_j|\le8d_0 .
\end{equation}
We justify the bound on the number of restarts
in Section~\ref{sec:joint-implementation}.

\paragraph{Provisional corrections.}
Choose $q$ solutions of the union, with separate slots for all
stored endpoints in all designated blocks and with repetitions
in unused slots. There are at most $2md_0<q$ endpoints to
store. In solution $j$ write $b_*^j$ for the concatenated
designated projection, with components $b_i^j$, and retain
a representative in the original box in every designated block. The class sums of these
representatives are integral. Round the ordinary options to one
per block with the changes $E^j,F^j,K^j$ of~\eqref{eq:gc-arithmetic}
and no increase of the sum of prices. Denote the selected
ordinary points by $u_i^j$. The nominal designated projection
and the provisional integer vector of class sums are
\[
              a_*^j=b_*^j-RE^j,\qquad
              \zeta^j=H b_*^j-K^j .
\]
By~\eqref{eq:gc-arithmetic} we have $\zeta^j-Ha_*^j=F^j$.
The change $-RE^j$ in designated projections cancels the change
$BE^j$ in the ordinary $V'$ image. The nominal points therefore
satisfy the coupling equations and have an integral aggregate $X$
image in $\mathcal B$ with the specified residue. The cost inequality is
\begin{equation}\label{eq:gc-firstcost}
  \sum_{i\ \mathrm{ordinary}} c_i^Tu_i^j+
  c_L a_*^j+g^T(\zeta^j-Ha_*^j)+c_S b_*^j\le C ,
\end{equation}
where $c_S$ is the sum of the cost coordinates of the small
designated classes. This follows from~\eqref{eq:gc-charge} with
initial point $b_*^j$ and initial sums $H b_*^j$.

For these provisional corrections we allow the designated points
to leave their projected regions. The next step restores membership
while retaining room for a second correction.

\paragraph{Interpolation on the ordinary and designated blocks.}
The next argument proves the existence of an assignment that
will be retained in the second relaxation. For each $j$ apply
Lemma~\ref{lem:gc-iterate} to the ordinary blocks alone at $u_i^j$.
These points have integer class sums. We obtain integer samples
$\widetilde u_i^j$ in their boxes, of no greater total ordinary cost.
In every ordinary block the local change and its individual
coupling change are at most $\eps{b_\circ}/32$. The aggregate
coupling change over the ordinary blocks satisfies this same
bound, and protected rows and the $X$ images stay fixed.

The ordinary samples now have two components. The first
component $u_i^j$ still gives the prescribed coupling totals
together with the nominal designated projections. The second
component $\widetilde u_i^j$ supplies integer samples at no
greater total ordinary cost. We must control the change from
the first to the second component and also the subsequent
rounding of the extra coordinates. We therefore apply
Lemma~\ref{lem:sim-interp} with the following maps.
\begin{itemize}
\item In each ordinary block pair the nominal $u_i^j$ with
$\widetilde u_i^j$ and its extended coordinates from
Lemma~\ref{lem:gc-layers}. The integer forms simply project
onto these extra coordinates. The real aggregate map records $V'_i u_i^j$ and
$W_i(\widetilde u_i^j-u_i^j)$. The bounded aggregate map on the
integer forms is the matrix $U_i$ from Lemma~\ref{lem:gc-layers}.
\item In each designated block pair the corresponding parts of
$a_*^j$ and $\zeta^j$. Use $\zeta^j$ for the integer forms, the $V'$ image
of $a_*^j$ and a zero second component for the real aggregate
map, and zero for the bounded aggregate map.
\end{itemize}
Zero padding gives exactly the dimensions chosen for $Q$.
The lemma gives a number $\beta\in[1/Q,1/(2q)]$ with $Q\beta\in\Z$
and the mixing matrix
\[
           \Lambda=(1-q\beta)I+\beta\mathbf1\mathbf1^T .
\]
Its entries are at least $1/Q$ and its row and column sums are
one. The designated samples and the totals of the real aggregate
maps are mixed according to $\Lambda$. In an ordinary block the
lemma may use different convex weights for each output, while
controlling the errors in rounding the integer forms. The sum of
these forms over all outputs is preserved in each block. In output $j$ denote the ordinary
nominal points by $x_i^j$, the designated nominal projection by
$a_*^{\prime j}$, and the nearby integer designated class sums
by $\zeta^{\prime j}$. Thus
\[
 a_*^{\prime j}=\sum_b\Lambda_{jb}a_*^b,\qquad
 \left\|\zeta^{\prime j}-\sum_b\Lambda_{jb}\zeta^b\right\|_\infty
 \le\tau,\qquad
 \sum_j \zeta^{\prime j}=\sum_b \zeta^b .
\]
Consequently $\|\zeta^{\prime j}-Ha_*^{\prime j}\|_\infty\le
\tau+\delta\le2\tau$.
The nominal aggregates satisfy the unprotected coupling equations.
The aggregate $X$ images lie in $\mathcal B$ by convexity.
For integrality, write $v_b$ for the nominal aggregate $X$ image
of sample $b$. The new image in output $j$ is
$v_j+\beta\sum_b(v_b-v_j)$. Each difference is divisible by $Q$
and $\beta Q$ is integral.

On the ordinary blocks apply Lemma~\ref{lem:gc-layers} to the extended second components.
The resulting box points $z_i^j$ have integer class sums, and
$x_i^j\in P_i$, $\pi_i(x_i^j)\in C_i$ by convexity. For every output,
\begin{align}
 \|A_i(z_i^j-x_i^j)\|_\infty
 &\le (\eps/32+P\tau){b_\circ},\notag\\
 \|W_i(z_i^j-x_i^j)\|_\infty
 &\le \eps/32+P\tau,\notag\\
 \left\|\sum_{i\ \mathrm{ordinary}}W_i(z_i^j-x_i^j)\right\|_\infty
 &\le\eps/32+\nu .\label{eq:gc-ordinary}
\end{align}
For the individual bounds the interpolated points before rounding
are convex combinations of the paired samples, whose two components
have the stated initial deviations. A change of at most $\tau$
in each of at most $P$ sums then gives the first two bounds.
The aggregate bound uses the second component of the real
aggregate map to preserve the initial aggregate deviations under
the interpolation. The layer construction controls the subsequent
change by $\nu$. In each protected local row the sharper bound
$B_0P\tau$ holds because its initial deviation was zero.
The conservation assertion of Lemma~\ref{lem:gc-layers} gives
\[
  \sum_j\sum_{i\ \mathrm{ordinary}} c_i^Tz_i^j
  =\sum_j\sum_{i\ \mathrm{ordinary}} c_i^T\widetilde u_i^j
  \le\sum_j\sum_{i\ \mathrm{ordinary}} c_i^Tu_i^j .
\]

\paragraph{Room for the designated corrections.}
For a designated block $i$ let $h_i$ be the number of large
classes there and $\kappa_i=2h_i\gamma$. If $h_i>0$, denote by
$b_i^0$ the average of the $2h_i$ projected endpoints of the
pairs witnessing these classes, including repetitions. For
$h_i=0$ take any $b_i^0\in C_i$. For every output $j$ we claim
that
\begin{equation}\label{eq:gc-room}
  (a_*^{\prime j}+R\theta)_i\in
  \kappa_i b_i^0+(1-\kappa_i)C_i
       \qquad(\|\theta\|_\infty\le\delta).
\end{equation}
Write $\bar b_i=\sum_b\Lambda_{jb}b_i^b$ and
$\bar E=\sum_b\Lambda_{jb}E^b$. It suffices to show
\[
  \bar b_i+
  \frac{\kappa_i(\bar b_i-b_i^0)+(R(\theta-\bar E))_i}
       {1-\kappa_i}\in C_i .
\]
Each of $\bar b_i-b_i^0$ and the relevant $d_j$ is in $C_i-C_i$.
By~\eqref{eq:cvg-width} the coordinates of the fraction in the
stored basis of differences of $S_i$ have magnitude at most
\[
    \frac{8d_0(\kappa_i+2m\delta)}{1-\kappa_i}\le\frac1Q
\]
by the choices of $\gamma,\delta$. Each basis difference uses two
separately reserved slots of the samples. Both slots have weight
at least $1/Q$ in $\bar b_i$. Adding the indicated multiple of
each difference therefore transfers weight between its two slots
within a convex combination. This proves~\eqref{eq:gc-room}.
In particular the projected point there has an original
representative in its box using at least $\gamma$ of each of
the chosen representatives of the witnessing pairs. One obtains
it by lifting the point of $C_i$ in the right-hand side and
taking the indicated mixture in original variables.

For the large classes use~\eqref{eq:gc-room} at $\theta=0$,
and in each such class add
$(\zeta_G^{\prime j}-H_G a_*^{\prime j})e_G$ to this representative.
This preserves the box because $2\tau\le\gamma D_G$. It realizes
both the integer class sum and the cost~\eqref{eq:gc-charge} on
these classes. In any one of them the local contributions change
by at most $2\tau{b_\circ}$, the protected local contributions by
at most $2\tau B_0$, and the $W$ contributions by at most
$2\tau$, compared with their nominal values.

For a small class, $K_G^b=0$ in every sample, so
$\zeta_G^b=H_G b_*^b$. Apply Lemma~\ref{lem:gc-assign} to the
original representatives of the $b_*^b$ restricted to this
class, with target sums $\zeta_G^{\prime j}$. We obtain box points
of these sums whose total cost over the outputs is exactly the
sum of the original costs on the class. In each output their
distance in $\ell_1$ from the uncorrected mixture of the
representatives is at most $2q\tau$. The projection of this
mixture differs from the nominal projection by $R\bar E$ on
the class. The deviations of the actual contributions from
their nominal values are consequently bounded by
\begin{equation}\label{eq:gc-small}
 (2q+1)\tau\,\cdot
 \begin{cases}
 b_\circ & \text{on unprotected local rows},\\
 B_0     & \text{on protected local rows},\\
 1       & \text{on rows of } W .
 \end{cases}
\end{equation}

The sum of the charges~\eqref{eq:gc-charge} over the outputs
is unchanged, by the column sums of $\Lambda$ and conservation
of the class sums $\zeta$. Costs on the small classes are conserved by
the transportation argument. The sum of ordinary costs has
not increased. Summing~\eqref{eq:gc-firstcost} thus shows that
at least one output has total cost at most $C$.

\subsection{Computing an admissible solution}

\paragraph{The second relaxation.}
The preceding existence proof does not require the interpolation
to be computed. Solve a second union of the relaxations of
Section~\ref{sec:cvg-round} for one output. Use the same bounded
vectors and prices~\eqref{eq:gc-price}. Require the following
conditions.
\begin{itemize}
\item In an ordinary option $x_i\in P_i$ and $\pi_i(x_i)\in C_i$,
while $z_i$ is in its box with integral class sums. Impose the two individual
bounds in~\eqref{eq:gc-ordinary} and the protected local bound
$B_0P\tau$. Impose the last bound in~\eqref{eq:gc-ordinary}
on the aggregate of the ordinary options.
\item In the designated blocks take real nominal projections
$a_*$ and integer class sums $\zeta$ with
$\|\zeta-Ha_*\|_\infty\le 2\tau$. Impose~\eqref{eq:gc-room} with
$a_*$ in place of $a_*^{\prime j}$. By convexity it suffices to
use the $2^\ell$ corners of the indicated cube. On each small
class use explicit original variables in the box with the
specified sum and bounds~\eqref{eq:gc-small} relative to $a_*$.
Charge their actual costs. Charge~\eqref{eq:gc-charge} for
the large classes.
\item Impose the nominal coupling equations, membership of
the nominal aggregate $X$ image in $\mathcal B\cap\Z^e$,
integrality of the ordinary aggregate of the $k_i$
and the threshold $C$ on ordinary costs
and designated charges together. No residue condition is needed
in this relaxation.
\end{itemize}
The output of cost at most $C$ from the interpolation satisfies these
conditions using one option per ordinary block, choosing
$k_i=\lfloor R_Ht_i(x_i)\rfloor$ componentwise. The price guesses
therefore retain feasibility in at least one member of the union.

Round the ordinary options of a solution of this union as in
Section~\ref{sec:cvg-round}. With the resulting changes
$(E,F,G'),K$ replace the designated projection and class sums
by $a_*-RE,\zeta-K$. This restores exactly the nominal aggregate
$V'$ image, and~\eqref{eq:gc-room} provides the required
representatives. The difference between the corrected sums and
their nominal values now has magnitude at most $2\tau+\delta
\le3\tau$, by~\eqref{eq:gc-arithmetic}. For each large class
make this change along $e_G$. The box is respected since
$3\tau\le\gamma D_G$. For a small class the prescribed sum
has not changed. Keep its explicit variables unchanged.
The bounds~\eqref{eq:gc-small} continue to hold with $2q+2$
in place of $2q+1$, by the estimate on $RE$ for a small class.
These enlarged bounds also cover the changes of the large
classes. The charges now equal the actual designated costs.
By~\eqref{eq:gc-price} and~\eqref{eq:gc-charge} the total
cost remains at~most~$C$.

Every block now has a point in its box with integer class sums.
Its nominal point satisfies all original local conditions by
membership of the nominal projection in $C_i$. The maximum
local row deviation from the nominal values is bounded by
\[
     \max\{\eps/32+P\tau,\ p(2q+2)\tau\}{b_\circ}
           \le\eps{b_\circ}/4 .
\]
On a protected local row the bound is
$B_0\max\{P\tau,p(2q+2)\tau\}<1$.
For the aggregate of $W$ we add three contributions. The
ordinary aggregate differs from its nominal value initially by
at most $\eps/32+\nu$. Rounding its options adds at most
$\delta$. There are at most $mp$ designated classes, each
contributing an error of at most $(2q+2)\tau$. The bound is
therefore
\[
    \eps/32+\nu+\delta+mp(2q+2)\tau\le\eps/4 .
\]
The nominal and actual aggregate $X$ images are both integral,
so they are identical. In particular every protected coupling
row is exact. Apply Lemma~\ref{lem:gc-iterate} to obtain integer
variables, increasing the error in each row by at most
$\eps{b_\circ}/32$ without increasing the objective. Protected
local row values stay unchanged and are now integral. A
deviation strictly less than one from a feasible real point
cannot violate an integer right-hand side in the relevant
sense. The error on every unprotected row is at most
$(1/4+1/32)\eps b_\circ$. Dropping a nonnegative slack from
an upper bound or a subtracted slack from a lower bound can only
improve the one-sided guarantee.

A successful branch has therefore produced an admissible point
of cost at most $C$. An exact witness survives in its residue class
at every restart, so failure in every branch excludes any such
witness at the tested threshold.

\subsection{Implementation and bit complexity}
\label{sec:joint-implementation}

The dimensions of the block projections and aggregate vectors,
the number of integer variables in an individual block optimization
and the number in the aggregate problem depend only on
$m,p,d_0,B_0,1/\eps$.
Throughout this subsection a polynomial bit bound may be
multiplied by a computable function of these parameters. We
first record how to handle integral coordinates of a polytope
given only by linear optimization.

\paragraph{Finding an integer point in a projection.}
The width in a direction is the difference of the
largest and smallest scalar products with that direction. An
integer vector is primitive if its entries have greatest common
divisor one.

In the two relaxations only a bounded number of coordinates
will have to be integral. We shall be able to optimize a
linear function over the projection onto these coordinates.
A small width permits branching on a bounded number of parallel hyperplanes. In the
other case we shall find an integer point directly.

\begin{lemma}\label{lem:cv-flatness}
Let $Y\subseteq\R^q$ be a nonempty bounded rational polytope, possibly
given by an oracle for linear optimization returning optimizers of
known polynomial encoding length.
For any rational $0<\rho<1$, one can either find a primitive integer
direction of width at most $2^q q^2(q+1)^q/\rho$ or guarantee that
every translate of $\rho Y$ contains an integer point. In the latter
case one can find such a point for any given rational translation.
The running time is bounded by a function of $q$ times a
polynomial in the bit length and the oracle time. In dimension
zero the second conclusion holds.
\end{lemma}

\begin{proof}
Assume $q>0$. We first explain a construction for any bounded centrally
symmetric polytope $K\subseteq\R^q$ centered at zero. Starting with an
empty list, project orthogonally to the complement of the span of the
previously chosen vectors. Maximize the absolute value of each projected
coordinate over $K$ by two linear optimizations. Choose $v_j\in K$ attaining
the largest of these maxima. Stop if that maximum is zero.
The resulting vectors form a basis for the span of $K$. Write
$v=\sum_{j=1}^l t_jv_j$ for $v\in K$. At step $j$ the projected length
of every member of $K$ is at most $\sqrt q$ times the projected length
of $v_j$. Project the expansion of $v$ at this step and move all terms
with index greater than $j$ to the left. The triangle inequality gives
\[
 |t_j|\le q\Big(1+\sum_{a>j}|t_a|\Big),\qquad
 |t_j|\le (q+1)^q=:C_q
\]
by backward induction. All projections are rational.

Apply the construction to $K=Y-Y$. If $l<q$, a nonzero integer vector
orthogonal to this span has width zero. Otherwise write
$v_j=y_j^+-y_j^-$ with $y_j^\pm\in Y$, let $M$ have columns $v_j/(2q)$,
and put $c=\sum_j(y_j^++y_j^-)/(2q)$. Convexity yields
\[
 c+M[-1,1]^q\subseteq Y,\qquad
 Y-Y\subseteq 2qC_q M[-1,1]^q .
\]
For the first inclusion, average one point on each of the $q$ segments
$[y_j^-,y_j^+]$. The second follows from the basis coefficient bound.

Use the lattice basis reduction algorithm of Lenstra, Lenstra and
Lov\'asz~\cite[(1.7), (1.26)]{lll} for $M^{-1}\Z^q$, clearing
denominators and then undoing the scaling. Write $b_1,\ldots,b_q$ for
its basis and $b_j^*$ for the Gram--Schmidt vectors. We have
$\|b_j^*\|_2^2\le 2^{q-j}\|b_q^*\|_2^2$.
If every $\|b_j^*\|_2\le 2\rho/\sqrt q$, any point is at Euclidean
distance at most $\rho$ from a lattice point. Indeed, working from
$j=q$ down to $1$, subtract an integer multiple of $b_j$ so that the
remaining coefficient along $b_j^*$ has magnitude at most $1/2$.
Later subtractions preserve that coefficient. The final squared norm
is at most $\sum_j\|b_j^*\|_2^2/4\le\rho^2$. Apply this to
$M^{-1}(a+\rho c)$ and multiply back by $M$. The resulting integer
point belongs to $a+\rho Y$.

In the other case $\|b_q^*\|_2>2^{-(q-1)/2}2\rho/\sqrt q$.
The vector $h=b_q^*/\|b_q^*\|_2^2$ has integer inner products with
the lattice basis, namely zero except for one in position $q$.
Thus $h=M^Tw$ for an integer $w\ne0$. The width in direction $w$
is at most $2qC_q\sqrt q\,\|h\|_2$, which is within the stated bound.
Dividing by the gcd of the entries can only decrease this width.
\end{proof}

\paragraph{Progress under restarts.}
Every added row defining $C_i$ is obtained
by linear algebra on bounded integral projected points. All their
coordinates have polynomial bit length by the original boxes
and the descriptions of the maps $\pi_i$. Hence these rows have
bit bounds independent of the number of restarts. A vertex of
the extended description of $C_i$ uses only as many tight rows
as the number of original and projected coordinates. This also
bounds the bit lengths of the basis differences, their original
representatives, the $e_G,g_G$, the prices as linear functionals
and the maps $t_i$. The integrality conditions on class sums,
$k_i$ and aggregate variables involve bounded coordinates of
the same bit complexity. In particular the determinant ratios
in the basis constructions have a bounded number of bits.
Each replacement more than doubles a nonzero absolute determinant,
so only polynomially many replacements are possible up to a
parameter factor.

While the affine dimension $l_i$ of $C_i$ stays fixed, every
reduction by a slab retains a simplex on $l_i+1$ affinely
independent integral points of $S_i$. Its Euclidean volume is
at least $1/l_i!$ by a nonzero coordinate minor. The initial
diameter is bounded by the projected box, with polynomial bit
length. This bounds the number of volume halvings per dimension
and block by a parameter factor times a polynomial. The dimension
can decrease at most $d_0$ times per block. In particular the number
of new rows in the linear descriptions is also bounded this way.

\paragraph{Price guesses.}
For the first relaxation we need to retain all exact integer
witnesses. Their options, including the integer parts $k_i$,
have polynomial bit length up to a parameter factor. For the
second relaxation we need to retain one assignment of cost at most $C$.
Fix the integer coordinates of such an assignment and take a
vertex of the resulting bounded linear system for the real
coordinates, including its cost inequality. One can first fix
one coarse label for each ordinary block containing its option.
The existence of a feasible real point follows from the
interpolation argument. This is a linear system in the original
variables and the projected ones, before allowing convex combinations
within blocks. Even with all blocks present, its dimensions are
polynomial in the input size up to a parameter factor.
The usual determinant bound gives an assignment of polynomial
bit length up to such a factor. We only need this bound to
enumerate prices.

A minimum price within a label has the same polynomial bit
bound up to a parameter factor, by fixing the integer variables
in a minimizing option and taking a linear programming vertex.
It follows that each strictly positive additional price in the
assignments to be retained is at least $2^{-J}$ and at most
$2^J$, for a computable $J$ bounded by a parameter factor times
a polynomial in the input size. For the price guesses use zero
and the powers $2^j$ with $-J\le j\le J+1$. The argument in
Section~\ref{sec:cvg-round} now works unchanged. The bounded
vectors $w_i$ still lie in $[-2,2]^{\dim w_i}$ by their individual
bounds in the two relaxations.

\paragraph{Optimizing the relaxations.}
Each ordinary optimization or label test uses only integer class
sums and $k_i$ as integer variables, with a linear description
in the projected variables and all required original real
variables. Thus it is available by fixed-integer-dimension mixed
integer programming~\cite{Lenstra}. The tests are on bounded
systems since class sums lie in the boxes and $k_i$ differs
from $R_H t_i(x_i)$ by at most one in each entry.
Each restricted set has finitely many integer assignments, so
a linear image of its convex hull is a rational polytope. Fixing the integer
variables gives ordinary linear programs with the usual vertex
bit bounds. The integer variables have polynomial bit lengths
up to a parameter factor. Hence taking convex hulls over their
possible values preserves such vertex bounds. For any requested
linear optimization, one can fix the integers in the optimizer
and choose an optimal vertex of the resulting linear program.
The encoding bound is thus independent of the objective of the query.

For each ordinary block the image consists of its label unit vector
in the coordinates of the appropriate group, its $V'_i x_i$, $k_i$,
$w_i$ and its price. The dimension before adding label coordinates
is bounded in the parameters, justifying the choice of $d_1$ in
Section~\ref{sec:cvg-round}. The number of groups and labels is
then parameter bounded as well. In designated blocks the original
variables used for small classes or to lift~\eqref{eq:gc-room}
are real. We may project them out by linear programming, retaining
the designated projections, integer class sums and total cost
of the small classes. This projected polytope has bounded
dimension and polynomial vertex bit length.

Linear optimization over the sum of the individual convex hulls
calls the local optimization on every ordinary block and label
and chooses the best label per block. Each vertex of this sum is a sum of local
vertices, so it has polynomial encoding length up to a parameter
factor. Use the equivalence of strong linear optimization and
separation for well-described rational polytopes~\cite{GLS} to
impose the aggregate linear constraints and the designated
variables. In a residue branch with prescribed residue $a$,
use the additional integer vector $v$ and the linear constraint
$\sum_i X_i x_i=a+Qv$. The number of aggregate and designated coordinates
is bounded in the parameters. Their joint projected polytope
therefore has the requisite rational description bounds, also
after projection onto the coordinates required to be integral.
For instance, facet and vertex bit bounds in these bounded
dimensions follow from the determinant bounds on affine
systems through independent vertices or tight rows.
We have linear optimization on the projection by the same
equivalence.

To decide integer feasibility on this last projection $Y$, use
Lemma~\ref{lem:cv-flatness} with factor $1/2$. In the narrow case
enumerate the integer values of the returned primitive direction
and recurse in one fewer integer coordinate, using a unimodular
completion obtained by the extended Euclidean algorithm. In the
other case any $y\in Y$ gives an integer point in $(y+Y)/2\subseteq Y$
by the lemma. The dimension bounds the recursion depth and its
branching is parameter bounded. Empty projections are rejected.
In implementing the recursion, impose the accumulated branching
equations directly on the original relaxation and use its original
optimization and separation oracles at each node. Thus there is no
nesting of polynomial-time separation reductions with the depth.
All these equations have bit sizes bounded by a parameter factor
times the initial polynomial bit bound. Indeed each step uses
determinants, lattice reduction, and unimodular completion on matrices
of parameter-bounded order. Clearing denominators, the usual LLL
length bounds and the extended Euclidean algorithm increase bit
length by at most a parameter factor at each such step. The vertices
of a projected polytope after a split can be bounded by determinants
using its original facet bounds and the accumulated branching rows.
When an optimizer is needed for lattice reduction, obtain a vertex
of the projection by optimizing its coordinates successively on
the optimal face. Each coordinate value is attained at a vertex
of the same projection, hence obeys this bit bound. These calls
again use the original relaxation with the extra equations, so
the bit bound does not depend on the encoding of an arbitrary
point returned by an intermediate optimization.
For the first relaxation, linear optimization of the integral
designated points follows by clearing objective denominators
and binary search over the bounded integral range.

Once the integral coordinates are fixed, linear programming
recovers the remaining aggregate and designated coordinates.
For a decomposition of the fixed ordinary aggregate, apply
Lemma~\ref{lem:relaxed-lp} with a singleton target box consisting
of that aggregate, including its label totals. For each block take
the inner and outer sets to be identical. Use the images of the
vertices of the restricted option polytopes after fixing their
integer variables and labels, over all such fixings. This is a
finite set with the required bit bound and the same convex hull
as the full option image. The local optimizer described above
returns a minimizing vertex together with its original option.
The aggregate is already known to belong to the sum of these
convex hulls. Hence the lemma produces a decomposition on
polynomially many options up to a parameter factor. A basic solution
on these columns gives the weights used in Section~\ref{sec:cvg-round}.
All price guesses, choices of branches and subsequent roundings
can thus be carried out within the required time.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:joint}]
Finally, use binary search on integer costs. Test the largest
cost possible in the boxes.
A failed test excludes exact feasibility. Otherwise let $U$ be the
best returned cost and start $L$ one below the minimum box cost.
While $U>L+1$, test $\floor{(U+L)/2}$. On failure raise $L$
to that threshold and on success lower $U$ to the returned cost.
We maintain $L<\OPT$ if an exact optimum exists. Hence even a
success with returned cost below $L$ is harmless. At termination
$U\le L+1\le\OPT$, since the exact optimum after clearing
denominators is integral. At each test, if the search continues,
the interval length is at most the ceiling of half its previous
length. Thus the number of tests is polynomial in the bit length
of the original box costs. This argument needs no monotonicity on the
part of the relaxation.

The final lifts use linear programming, and
Lemma~\ref{lem:gc-iterate} takes polynomial time. With singleton
classes the only contributions of $s$ are to the input length
and polynomial-time operations on linear systems. With the
second choice of classes the same holds for $t$. Substitution
of the respective bounds on $m,p,d_0$ proves the two running
times. Undo the translation and objective scaling to recover
the stated guarantee.
\end{proof}

\section{From relative to additive error}\label{sec:transfer}

Theorem~\ref{thm:joint} requires a common scale for all relaxed rows.
We now use it for the original problem. The parameters $r_0,h_D,B_0$
refer to the protected and relaxed rows before normalization. As
above, $s$ counts all local rows, including protected ones.

\begin{corollary}[Protected rows and signed coefficients]\label{cor:signed-ratio}
Consider relative error. Each relaxed row either has nonnegative
data or has signed coefficients and a positive target $b$ satisfying
$\|a\|_\infty\le Kb$ for a common $K\ge1$.
For arbitrary protected rows we obtain the no-loss guarantee with
relative error $\eps$ in time
\[
 f(r_0,h_D,B_0,\min\{s,t\},K,1/\eps)N^{O(1)} .
\]
When all relaxed rows are nonnegative we take $K=1$.
\end{corollary}
\begin{proof}
Impose finite bounds by Lemma~\ref{lem:cap}. Apply
Lemma~\ref{lem:normalize} to the nonnegative relaxed rows. For each
additional signed row divide by $b$ without truncating any coefficient.
In choosing $b_\circ$ include all denominators from these rows too,
so the common target is $b_\circ$ and the coefficient bound is
$M b_\circ$ for $M=\lceil K\rceil$.

If $M>1$, add one zero-cost coordinate fixed at one to each block.
In every relaxed local row give the new coordinate coefficient
$(M-1)b_\circ$. Add the same term once to every relaxed coupling
row, using the coordinate of the first block. Give the new
coordinates zero coefficients in the protected rows. Raising all
relaxed targets to $M b_\circ$ now preserves the residuals and
brings every coefficient within the target. For $M=1$ the original
normalized rows already have this property. Apply
Theorem~\ref{thm:joint} with accuracy $\eps/M$. The permitted
deviation is $(\eps/M)M b_\circ=\eps b_\circ$, which is $\eps b$
before normalization. Choose the width bound if $t\le s$ and the
row bound otherwise.
\end{proof}

\begin{corollary}[Row-wise additive error]\label{cor:additive}
For arbitrary rational data on the rows, we can keep all protected
constraints exact and incur additive error at most $\eps\Delta_a$
in each remaining row, with no objective loss, in time
\[
 f(r_0,h_D,B_0,\min\{s,t\},1/\eps)N^{O(1)} .
\]
\end{corollary}
\begin{proof}
Test constant rows directly. If no relaxed rows remain, the preceding
corollary applies with $K=1$. Otherwise every relaxed row with a
finite endpoint $b$ has $\Delta_a>0$. Split distinct endpoints
as in Section~\ref{sec:pre}. Choose a single positive integer
\[
       L=\max\left\{1,\ \max_{(a,b)}
                   \left\lceil |1-b/\Delta_a|\right\rceil\right\},
\]
where the maximum ranges over the resulting relaxed rows.
Append to block $i$ a zero-cost coordinate $z_i$ whose lower and
upper bounds are both $L$. For a relaxed local row in block $i$ put
$j=i$, and for a relaxed coupling row put $j=1$. Replace the row by
\begin{equation}\label{eq:shift}
       a^T x+\frac{\Delta_a-b}{L}\,z_j\ \rel\ \Delta_a .
\end{equation}
All coefficients have magnitude at most the new positive target.
The new left-hand side minus its target is exactly $a^Tx-b$.
Thus the exact feasible sets correspond bijectively
with equal costs, and the relative tolerance on~\eqref{eq:shift}
is the required additive tolerance on the original row.

Give the new coordinates coefficient zero in every protected row.
This leaves $h_D$ and $B_0$ unchanged. Each coupling correction
appears only once, regardless of the number of blocks. The width
increases by one, and $L$ and the new coefficients have polynomial
bit length. Apply Corollary~\ref{cor:signed-ratio} with $K=1$ and
drop the fixed coordinates. Since $\Delta_a\le\Delta$, the result
also meets the global additive allowance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:positive}\textup{(iii)} and
Theorem~\ref{main:additive}]
With both families relaxed, $h_D=B_0=0$ and $r_0=r$.
Corollary~\ref{cor:additive} with the two dimension bounds of
Theorem~\ref{thm:joint} gives Theorem~\ref{main:additive}(i).

With exact common coupling and all block rows relaxed we have
$r_0=B_0=0$. The protected matrix $[D\ \cdots\ D]$ has at most $t$
distinct nonzero columns, so $h_D\le t$. The construction of
$\mathcal B$ in Theorem~\ref{thm:joint} imposes the coupling bounds
on the preserved column totals through $D^*$. Hence neither $D$
nor the coupling bounds require a sign restriction. For relative
error the relaxed block rows have nonnegative data, so
Corollary~\ref{cor:signed-ratio} applies with $K=1$. For additive
error apply Corollary~\ref{cor:additive}. In each case the width
bound gives $f(t,1/\eps)N^{O(1)}$.
\end{proof}

More generally, $g$ distinct matrices on the protected coupling rows
give $h_D\le gt$. The number of protected coupling rows and their
coefficient magnitudes play no role in this estimate. In particular,
if $g$ is small, we can allow different coupling matrices without
incurring the hardness of unrestricted variation.

\subsection{Distinct columns within exact local components}

For relative error one can also exploit repeated columns on the
other side of the block structure. Recall the connected components
of Corollary~\ref{cor:components}. Let $h_A$ be the maximum, over
components, of the number of distinct columns on their protected
local rows, counting one for an isolated variable. The count is made
separately in each component. For instance, a single exact local
equation prescribing the sum of all variables in a block gives
$h_A=1$ even if every variable has a different cost and a different
coupling column.

\begin{corollary}\label{cor:profiles}
Suppose all coupling rows admit relative error. With $s_0$ relaxed
local rows per block at most, nonnegative relaxed data and arbitrary
protected local rows, there is a no-loss algorithm in time
$f(r,s_0,h_A,1/\eps)N^{O(1)}$.
\end{corollary}
\begin{proof}
Use the two applications of Lemma~\ref{lem:selection} in
Corollary~\ref{cor:components}. Only the last query, on a single
component, changes. Regard the component as an instance with one
block. Treat its protected rows as the protected coupling system.
The additional upper and lower bounds on its contributions now
form the relaxed local rows of that instance. Their coefficients
are nonnegative because they come only from relaxed rows. There are
$O(r+s_0)$ such bounds, even if the component has many protected rows.
Its price is a signed linear objective.

With $\eta=\min\{\eps,1/2\}$, apply
Corollary~\ref{cor:signed-ratio} with accuracy $\eta/256$, $K=1$,
$r_0=B_0=0$ and $h_D\le h_A$, using the local row count bound.
The output meets the protected rows exactly, satisfies the query
bounds with the permitted error and costs no more than an exact
minimum whenever one exists. Failure excludes an exact choice.
These are exactly the guarantees required at inner tolerance
$\eta/16$. The two applications of the selection lemma thus retain
their cost and error guarantees. Their running times and that of
this query give the asserted bound.
\end{proof}

\section{Which parameters are necessary?}\label{sec:hardness}

A restriction on one family of rows can change the effect of relaxing
the other. The key distinction is the scale of a nonzero violation.
If all residuals are multiples of an integer $H>0$, any allowance
strictly below $H$ enforces the original comparison. Scaling a row
multiplies its relative allowance by the same factor. For additive
error, however, we can sometimes arrange that the largest coefficient
in the entire instance is at most a small multiple of $H$, even when
the target is much larger.

\begin{proof}[Proof of Theorem~\ref{main:negative}]
We reduce from Subset Sum~\cite{karp}. Given positive integers and a
positive target $B$, append one extra item of weight $B$. Write
$a_1,\ldots,a_m$ for the resulting weights, with $a_m=B$. Selecting
only item $m$ will give an exactly feasible point in every construction.
We subtract $x_m$ from a maximization objective, where $x_m$ is positive
if this extra item is selected. Thus attaining the stated upper bound
on the objective requires a solution using only the original items.

Use $\rel_A$ and $\rel_D$ for the independently prescribed block and
coupling comparisons. For either comparison let its sign be $+1$ for
$\le$ or $=$, and $-1$ for $\ge$. Denote these signs by $\sigma_A$
and $\sigma_D$. Multiplying a valid comparison by its sign gives an
upper bound, tight precisely at equality. All variables below are
nonnegative integers.

\smallskip\noindent\textbf{(i) One exact row and unrestricted width.}
Put $C=1+\max\{B,m,m\max_i a_i\}$ and use one block of width $2m$.
Define
\[
 L=\sum_{i=1}^m(C^{m+1}+C^i)(x_i+y_i)+\sum_{i=1}^m a_ix_i,
 \qquad
 T=mC^{m+1}+\sum_{i=1}^m C^i+B .
\]
Use the two rows $L\rel_A T$ and $L\rel_D T$. If $\sigma$ is the
sign of the exact row, maximize $\sigma L-x_m$ with threshold $\sigma T$.
The exact row alone implies this upper bound. Attainment requires
$L=T$ and $x_m=0$.

No variable bounds are needed to decode this equation. The part
of $T$ below position $m+1$ in base $C$ is less than $C^{m+1}$.
Thus $L=T$ implies $\sum_i(x_i+y_i)\le m$. Consequently each
$x_i+y_i<C$ and $\sum_i a_ix_i<C$. Comparing digits without carries
gives $x_i+y_i=1$ for every $i$ and $\sum_i a_ix_i=B$. Conversely
these conditions imply $L=T$, so a subset of weight $B$ satisfies
both rows exactly. All witnesses are binary. The numbers used have
$O(m\log C)$ bits.

\smallskip\noindent\textbf{(ii) Exact coupling with varying matrices.}
Let $M=1+\max_i a_i$. Block $i$ has two variables $x_i,y_i$.
Use the rows
\[
 M(x_i+y_i)\rel_A M,\qquad
 F:=\sum_{i=1}^m\big((a_i+1)x_i+y_i\big)\rel_D B+m .
\]
Here $\Delta=M$. Under either allowance with $\eps=1/4$, every
admissible integer point satisfies $x_i+y_i\rel_A 1$. The objective
\[
 \sigma_A\sum_{i=1}^m(x_i+y_i)+\sigma_D F-x_m
\]
is therefore bounded above by $\sigma_A m+\sigma_D(B+m)$.
Equality requires $x_m=0$ and tightness in every row. Substituting
$y_i=1-x_i$ then gives $\sum_i a_ix_i=B$. Again all intended choices
are binary and satisfy the original rows.

\smallskip\noindent\textbf{(iii) Two common matrices.}
This time the block constraints are exact. Put
$q_i=a_i+1$, $M=1+\max_i q_i$ and $H=M+1$. We first treat block
inequalities. Use variables $x_i,y_i$ and set
\[
 L_i=Hx_i+My_i,\qquad
 F_i=(q_i+1)x_i+q_i y_i,\qquad f_i=q_i(q_i+1).
\]
We choose the block target so that $\sigma_A F_i\le\sigma_A f_i$,
with exactly two ways to attain equality,
\begin{equation}\label{eq:hard-endpoints}
 (x_i,y_i)=(0,q_i+1)\quad\text{or}\quad(q_i,0).
\end{equation}
For an upper bound impose $L_i\le M(q_i+1)$. Then
$L_i=M(x_i+y_i)+x_i$ gives $x_i+y_i\le q_i+1$, with equality only if $x_i=0$. Otherwise
$F_i=(q_i+1)(x_i+y_i)-y_i\le f_i$, with equality only at
$(q_i,0)$. For a lower bound impose $L_i\ge Hq_i$. Then
$L_i=H(x_i+y_i)-y_i$ gives $x_i+y_i\ge q_i$, with equality only if $y_i=0$. Otherwise
$F_i=q_i(x_i+y_i)+x_i\ge f_i$, with equality only at $(0,q_i+1)$.
Both points meet either chosen constraint since $q_i\le M$.

Use the coupling row
\[
 G:=H\sum_i(2x_i+y_i)\rel_D
 T:=H\left(\sum_i(q_i+1)+B\right).
\]
Switching block $i$ from the first point in~\eqref{eq:hard-endpoints}
to the second increases $G$ by $H(q_i-1)=Ha_i$. The residual $G-T$
is a multiple of $H$, and $\Delta=2H$. The comparison therefore
holds exactly even if additive error $\Delta/4$ is allowed. Maximize
\[
 \sigma_A\sum_i F_i+\sigma_D G-x_m
 \qquad\text{with threshold}\qquad
 \sigma_A\sum_i f_i+\sigma_D T .
\]
Each summand must attain its upper bound to reach the threshold.
This selects a subset of the original items of weight $B$.
Conversely such a subset attains the threshold.

For block equations, turn the upper inequality into
$E_i:=L_i+w_i=b_i:=M(q_i+1)$ with a third variable $w_i$.
Use $G+\sum_i E_i\rel_D T+\sum_i b_i$ to make every coupling
coefficient positive. Its residual is still $G-T$ because the
block equations are exact. Now $\Delta=3H$, so $\Delta/4<H$ still
holds. Keep the objective and threshold for the upper inequality,
using $G$ itself. The two points extend with $w_i=0$ and $M-q_i$,
respectively. In all versions of (iii) a common upper bound $M$ on
every variable preserves the witnesses.

Thus each instance has an exactly feasible point and a finite optimum.
In a yes-instance the threshold is attained exactly, whereas in a
no-instance even an admissible point cannot attain it. Negating the
objective gives the corresponding minimization problem.
\end{proof}

The same constructions explain why the accuracy cannot be omitted
from the positive parameter lists in general. Start from the fully
exact instances in part~(iii). Choose $\eps$ to be the reciprocal of
one plus the maximum of $\Delta$ and all row targets. Its encoding
has polynomial length. Even if every row may be relaxed, both
allowances are then below one. A time bound depending only on the
dimensions times a polynomial in $N$ would solve Subset Sum in
polynomial time.

\paragraph{Signed relative error.}
The coefficient-to-target ratio in Corollary~\ref{cor:signed-ratio}
is also necessary in general. Use the original items, without the
extra item, and one block $x_i+y_i=1$ per item. Add one last block
$z+w=1$, maximize $z$ and impose the coupling equation
\[
        2\sum_i a_i x_i-2Bz+z+w=1 .
\]
All targets are one, so even if every row admits relative error
$\eps<1$, integrality enforces every equation. Setting $z=0$ and all
$x_i=0$ gives feasibility, and profit one is possible exactly for
a yes-instance. Thus the problem is NP-hard at $r=s=1$, $t=2$ and
fixed accuracy even with just one negative coefficient in a relaxed
coupling row.

\section{Lower bounds on the running time}\label{sec:lower}

We next quantify the dependence on the row counts, the width and
the accuracy. All lower bounds concern deterministic algorithms
with no objective loss. The constructed instances have nonnegative
integer matrices and targets, are exactly feasible and have finite
optima. Each result holds with finite upper bounds or with
nonnegativity alone, and for each of the nine pairs of row senses.

Earlier lower bounds for integer programs with few
equations~\cite{KPW} and for $n$-fold programs~\cite{HKKLL} used
the Exponential Time Hypothesis. In light of the recent
subexponential algorithms for $3$-SAT~\cite{OpenAIETH,ClaudeETH},
we derive the running-time exclusions below directly from
$\mathrm{FPT}\ne\mathrm{W[1]}$. We use two ways of encoding the
graph in a Clique instance. When the matrices are zero-one, the
block targets can store the digits of the vertex labels. When the
number of rows is fixed, a single large integer can store the
entire adjacency matrix.

\subsection{Representing a system of integer equations}

The following reduction lets us apply the same lower bound to several
parameters. In particular it allows the coefficients of a system to
be encoded in the block targets while both matrices remain common.

\begin{lemma}\label{lem:lower-encoding}
Let $P$ be a nonnegative integer matrix with $q\ge1$ rows and $\ell$
columns, and let $b$ be a nonnegative integer vector. Let $C,U\ge1$
be integers bounding the entries of $P$ and $b$, respectively.
Feasibility of $Pv=b$, $v\in\Z_{\ge0}^{\ell}$, reduces to no-loss
optimization in each of the following forms.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $r=q$, $s=1$, $t=2$, with a common block matrix.
\item $s=q$, $r=1$, with one block of width $\ell+q$.
\item $r=q$, $s=3q+1$, $t=4q+2$, with both matrices common.
\end{enumerate}
The reduction takes time polynomial in $q,\ell,U$ and $\log(2C)$.
Every matrix coefficient is at most $C$ and every target is at most
$\max\{C,U\}$. The reduction works with all rows relaxed, or with
any rows kept exact, provided
\[
 \eps\max\{C,U\}<1\quad\text{for relative error},\qquad
 \eps C<1\quad\text{for additive error}.
\]
\end{lemma}
\begin{proof}
Introduce nonnegative integer variables $e_1,\ldots,e_q$ and consider
\begin{equation}\label{eq:lower-completion}
 Pv+e=b.
\end{equation}
The choice $v=0,e=b$ is always available. We want to know whether
all the $e_j$ can vanish. If the original system has a solution,
it has one with all coordinates at most $U$. Indeed each nonzero
column has an entry of at least one, and unused columns can be set
to zero.

For (ii) use~\eqref{eq:lower-completion} directly as the block system
and repeat its first equation as the coupling row. For (i) and (iii)
replace each coordinate of $v$ and $e$ by a sum of $U$ binary
variables. Write the resulting system as $\sum_i c_{ji}z_i=b_j$
for $1\le j\le q$. In block $i$ use $z_i+\bar z_i=1$.
This enforces the binary choice with nonnegativity alone. For (i)
use the displayed sums as the coupling rows.

For (iii) add four variables for each $j$ in block $i$ and impose
\[
 y_{ij}+w_{ij}+C\bar z_i=C,\qquad
 y_{ij}+a_{ij}=c_{ji},\qquad
 w_{ij}+h_{ij}=C-c_{ji}.
\]
If $z_i=0$, the first equation forces $y_{ij}=w_{ij}=0$. If
$z_i=1$, their sum is $C$ and their respective upper bounds sum
to $C$, so $y_{ij}=c_{ji}$ and $w_{ij}=C-c_{ji}$. Both choices
extend to the remaining variables. Thus $y_{ij}=c_{ji}z_i$, and
we can use $\sum_i y_{ij}=b_j$ for coupling. Only the targets
within a block depend on the column it represents. A finite bound
$\max\{C,U\}$ on all variables suffices in all three forms.

Finally replace each equation by the prescribed comparison for its
family. In the stated accuracy range every admissible point satisfies
the original comparison by integrality. Minimize the sum of all
$e_j$ and the slacks of all inequalities, using their original targets.
Here the slack of $L\le b'$ is $b'-L$ and that of $L\ge b'$ is
$L-b'$. This is a linear objective after dropping its known constant.
Every term before dropping the constant is nonnegative. The value
zero is attainable exactly when all equations hold and $e=0$.
Hence a no-loss output decides the original system. The expansion
uses $U(\ell+q)$ binary choices, which explains the dependence
on the numerical value~of~$U$.
\end{proof}

\begin{corollary}\label{cor:necessary}
When the matrices may vary by block and both families are relaxed, the minimal
sets of dimensions from $\{r,s,t\}$ giving fixed-parameter tractability
together with $1/\eps$ are $\{r,s\}$ and $\{r,t\}$, unless
$\mathrm{P}=\mathrm{NP}$. This holds for both error measures under
their respective sign assumptions.
\end{corollary}
\begin{proof}
Sufficiency follows from Theorems~\ref{main:positive}
and~\ref{main:additive}. For necessity take a 3-SAT instance with
three distinct variables per clause~\cite{Tovey84}. We use the
encoding of Knop, Pilipczuk and Wrochna~\cite[Section~2.3]{KPW}.
For each Boolean variable use nonnegative integers $x,\bar x$
with $x+\bar x=1$. For a clause with literal variables $u,v,w$,
add fresh nonnegative integers $y,z$ and the equations
\[
          u+v+w+y=3,\qquad y+z=2 .
\]
These equations extend an assignment precisely when at least one
literal is true. Apply Lemma~\ref{lem:lower-encoding} with $C=1$,
$U=3$ and $\eps=1/4$. Form (i) gives NP-hardness with both $s$ and
$t$ constant, so $r$ is necessary. Form (ii) gives NP-hardness at
constant $r$, so at least one of $s,t$ is necessary.
\end{proof}

When only the coupling rows admit relative error, form (i) still
requires $r$ and Theorem~\ref{main:negative}(i) requires $t$.
When only block rows admit error and $D$ is common, $t$ alone
suffices at fixed accuracy for either model, and the same hardness
result rules out using only $r,s$.

\subsection{The number of rows and the accuracy}\label{sec:accuracy-lower}

In Theorem~\ref{thm:rowbarriers}, $p$ may stand for $r$, $s$ or $t$, using
forms (i), (ii) or (iii) of Lemma~\ref{lem:lower-encoding},
respectively. We may also take $p=d=r+s$ since $d=\Theta(q)$
in each form. In particular, the bound in $s$ concerns algorithms
with polynomial dependence on the width.

We use computable running-time bounds and
effective little-$o$ notation~\cite{Molter26,KoanaKumabe}. For
$g(p)=o(\phi(p))$ and each positive integer $a$ one can compute a
threshold beyond which $g(p)\le\phi(p)/a$. We use the following
consequence repeatedly (cf.~\cite[Lemma~1]{Molter26}
and~\cite[Lemma~3.1]{KoanaKumabe}). Suppose a reduction from
Clique on $h$ vertices with requested size $k$ takes time
$F(k)h^{O(1)}$ and gives $\phi(p)\le H(k)\log_2 h$, for computable
positive integer-valued functions $F,H$. Then a factor $2^{o(\phi(p))}$
is at most $h$ above the threshold for $a=H(k)$ and is bounded by
a computable function of $k$ below it. An algorithm taking
$2^{o(\phi(p))}N^{O(1)}$ time would thus put Clique in $\mathrm{FPT}$.

\begin{theorem}\label{thm:rowbarriers}
Unless $\mathrm{FPT}=\mathrm{W[1]}$, the following running times are
impossible for either relative or additive augmentation, even when
both families may be relaxed.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $2^{o(p)}N^{O(1)}$ for any fixed $0<\eps<1$.
\item $2^{o(p\log p)}N^{O(1)}$ on instances with
$1/\eps=\Theta(p\log p)$, and also with
$1/\eps=\Theta(p^\lambda)$ for each fixed positive rational $\lambda$.
\item $f(p)(1/\eps)^{o(p)}N^{O(1)}$ for any computable $f$.
\end{enumerate}
The exclusions also hold if either family must be exact.
\end{theorem}
\begin{proof}
We reduce from Clique parameterized by the requested clique size
$k$, a $\mathrm{W[1]}$-hard problem~\cite{DF}. Let the graph be simple
with $h$ vertices labelled $0,\ldots,h-1$. We may take $k\ge3$ and
$h\ge k^2$, since smaller instances can be decided in fixed-parameter
time. All logarithms in the proof are to base two.

\smallskip\noindent\textbf{Selecting consistent edges.}
Lin~\cite[Lemma~14]{Lin19} encodes consistency of clique edges
bit by bit in Set Cover. Molter~\cite[p.~12]{Molter26} uses this
construction to exclude $2^{o(q)}N^{O(1)}$ time for integer feasibility
with $q$ equations, a zero-one matrix and all targets one. We vary
the number of bits in each digit to trade rows for accuracy.

Think of the $k$ positions of a clique as named in advance. For each
pair of positions form a group with one variable for each oriented
edge, its endpoints assigned to the two positions in order. Require
the nonnegative integer variables of each group to sum to one.
It remains to ensure that the $k-1$ groups containing any given
position choose the same vertex there.

Write vertex labels with $a$ digits in base $2^L$, where $a,L\ge1$
and $aL\ge b_*:=\lceil\log h\rceil$. Put $C=2^L-1$. For each
position fix one of its groups as a reference and compare it with
each of the other $k-2$ groups containing that position. For a
reference group $I$, another group $J$ and one digit, let $d_I(u)$
and $d_J(v)$ be the digits at that position of the corresponding
edge choices. Add the equation
\[
 \sum_{u\in I}d_I(u)x_{Iu}+
 \sum_{v\in J}\big(C-d_J(v)\big)x_{Jv}=C .
\]
Since precisely one choice is made in each group, this tests equality
of the two digits. All tests together give a well-defined vertex at
each position. Every pair is adjacent, and the absence of loops
makes the vertices distinct. Conversely a clique satisfies the
system. It has
\[
 q=\binom{k}{2}+k(k-2)a
\]
rows and at most $k^2h^2$ columns. Every coefficient and target is
at most $C$. Apply Lemma~\ref{lem:lower-encoding} with $U=C$.
In each form $p=\Theta(k^2a)$, and both types of error are below
one whenever $\eps C<1$. In the choices below $C$ is at most
polynomial in $h$ and $a$ is bounded by a computable function of $k$
times a polynomial in $h$. Thus construction time and $N$ are
bounded by $F(k)h^{O(1)}$ for a computable function $F$.

\smallskip\noindent\textbf{Fixed accuracy.}
Take $L=1$ and $a=b_*$. Then $C=1$, so every fixed $\eps<1$ works.
Since $p=O(k^2 b_*)$, the threshold argument applies with $\phi(p)=p$.

\smallskip\noindent\textbf{Accuracy depending on the dimension.}
Set $R=k^2 b_*$, $L=\lceil\log R\rceil$,
$a=\lceil b_*/L\rceil$ and $\eps=2^{-L}$. As $h\ge k^2$,
we have $L=O(b_*)$. Hence
\[
 p=\Theta(R/\log R),\qquad p\log p=\Theta(R),\qquad
 1/\eps=\Theta(R).
\]
The threshold argument now applies with $\phi(p)=p\log p$. For the other family
choose $L\ge1$ so that $2^L=\Theta((R/\log R)^\lambda)$, again
taking $a=\lceil b_*/L\rceil$ and $\eps=2^{-L}$.
Such an $L$ can be computed by replacing $\log R$ with its integer
part and rounding the resulting power up to a power of two.
Still $L=\Theta(\log R)$, so the argument is unchanged.

\smallskip\noindent\textbf{An arbitrary prefactor.}
Suppose the exponent of $1/\eps$ is $g(p)=o(p)$. For fixed $k$
choose an integer $a$ large enough that $g(p)\le a$. This choice
can be made in terms of $k$ alone, since $p$ is determined by $k,a$
in each form and $p=\Theta(k^2 a)$. Now take $L=\lceil b_*/a\rceil$
and $\eps=2^{-L}$. Then
\[
 (1/\eps)^{g(p)}\le 2^{La}\le 2^{b_*+a}\le 2^{a+1}h .
\]
The factor $f(p)$ also depends only on $k$. This again gives a
fixed-parameter algorithm for Clique.
\end{proof}

\subsection{Fixed additive accuracy with common zero-one matrices}

An additive allowance below one forces an integral comparison to
hold exactly. We exploit this even when the vertex labels are written
in a large base, by moving their digits from the coefficients to the
targets.

\begin{theorem}\label{thm:binary-additive}
Unless $\mathrm{FPT}=\mathrm{W[1]}$, for every fixed $0<\eps<1$
and each $p\in\{r,s,t,r+s\}$, additive augmentation admits no
$2^{o(p\log p)}N^{O(1)}$ algorithm. This holds with both matrices
common and zero-one, even when every row may be relaxed.
\end{theorem}
\begin{proof}
Use the Clique system of Theorem~\ref{thm:rowbarriers}, with
$b_*=\lceil\log_2 h\rceil$ and $R=k^2 b_*$. Set
\[
 L=\lfloor (\log_2 R)/2\rfloor,\qquad
 a=\lceil b_*/L\rceil,\qquad C=2^L-1 .
\]
Since $h\ge k^2$ and $k\ge3$, we have $L\ge1$,
$L=\Theta(\log R)$ and $L=O(b_*)$. The number of equations is
$q=\binom{k}{2}+k(k-2)a=\Theta(R/\log R)$. All coefficients
and targets are at most $C\le\sqrt R=O(q)$.

Start with the equations of construction~(iii) in
Lemma~\ref{lem:lower-encoding} with $U=C$, before replacing them by
comparisons. The only potentially large matrix entry is the coefficient
of $\bar z_i$ in each equation $y_{ij}+w_{ij}+C\bar z_i=C$.
In block $i$ replace $\bar z_i$ by $C$ variables satisfying
$z_i+\bar z_{i\lambda}=1$ for $1\le\lambda\le C$. Use the same
copies for all $1\le j\le q$, imposing
\[
 y_{ij}+w_{ij}+\sum_{\lambda=1}^C\bar z_{i\lambda}=C,\qquad
 y_{ij}+a_{ij}=c_{ji},\qquad w_{ij}+h_{ij}=C-c_{ji}.
\]
Thus $z_i$ is binary and every copy equals $1-z_i$.
If $z_i=0$, then $y_{ij}=w_{ij}=0$. If $z_i=1$, the two upper
bounds on $y_{ij}$ and $w_{ij}$ sum to $C$ and both are tight.
Hence $y_{ij}=c_{ji}z_i$ in the coupling equations
$\sum_i y_{ij}=b_j$. Only local targets depend on the encoded column.

Replace all equations by the prescribed comparisons and use the
objective of Lemma~\ref{lem:lower-encoding}, including the slacks
of all new inequalities. Since $\Delta=1$, every admissible integer
point satisfies the comparisons exactly. The completion $v=0,e=b$
still gives an exactly feasible point, and all required witnesses
have coordinates at most $C$. The minimum penalty is zero exactly
when the graph contains a $k$-clique.

Here $r=q$, $s=C+3q$ and $t=1+C+4q$. All three dimensions grow
together. For each stated $p$ we have $p\log p=O(k^2\log h)$,
and the construction takes $F(k)h^{O(1)}$ time. The effective
threshold argument proves the claim. The restrictions $s=1,t=2$
and $n=r=1$ in the first two forms of Lemma~\ref{lem:lower-encoding}
are not asserted here.
\end{proof}

\subsection{One row of each kind}

As Luo~\cite[Section~1]{Luo26} observes, the lower bound for
unrestricted CNF-SAT of Kundu et al.~\cite[Proposition~A.1]{KPSXZ26}
excludes time $2^{o(t)}N^{O(1)}$ for binary integer programming
with $t$ variables under $\mathrm{FPT}\ne\mathrm{W[1]}$. The usual
encoding uses one inequality per clause. To obtain the same exclusion
with just one row of each kind, we use variables that can take large
integer values. For the accuracy bound we can afford many blocks,
but must control the bit lengths of the coefficients and targets.

\begin{corollary}\label{cor:width-accuracy}
Unless $\mathrm{FPT}=\mathrm{W[1]}$, the following bounds hold for
both error measures and every pair of row senses.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item If one family must remain exact, time $2^{o(t)}N^{O(1)}$
is impossible even for $n=r=s=1$ and $\eps=1/4$.
\item With all rows relaxed, time $(1/\eps)^{o(1)}N^{O(1)}$
is impossible even for $r=s=1$, $t\le3$ and both matrices common.
\end{enumerate}
\end{corollary}
\begin{proof}
In both parts take the graph and the conventions on $k,h$ from
Theorem~\ref{thm:rowbarriers}.

\smallskip\noindent\textbf{(i) Reading an adjacency bit.}
We adapt the bit selection technique of Kratsch~\cite[Section~3 of
the full version]{Kratsch13}. Put $b=\lceil\log_2 h\rceil$ and
$H=2^b$. Pad the graph with isolated vertices to $H$ vertices.
Encode its adjacency matrix by the nonnegative integer
\[
 G=\sum_{(u,v)}2^{u+Hv}<U:=2^{H^2},
\]
where the sum includes both orientations of every edge. Use $b$
binary variables for the label at each of the $k$ clique positions.
For each pair of positions with labels $u,v$, the bits
$\delta_0,\ldots,\delta_{2b-1}$ of $u+Hv$ are just the two strings
of variables concatenated, least significant bit first.

Give each pair its own integer variables $0\le Y_j\le U$ for
$0\le j\le 2b$ and set $Y_0=G$. For $0\le j<2b$ put
$P_j=2^{2^j}$ and impose
\begin{align*}
 0&\le Y_j-Y_{j+1}\le U\delta_j,\\
 -U^2(1-\delta_j)&\le Y_j-P_jY_{j+1}\le P_j-1 .
\end{align*}
When $\delta_j=0$ the first row forces $Y_{j+1}=Y_j$, and the
second holds since $P_j\le U$. When $\delta_j=1$ the second row
forces $Y_{j+1}=\lfloor Y_j/P_j\rfloor$, which meets the first.
Successive divisions therefore give
$Y_{2b}=\lfloor G/2^{u+Hv}\rfloor$. Require $Y_{2b}=2a+1$
for a nonnegative integer $a\le U$. This tests exactly the desired
adjacency bit. Since loops and edges to padding vertices are absent,
all tests pass precisely for a $k$-clique. The system uses
$O(k^2\log h)$ variables and rows, with $O(h^2)$ bits per coefficient
or target.

\smallskip\noindent\textbf{Aggregating the rows.}
Convert inequalities to equations with nonnegative integer slacks.
For a row $c^Tx\le d$ with $0\le x_i\le U_i$, the slack is bounded
by $|d|+\sum_i |c_i|U_i$. For every variable, including each slack,
introduce a complement by $x_i+\bar x_i=U_i$, using its own bound.
Eliminate negative terms by substituting $U_i-\bar x_i$ for $x_i$
in those terms. This leaves $m=O(k^2\log h)$ equations
$L_j(x)=b_j$ with nonnegative integer coefficients, where $x$
now includes the complements. A negative target immediately certifies
a no-instance.

Following Kannan's aggregation method~\cite{Kannan83}, put
$B=2+\sum_{j=0}^{m-1}b_j$ and form
\[
 L(x)=\sum_{j=0}^{m-1}(B^m+B^j)L_j(x),\qquad
 T=\sum_{j=0}^{m-1}(B^m+B^j)b_j .
\]
For nonnegative integer $x$ with $L(x)=T$ we have
\[
 B^m\sum_j L_j(x)\le T<B^m\Big(1+\sum_j b_j\Big).
\]
Thus $\sum_j L_j(x)\le\sum_j b_j<B$ even without explicit
variable bounds. No lower digit can carry, so $L_j(x)=b_j$ for
every $j$. The converse is immediate.

As in Theorem~\ref{main:negative}(i), use the same expression in
both rows. Introduce a nonnegative integer $z$ and compare
$F=L(x)+Tz$ with $T$ in the two prescribed senses. The choice
$x=0,z=1$ meets both rows exactly. Let $\sigma=1$ if the exact
row is an upper bound or equation and $\sigma=-1$ otherwise.
Maximize $\sigma F-z$. The exact row bounds the objective by
$\sigma T$, attained only for $z=0$ and $L(x)=T$. Conversely every
clique yields such a point satisfying both rows exactly. Finite
bounds $U_i$ on both members of each complementary pair and $1$ on
$z$ preserve these witnesses. The width is $O(k^2\log h)$. Since
$H<2h$, the slack bounds and $B$ have $O(h^2)$ bits, and aggregation
uses $O(mh^2)$ bits per coefficient. The reduction takes polynomial
time. The threshold argument with $\phi(t)=t$ proves~(i).

\smallskip\noindent\textbf{(ii) Bounding the precision.}
Use the edge groups of Theorem~\ref{thm:rowbarriers} with one digit
per label in base $h$. Each comparison uses entries $u$ and $h-1-v$
with target $h-1$. There are $q=\binom{k}{2}+k(k-2)$ equations and
$m'\le k^2h^2$ edge choices. Each choice is binary by its group
equation. Read every column and the target vector as integers in
base $B=1+h\max\{1,m'\}$, using one digit per equation. Each item
is positive by its group digit, and even the sum of all items has
no carry. A subset reaches the packed target exactly when the
graph contains a $k$-clique.

Each packed number has $O(q\log B)=O(k^2\log h)$ bits.
Apply the reduction in the proof of Theorem~\ref{main:negative}(iii)
to this Subset Sum instance.
Choose $E=1/\eps$ one larger than the maximum of $\Delta$ and all
row targets in the resulting instance. They are sums of polynomially
many products of bounded degree in the packed numbers and the
construction parameters, so $\log E=O(k^2\log h)$. Every allowance
is below one and the comparisons therefore hold exactly. The
construction takes $F(k)h^{O(1)}$ time. Since $E^{o(1)}=2^{o(\log E)}$,
the threshold argument with $\phi(E)=\log E$ proves~(ii).
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Selected running times excluded under
$\mathrm{FPT}\ne\mathrm{W[1]}$, suppressing $N^{O(1)}$.
Here $E=1/\eps$, $d=r+s$ and $\lambda>0$ is any fixed rational.
All rows may be relaxed unless stated otherwise.}\label{tab:lower}
\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llcl@{}}
\toprule
Measure & Regime & Excluded time & Result\\
\midrule
Either & Fixed $E$ & $2^{o(d)}$ & Thm.~\ref{thm:rowbarriers}(i)\\
Either & $E=\Theta(d^\lambda)$ & $2^{o(d\log d)}$ & Thm.~\ref{thm:rowbarriers}(ii)\\
Either & Variable $E$ & $f(d)E^{o(d)}$ & Thm.~\ref{thm:rowbarriers}(iii)\\
Additive & Fixed $E$ & $2^{o(d\log d)}$ & Thm.~\ref{thm:binary-additive}\\
\midrule
Either & One family exact, $E=4$, $n=r=s=1$ & $2^{o(t)}$ & Cor.~\ref{cor:width-accuracy}(i)\\
Either & Variable $E$, $r=s=1$, $t\le3$ & $E^{o(1)}$ & Cor.~\ref{cor:width-accuracy}(ii)\\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Consequences and gaps.}
For relative error the first two bounds of Table~\ref{tab:lower}
match Theorem~\ref{main:positive}(i) in the order of the exponent.
For exact block rows at fixed $r$ and $\eps=1/4$, the
$2^{O(t)}$ dependence in Theorem~\ref{main:positive}(ii) is likewise
tight in the order of the exponent by Corollary~\ref{cor:width-accuracy}(i).
This last reduction uses large integer values even with finite
bounds. It gives no corresponding bound for binary variables.
For additive error a large gap remains between the computable
parameter functions in Theorem~\ref{main:additive} and our lower bounds.

\section{Unrelated machines with few job types}\label{sec:scheduling}

Buchem et al.~\cite[Corollaries~15 and~16]{BRVW} give additive
approximation schemes for makespan and machine covering on identical
machines, with error $\eps$ times the largest processing time.
Jansen, Ohnesorge and Schumacher~\cite{JOS26} give additive EPTASs
on identical machines and additive schemes for uniformly related
machines with few speeds.

For unrelated machines, machine covering is equivalent to maximizing
the minimum utility of an agent, with machines as agents and jobs as
items. Nguyen and Elbassioni~\cite[Theorem~6, $p=-\infty$]{NE26}
give an FPTAS for this objective for each fixed number of item types.
Their formulation allows binary multiplicities for both items and
agents. We list machines explicitly. Our polynomial exponent is
independent of the number of job types, and our relative guarantee
comes with an additive bound for each machine, for both objectives.

There are $m\ge1$ explicitly listed machines and $t$ job types.
Type $j$ has binary-encoded multiplicity $N_j$ and rational processing
time $p_{ij}\ge0$ on machine $i$. Discard types of multiplicity zero.
A schedule gives counts $x_{ij}\in\Z_{\ge0}$ with $\sum_i x_{ij}=N_j$.
Jobs on each machine run consecutively. Write
\[
  C_i(x)=\sum_{j=1}^t p_{ij}x_{ij},\qquad
  P_i=\max_j p_{ij},\qquad
  T_{\max}^*=\min_x\max_i C_i(x),\qquad
  T_{\min}^*=\max_x\min_i C_i(x).
\]
The extrema range over schedules. With no jobs take $P_i=0$.
The first optimum is the minimum makespan and the second is the
maximum load attainable on the least loaded machine.

\begin{theorem}[Simultaneous guarantees]\label{thm:scheduling}
In time $f(t,1/\eps)N^{O(1)}$ we can compute schedules $x$ for
makespan and $y$ for machine covering such that for every $i$,
\begin{align*}
 C_i(x)&\le T_{\max}^*+\eps\min\{T_{\max}^*,P_i\},\\
 C_i(y)&\ge T_{\min}^*-\eps\min\{T_{\min}^*,P_i\}.
\end{align*}
Both schedules assign every job exactly once. For fixed $t$ these are
efficient polynomial-time approximation schemes with factors $1+\eps$
and $1-\eps$, respectively.
\end{theorem}
\begin{proof}
To test a threshold $T\ge0$, use one block per machine with
$0\le x_{ij}\le N_j$ and one local row comparing its load with $T$.
The common coupling matrix $I_t$ enforces all type counts exactly.

For makespan, if $p_{ij}>T$, fix $x_{ij}=0$ and zero out its coefficient.
No schedule feasible at $T$ uses that assignment. For covering, replace
$p_{ij}$ by $\min\{p_{ij},T\}$. A machine using a truncated entry
already reaches $T$ with one job. Both changes preserve exact feasibility
and bound every coefficient of row $i$ by $\min\{T,P_i\}$.

Run Theorem~\ref{main:additive}(ii) with zero costs. Failure excludes
exact feasibility at $T$. On success the actual makespan loads
satisfy $C_i\le T+\eps\min\{T,P_i\}$, or the actual covering
loads satisfy $C_i\ge T-\eps\min\{T,P_i\}$, since restoring the
truncated times only increases them. This reasoning includes $T=0$
and rows with $P_i=0$.

\paragraph{Finding the thresholds.}
Multiply the times by a common denominator of polynomial bit length.
Both optima are now integers in $[0,U]$ with
$U=\sum_j N_j\max_i p_{ij}$ in the scaled units. For makespan
start with a failed sentinel $l=-1$ and a successful test at $h=U$.
Keep a schedule from the successful endpoint. At the integer
midpoint of a gap larger than one, replace $h$ and the schedule on
success and replace $l$ on failure. Since failure implies
$l<T_{\max}^*$, at termination $h=l+1\le T_{\max}^*$.
For covering start with success at $l=0$ and the failed sentinel
$h=U+1$. Update $l$ and its schedule on success, and $h$ on failure.
Then $h>T_{\min}^*$ throughout, so $l=h-1\ge T_{\min}^*$ at the end.
The functions $T\mapsto T\pm\eps\min\{T,P_i\}$ are increasing,
which gives the two asserted guarantees after undoing the scaling.

This search uses only the implication from failure to exact
infeasibility. It needs no monotonicity of the algorithm's answers
in the gap between exact and relaxed feasibility. The $O(\log(2+U))$
tests and the output counts have polynomial bit complexity outside
the parameter factor. At no point do we list the individual copies
of a job type.
\end{proof}

\clearpage
\appendix

\section{Balanced partitions with exact averaging}\label{sec:haar}

We prove Lemma~\ref{lem:haar} using the partitions defined in
Section~\ref{sec:short-dp}. Recall that $K$ is a power of two,
$K\le(2q/\eta)^{16}$ and $0<\eta\le1/2$. For the proof let
\[
  \lambda_\ell=\lambda_0\,2^{-4\ell},\qquad
  \tau_\ell=\eta\,2^{-\ell-5}
  \qquad(\ell=0,1,\ldots),
\]
where $\lambda_0$ is the largest power of two at most $\eta^2/4096$.
The mesh $\lambda_\ell$ determines the rounding in one coordinate.
As soon as the accumulated error at this mesh reaches $\tau_\ell$,
we increase its precision index. The proof must bound the total of
these indices at \emph{every} node. For this purpose, we first
control the discrepancy throughout a sequence of pair reversals,
then choose a split along that sequence that works for both children.

\subsection{A bound for all intermediate splits}

Four-wise independence means that the joint
distribution of any at most four distinct signs is uniform. To construct
the required family on $p$ pairs, take a field with $2^b$ elements,
where $2^b$ is the smallest power of two at least $\max(2,p)$.
Evaluate every polynomial of degree at most three at $p$ distinct
points of the field and read one fixed binary coordinate of each
value as a sign. Polynomial interpolation gives the asserted independence.
This family has at most $2^{4b}$ elements. A field representation
can be found in time polynomial in $p+1$ by enumerating monic binary
polynomials of degree $b$ and testing divisibility by polynomials of
degree between one and $\lfloor b/2\rfloor$ until an irreducible one is found.

We need some freedom to choose when to stop reversing pairs. At the
end of the proof we shall stop at a position determined by the two
children together. For this reason we estimate the largest discrepancy
over the whole sequence of reversals. An estimate at one position
chosen in advance would be insufficient.

\begin{lemma}\label{lem:haar-path}
Fix one node with $h\ge2$ slots. Choose the initial signs uniformly
from this family and consider the resulting path of splits, including
the intermediate transfers. For each split $t$ let
$\Delta_j(t)=(A_{L,j}-A_{R,j})/2$. For any $\lambda>0$,
\[
 \mathbb E\max_t\min\{\lambda^2,\Delta_j(t)^2\}
 \le \frac{2^{13}}{h}\sum_{a\in\mathcal V_v}
              \min\{\lambda^2 h,a_j^2/h\}.
\]
\end{lemma}
\begin{proof}
If some $a_j\ge\lambda h$, the right side already dominates $\lambda^2$.
Assume therefore that all $a_j<\lambda h$. Write $w_i$ for the
difference between the two entries in coordinate $j$ of pair $i$
before its orientation is chosen. Let $\sigma_i$ be the initial signs and
$S_u=\sum_{i=1}^u\sigma_i w_i$, including $S_0=0$.
We claim that
\[
 \left(\mathbb E\max_{0\le u\le p}|S_u|^4\right)^{1/4}
      \le 16\left(\sum_{i=1}^p w_i^2\right)^{1/2}.
\]
For an interval $I$ of indices let $M_I$ be the maximum absolute
prefix sum starting at its first index, including the empty prefix,
and let $V_I=\sum_{i\in I}w_i^2$. We prove the claim for every interval
by induction on its length. It is immediate for an empty interval or
$V_I=0$. Otherwise choose the first pivot $k$ at which the cumulative
squared weights reach $V_I/2$. Both open sides $I_1,I_2$ have weight
at most $V_I/2$. If $S_{I_1}$ denotes the sum on $I_1$, then
\[
 M_I\le |S_{I_1}|+|w_k|+\max\{M_{I_1},M_{I_2}\}.
\]
In the fourth moment of $S_{I_1}$ all terms containing an index an
odd number of times vanish by four-wise independence. Hence
$\mathbb E |S_{I_1}|^4\le 3V_{I_1}^2$. The fourth power of the
maximum is at most the sum of the two fourth powers. Applying the
triangle inequality for the fourth-moment norm and induction gives
\[
 (\mathbb E M_I^4)^{1/4}
 \le (3^{1/4}+1+16\cdot 2^{-1/4})\sqrt{V_I}
 \le 16\sqrt{V_I}.
\]

After reversing exactly $u$ pairs we have $h\Delta_j=S_p-2S_u$.
During one reversal $h\Delta_j$ changes from its last ordinary value
by at most twice the sum of the two entries of that pair. Put
$J=\sum_{a\in\mathcal V_v}a_j^2$. Nonnegativity gives
$\sum_i w_i^2\le J$. Thus
\[
 h\max_t|\Delta_j(t)|\le 3\max_u|S_u|+2\sqrt{2J}.
\]
Squaring and taking expectations gives at most
$(18\cdot16^2+16)J<2^{13}J$ for the squared left side.
This proves the claim of the lemma.
\end{proof}

\subsection{Controlling the errors along a path}

We now prove Lemma~\ref{lem:haar}. At the root round each coordinate of
$A_{\mathrm{root}}$ to its nearest multiple of $\lambda_0$. At an internal
node with label $Y_v$, the desired half difference of the child labels
is $\Delta=(A_L-A_R)/2$. In each coordinate $j$ choose the nearest
multiple $b_j$ of $\lambda_{\ell_j}$ to $\Delta_j$, breaking ties
towards zero. Set
\[
        g_j=\Delta_j-b_j,\qquad
        Y_L=Y_v+b,\qquad Y_R=Y_v-b.
\]
Both child labels respect the current meshes. The true minus the stored
value changes by $+g_j$ in the left child and $-g_j$ in the right child.
Thus the arithmetic relation \eqref{eq:haar-mean} holds without
rounding at the merge. The rounding error $g_j$ is odd as a function of $\Delta_j$, and
$|g_j|\le\min\{\lambda_{\ell_j}/2,|\Delta_j|\}$.

For the proof keep an index $\ell_j$ and a partial error $D_j$.
Initially $\ell_j=0$ and $D_j=A_{{\mathrm{root}},j}-Y_{{\mathrm{root}},j}$.
Update $D_j$ to $D_j+g_j$ or $D_j-g_j$ in the two children.
As soon as its absolute value reaches $\tau_{\ell_j}$, increase
$\ell_j$ by one in that child and reset $D_j$ to zero.
Every old multiple remains a multiple of the finer mesh.

Resetting starts a new accounting of the error without changing the
label. The true error is the sum of the partial errors at all completed
indices just before their resets, plus the current partial error.
The contribution at each index $\ell$ is at most
$\tau_\ell+\lambda_\ell/2\le2\tau_\ell$,
including the step at which a reset occurs. The initial error at
the root is included in $D_j$ at index zero. Consequently
\[
         |A_{v,j}-Y_{v,j}|\le\sum_{\ell\ge0}2\tau_\ell=\eta/8 .
\]
It remains to show that we can choose the splits so that the total
precision and the sum of the absolute values of the labels remain bounded.

\subsection{Paying for changes in precision}

Suppose a coordinate repeatedly uses finer meshes as we descend the
tree. We want to count these changes before the label becomes too
expensive to store. The index $\ell_j$ counts changes already made.
The fraction $D_j^2/\tau_{\ell_j}^2$ measures how close we are to
the next one. For each node define the potential
\[
    P_v=\sum_{j=1}^q \left(\ell_j+
                \frac{D_j^2}{\tau_{\ell_j}^2}\right).
\]
A reset adds one to $\ell_j$ and replaces a fraction of at least one
by zero, so it cannot increase this potential. Before resetting, the two changes in $P_v$ are
$Q+B$ and $Q-B$, where
\[
 Q=\sum_{j=1}^q \frac{g_j^2}{\tau_{\ell_j}^2},
 \qquad
 B=\sum_{j=1}^q\frac{2D_j g_j}{\tau_{\ell_j}^2}.
\]
Indeed, expanding $(D_j\pm g_j)^2$ gives the same squared increment
but opposite linear terms in the two children.
The term $Q$ is nonnegative. We bound its sum along a path by a second potential.
Its definition is suggested by Lemma~\ref{lem:haar-path}. For a node
with $h$ slots we shall need the discrepancy bound for that value of $h$.
We include estimates for $s=h/2,h/4,\ldots,1$ as well, since these
are precisely the remaining numbers of slots on a path below the
node. For powers of two $s=1,2,4,\ldots$ and $x\ge0$ put
\[
 c_s(x)=\sum_{\ell\ge0}
       \frac{\min\{\lambda_\ell^2 s,x^2/s\}}{\tau_\ell^2},
 \qquad
 U_v=\frac{\alpha}{h}\sum_{a\in\mathcal V_v}
       \sum_{j=1}^q\sum_{s\le h} c_s(a_j),
 \qquad \alpha=2^{18}.
\]
Here and below sums over $s$ use only these powers of two. We record three
elementary estimates. First,
\[
 \sum_\ell \lambda_\ell/\tau_\ell^2\le1/3,\qquad
 \sum_\ell \lambda_\ell^2/\tau_\ell^2\le\eta^2/8192.
\]
For $x>0$ the terms with $s\le x/\lambda_\ell$ contribute at most
$2(x/\lambda_\ell)\lambda_\ell^2=2x\lambda_\ell$ to the sum of
the numerators at a fixed $\ell$. For larger $s$ the first term
is less than $x\lambda_\ell$ and each subsequent term is half the
previous one. Thus the sum is at most $4x\lambda_\ell$, also for
$x=0$. Consequently
\[
 \sum_s c_s(x)\le 2x,\qquad
 c_s(x)\le s\eta^2/8192,\qquad
 |c_s(x)-c_s(y)|\le |x-y|.
\]
For the last inequality, each numerator has slope bounded by
$2\lambda_\ell$ up to its constant part.

Put $T_v=(\alpha/h)\sum_{a\in\mathcal V_v}\sum_j c_h(a_j)$.
At an ordinary split $(U_L+U_R)/2=U_v-T_v$. Indeed, both children
have $h/2$ slots. After averaging, the factor in front of their
sums is $\alpha/h$, exactly as at $v$. The terms with $s=h$ are
the only ones that have disappeared. A transfer affects this
identity only at the one scalar entry that may have been divided into
two positive parts. Using $c_s(x)\le s\eta^2/8192$ on the two new parts
and $\sum_{s\le h/2}s<h$ gives
\[
      (U_L+U_R)/2\le U_v-T_v+128\eta^2.
\]
Bound the maximum of $Q$ by the sum of the coordinatewise maxima.
Lemma~\ref{lem:haar-path} with $\lambda=\lambda_{\ell_j}$ and the
bound on $|g_j|$ give
\[
  \mathbb E_{\mathrm{signs}}\max_t Q(t)
   \le \frac{2^{13}}{h}
     \sum_{a\in\mathcal V_v}\sum_j c_h(a_j)\le T_v.
\]
In this calculation the mesh index of every coordinate is fixed
at the parent before the split. Some path of transfers consequently has
$Q(t)\le T_v$ at every position. Fix such a path.

\newpage
\subsection{Choosing a split that works for both children}

To bound both children we also control the difference of their
potentials. Include $W_v=\|A_v\|_1$, which satisfies
$W_v=(W_L+W_R)/2$ by nonnegativity. Along our path consider
\[
       F(t)=B(t)+(U_L(t)-U_R(t)+W_L(t)-W_R(t))/2.
\]
The final ordinary split interchanges the sides of the initial split.
Since $g_j$ is odd in $\Delta_j$, the term $B$ changes sign too,
so $F$ ends at the negative of its starting value. One elementary
transfer affects just one coordinate $j$. Even if the nearest
multiple changes, the two possible errors differ by at most
$\lambda_{\ell_j}$. Thus $B$ changes by at most
$2\lambda_{\ell_j}/\tau_{\ell_j}\le\eta/64$, since
$|D_j|<\tau_{\ell_j}$. The change from $W_L,W_R$ is at most
$2\lambda_0/h$. Each of $U_L,U_R$ changes by at most
$2\alpha\lambda_0\log_2(h)/h$ by the Lipschitz bound on $c_s$.
Converting a slot vector into a fragment of the same size, or removing
a zero fragment, has no additional effect. Taking the first position
at which the sign changes, or an endpoint if its value is zero,
therefore gives
\[
             |F(t)|\le \eta/64 + 2^{21}(1+\log_2 h)/h.
\]

Write $\Phi_v=P_v+U_v+W_v$. The average of the two potentials
is at most $\Phi_v+128\eta^2$ and their half difference is $F(t)$,
before resets. The resets can only help. Thus each child $u$ has
\[
       \Phi_u\le\Phi_v+128\eta^2+\eta+
                         2^{21}(1+\log_2 h)/h.
\]
At the root, $P_{\mathrm{root}}\le q$, $W_{\mathrm{root}}\le4q$ and
$U_{\mathrm{root}}\le8\alpha q$. On a path the successive values of $h$
are distinct powers of two. Also $\eta\log_2 K\le48q$, since
$K\le(2q/\eta)^{16}$ and $\log_2(2q/\eta)\le 3q/\eta$.
Using $\sum_{k\ge1}(1+k)/2^k=3$ and $\eta\le1/2$ gives
\[
  \Phi_v\le (5+8\alpha)q+65\cdot48q+3\cdot 2^{21}
  \le 2^{25}q .
\]
This bounds both the sum of the indices and $W_v$.
Since $\|Y_v-A_v\|_\infty\le\eta/8$, it also gives
$\|Y_v\|_1\le 2^{26}q$. Proceeding recursively at both children proves
Lemma~\ref{lem:haar}. \hfill$\qedsymbol$

\clearpage
\section{Simultaneous interpolation of several integer solutions}
\label{sec:sim-interp}

We need to interpolate between a bounded number of solutions while
keeping designated blocks at a prescribed convex combination. An
ordinary interpolation need not be close to integral in any block.
Rounding all its coordinates independently can change the total by
an amount proportional to the number of blocks. We will control both
errors at once. We will also conserve, separately in each block, the
sum of the integer vectors over the different solutions. Consequently
the sum of their costs is preserved even if the costs are unrelated
between blocks.

Here is the statement. In a block we allow a real vector $u_i$ together
with $t$ linear forms $Y_i u_i$ that are required to be integral.
These include the case $Y_i=I_t$. The map $V_i$ gives the contribution
of this block to the aggregate equations. Neither map is required to
have small entries.

To see the role of interpolation, suppose we have two solutions
with the same aggregate vector. Replacing the first by the
average with weights $1-\beta,\beta$ and the second by the
average with weights $\beta,1-\beta$ preserves that vector
in both solutions. It also preserves the sum of their costs.
Take $0<\beta<1$. If the two solutions use different values in a given block,
each average can now be changed a little in the direction
of the difference without leaving the segment between them.
This is the reason for requiring a positive lower bound on
$\beta$. We will need this freedom to make corrections in a
few designated blocks. In the other blocks we allow more
general convex combinations so that we can also satisfy
the rounding requirements.

\begin{lemma}\label{lem:sim-interp}
Let $q,t,m,h$ be positive integers, $a$ a nonnegative integer and
$0<\tau,\nu<1$. There is a computable positive integer
$Q=Q(q,t,m,h,a,1/\tau,1/\nu)$ with the following property.
In each block $i$ we are given $q$ sample points $u_i^1,\ldots,u_i^q$
in $\R^{d_i}$, linear maps $Y_i:\R^{d_i}\to\R^t$ and
$V_i:\R^{d_i}\to\R^m$, a linear map $U_i:\R^t\to\R^h$ whose matrix entries have absolute value at most one, and
$z_i^j=Y_i u_i^j\in\Z^t$. Designate any set of at most $a$ blocks.
There are a number $\beta\in[1/Q,1/(2q)]$ with $Q\beta\in\Z$ and
points
\[
 x_i^j\in\operatorname{conv}\{u_i^1,\ldots,u_i^q\},
 \qquad y_i^j\in\Z^t
\]
such that, writing $\bar u_i^j=(1-q\beta)u_i^j+
\beta\sum_{b=1}^q u_i^b$, we have
\begin{align}
 x_i^j&=\bar u_i^j\quad\text{for designated blocks},
 &\qquad \sum_i V_i x_i^j&=\sum_i V_i\bar u_i^j,
                  \label{eq:si-images}\\
 \|Y_i x_i^j-y_i^j\|_\infty&\le\tau,
 &\left\|\sum_i U_i(Y_i x_i^j-y_i^j)\right\|_\infty&\le\nu,
                  \label{eq:si-errors}\\
 \sum_{j=1}^q x_i^j&=\sum_{j=1}^q u_i^j,
 & \sum_{j=1}^q y_i^j&=\sum_{j=1}^q z_i^j .
                  \label{eq:si-conserve}
\end{align}
\end{lemma}

The two estimates in~\eqref{eq:si-errors} have different
purposes. The first controls every block separately. The second
bounds the error in the sum of all contributions by $\nu$,
independently of the number of blocks. For example, with
$Y_i=U_i=I_t$, if the interpolated points of one output sum to
an integral vector, then so do their rounded points, with
exactly the same sum. Indeed the difference of the sums is an
integer vector with maximum norm less than one. In addition,
the last identity in~\eqref{eq:si-conserve} allows the cost
vector $c_i$ to depend on $i$. Multiplying that identity by
$c_i^T$ and adding over $i$ preserves the total cost of the $q$
outputs.

The algorithm uses $Q$ to choose a precision and to branch on
the residues of the protected column sums.
The proof of existence need not be executed on unknown solutions.
We first give two auxiliary facts, including the one that will
let us replace a large displacement by a choice between two short
intervals.

\subsection{Two auxiliary facts}

\paragraph{A norm estimate.}
For vectors $v_e$ in a space of dimension at most $p$ and positive
weights $b_e$, let $N(w)=\sum_e b_e|w(v_e)|$ on the linear functionals
on their span. Put $\lambda_e=\max_{N(w)\le1}|w(v_e)|$.
Then
\begin{equation}\label{eq:si-leverage}
                  \sum_e b_e\lambda_e\le p .
\end{equation}
Indeed, choose a basis of functionals from the closed unit ball that
maximizes the absolute determinant in any fixed coordinates. Every
member of the ball has coefficients of absolute value at most one
in that basis, by replacing a basis vector in the determinant.
Thus $\lambda_e$ is bounded by the sum of the absolute evaluations
of these basis functionals on $v_e$. Multiplying by $b_e$ and summing
proves the estimate. If the span is zero, use $\lambda_e=0$.

\paragraph{Several disjoint selections.}
We need $L$ sets of moves. A move has an origin $i$ and an index
$u\in\{1,\ldots,q-1\}$. Across all sets at most one move may be
selected from each origin. Some moves will be explicitly excluded
from selection.

For each selection we want to use approximately a fraction
$\gamma$ of the moves. The approximation has to meet two
requirements. The sum of certain bounded vectors $b'_e$ should
be accurate up to a small additive error. For other, possibly
unbounded vectors $v_e$, we need an upper bound on the sum of
the absolute values in \emph{every} direction. A single move
may account for nearly the entire sum in some direction. We
will exclude such moves and compensate for the missing mass
among moves whose bounded vectors are close to theirs.

\begin{lemma}\label{lem:si-select}
Let $p,L,q,M,f$ be positive integers, with $q,M\ge2$,
and let $E\ge1$ and $0<\chi<1$. Set $\theta=1/(32M)$.
Each move $e=(i,u)$ has a vector $b_e'\in[-E,E]^f$.
The set $F$ of eligible moves has additional vectors $v_e\in\R^p$.
There are computable constants $\omega>0$, $G\ge1$, $A>1$,
$0<\zeta<1$, depending only on the displayed parameters, with
the following property.

Group the origins by the cells of their ordered lists $(b_{iu}')_u$,
using $\lceil 2E/\omega\rceil$ equal intervals in each coordinate of
$[-E,E]$, with a fixed rule for boundaries. Write $n_g$ for the
number of origins in group $g$. There are at most $G$ groups.
Suppose
\begin{equation}\label{eq:si-small}
 \begin{gathered}
 0<\gamma\le 1/(16MqL),\qquad \gamma |F^{\mathrm{c}}|\le1,\\
 \operatorname{dist}(\gamma n_g,\Z)\le\zeta,\qquad
 \gamma n_g\le\zeta\ \text{or}\ \gamma n_g\ge A
 \end{gathered}
\end{equation}
for every group. The complement is taken in the set of all moves.
Then there are sets $S_1,\ldots,S_L\subseteq F$ satisfying the
restriction on origins and, for every $l$ and every linear functional $w$,
\begin{align}
 (1-1/M)\sum_{e\in S_l}|w(v_e)|
 &\le (1-\theta)\gamma\sum_{e\in F}|w(v_e)|,
                                      \label{eq:si-select-norm}\\
 \left\|\sum_{e\in S_l} b'_e-\gamma\sum_{e} b'_e\right\|_\infty
 &\le\chi .                           \label{eq:si-select-sum}
\end{align}
The last sum on the left includes the excluded moves.
\end{lemma}
\begin{proof}
Use $N(w)=\gamma\sum_{e\in F}|w(v_e)|$ and the corresponding
$\lambda_e$ from~\eqref{eq:si-leverage}. The unit sphere has a
$\theta$-net of at most $J=\lceil(1+2/\theta)^p\rceil$ elements.
Indeed take a maximal set of points of mutual distance greater than
$\theta$ and compare the volumes of disjoint balls of radius
$\theta/2$ with that of the enclosing ball of radius $1+\theta/2$.
In dimension zero use no net constraints.
Set
\[
 D=2(1+L(q-1))L(J+f),\qquad
 \delta=\theta/D,\qquad H_0=1+p/\delta .
\]
Do not select any eligible move with $\lambda_e>\delta$.
The total mass removed, including the originally excluded moves,
is at most $H_0$ when each move is given mass $\gamma$,
by~\eqref{eq:si-leverage} and~\eqref{eq:si-small}.
Choose $\omega$ so small that
$\omega(2H_0+1+D)\le\chi/2$.
Take $G=(1+\lceil2E/\omega\rceil)^{f(q-1)}$.
Choose $0<\zeta<1/2$ with $EqG\zeta\le\chi/2$, and choose $A>H_0+1$
so large that $(B+1)/(B-H_0)\le1+\theta$ for every $B\ge A$.
This order of choices is important. In particular $D$ is independent
of the number of groups. We also have $qG\zeta\le1$ since $E\ge1$
and $\chi<1$.

Let $k_g$ be the nearest integer to $\gamma n_g$. For each pair
$(g,u)$ distribute mass $k_g$ uniformly over the remaining moves
in that pair, taking zero masses if $k_g=0$.
Keep mass zero on all removed moves. For clarity, if $k_g>0$,
the assumptions imply $B=\gamma n_g\ge A$. The remaining moves
of the pair have total original mass at least $B-H_0>0$.
Thus their mass is multiplied by at most
$k_g/(B-H_0)\le(B+1)/(B-H_0)\le1+\theta$. In particular
every new mass $p_e$ is at most $(1+\theta)\gamma$. The sum
of $|p_e-\gamma|$ over all moves is at most $2H_0+qG\zeta$.
Indeed within a pair the change is at most twice the mass
removed plus the absolute change in the total. Subtracting a
representative of each cell therefore shows that
\[
 \left\|\sum_e(p_e-\gamma)b_e'\right\|_\infty
    \le EqG\zeta+\omega(2H_0+qG\zeta).
\]

Use one transportation table for each group with its origins as
rows, $(l,u)$ as columns, and one additional column for unused mass.
The row sums are one. The margin of each $(l,u)$ column is $k_g$.
Use $p_e$ for move $e$ in each selection $l$. This is feasible
since $L(q-1)(1+\theta)\gamma<1$. Keep both the originally excluded entries and those removed by the test $\lambda_e>\delta$ at zero.
Take a vertex preserving the margins and, for every $l$, the $f$
sums for $b_e'$ and the sums of $|w(v_e)|$ for the net functionals.
The latter sums are at most $1+\theta$ before rounding.

There are at most $D$ fractional entries. Indeed in each connected
component of the bipartite graph of fractional entries let $a'$ and
$b'$ be its numbers of row and column nodes and $e'$ its number
of edges. Every incident node has degree at least two by integrality
of the margins. The space of changes preserving margins has
dimension $d'=e'-a'-b'+1\ge1$, by the rank of the incidence
matrix of a connected graph. From $2a'\le e'$ we get
$e'\le2(d'+b'-1)\le2(1+L(q-1))d'$.
The sum of these dimensions is at most $L(J+f)$ by the vertex
property. This gives the bound.

Now delete the extra equations on the vector sums and fix
the integral entries. In the remaining transportation tables
we can round along cycles. Indeed every incident node in the
fractional graph has degree at least two, so a cycle exists as
long as there is a fractional entry. Increase and decrease its
entries alternately by the same amount until at least one entry
becomes integral. This preserves the margins. Repeating gives
an integral assignment. The unit row sums ensure disjointness
of the origins. In a column $(l,u)$ of a given group, subtract
one representative of the common cell from each $b'_e$. This
does not affect the change in the sum, since the column sum is
fixed. Each remaining coordinate has magnitude at most $\omega$.
Only the original fractional entries can have changed, each by
at most one. The error in any $b'_e$ sum is therefore at most
$D\omega$. Together
with the preceding display this proves~\eqref{eq:si-select-sum}.
Each net sum is at most $1+\theta+D\delta=1+2\theta$.
For a fixed selection the maximum $T$ of the same sum over the
unit ball satisfies $T\le1+2\theta+\theta T$ by approximation
with the net. Consequently
$(1-1/M)T\le(1-1/M)(1+2\theta)/(1-\theta)\le1-\theta$.
This proves~\eqref{eq:si-select-norm}.
\end{proof}

\subsection{Proof of simultaneous interpolation}
\begin{proof}[Proof of Lemma~\ref{lem:sim-interp}]
The case $q=1$ is immediate with $Q=2$. Assume $q\ge2$ and read
the indices of the $q$ samples cyclically. For every $i$ and
$1\le u<q$ introduce an index $e=(i,u)$ with origin $i$.
The integer and real displacements are the stacked vectors
\[
 d_e=(z_i^{j+u}-z_i^j)_{j=1}^q\in\Z^{qt},\qquad
 v_e^0=\big(V_i(u_i^{j+u}-u_i^j)\big)_{j=1}^q\in\R^{qm}.
\]
We will find $t_e\ge0$ of sum at most one at each origin. They give
\begin{equation}\label{eq:si-output}
 x_i^j=u_i^j+\sum_{u=1}^{q-1}t_{iu}(u_i^{j+u}-u_i^j).
\end{equation}
For each $i$ this is a mixture of permutations. Thus it preserves
the sum of the real vectors over $j$. For designated origins we
will take every $t_{iu}=\beta$. For the others we seek the same
aggregate changes as those coefficients would give.

We describe how we meet the two conditions before choosing
the constants. For most moves $e$ we will find a small positive
rational $\alpha_e$ such that $\alpha_e d_e$ is close to an
integer vector. We then choose a multiple of $\alpha_e$ close
to zero or to one for $t_e$. A few exceptional moves will have
arbitrary real coefficients. We use these to restore the
aggregate equations. To deal with the exceptional moves as
well, we repeat the construction $L$ times. The final $t_e$
will be a sum over a common interval of these repetitions.
We choose the interval by the pigeonhole principle, so that
also on the exceptional moves $t_e d_e$ is close to integral.
At any one origin we may use the alternative close to one at
most once in all repetitions. This explains the disjointness
requirement in Lemma~\ref{lem:si-select}.

\paragraph{Parameters and integer remainders.}
We specify the order of the choices since allowing the number of
large remainders to enter the first simultaneous approximation
would lead to a circular bound. Put
\[
 p=q(m+h),\qquad
 \xi=\min\{\tau,\nu/t,1/(2q)\},\]
\[
 \rho=\frac{\xi}{20(aq+2p+q+2)},\qquad
 L=\lceil1/\rho\rceil^{qt(aq+2p+1)} .
\]
The only purpose of $L$ is the final pigeonhole step for at most
$aq+2p+1$ indices. Set
\[
 \sigma=\frac1{16p},\qquad C=\lceil4p/\sigma\rceil,\qquad
 B=4C,\qquad R=2+qLB,\qquad
 \eta=\frac{\xi}{100R(p+q+1)} .
\]
Let $P=\lceil1/\eta\rceil^{qt(q-1)}$ and
$M=4R\,\operatorname{lcm}(1,\ldots,P)$. In each nondesignated
block simultaneously approximate the vectors $d_{iu}/M$ for all $u$.
There is an integer $1\le h_i\le P$ such that all coordinates of
$h_i d_{iu}/M$ are within $\eta$ of integers. Indeed, divide a unit
cube into boxes of side $1/\lceil1/\eta\rceil$ and take a difference
of two of the $P+1$ multiples with fractional parts in the same box.
Writing $\alpha_i=h_i/M$ and $\alpha_e=\alpha_i$, we obtain
\begin{equation}\label{eq:si-rem}
 d_e=\alpha_e^{-1}g_e+b_e,\qquad
 g_e,b_e\in\Z^{qt},\quad
 \alpha_e\|b_e\|_\infty\le\eta,\quad
 1/M\le\alpha_e\le1/(4R),\quad 1/\alpha_e\in\Z .
\end{equation}
All indices of the same origin have the same $\alpha_e$.
For later use observe that if $t_e/\alpha_e$ is integral and
$s_e\in\{0,1\}$, then
\[
 t_e d_e=\underbrace{(t_e/\alpha_e)g_e+s_e b_e}_{\text{integer vector}}
                       +(t_e-s_e)b_e .
\]
Thus we only need to control the last term. Its sum over all
moves could be large even when every individual term is small.
For this reason we add its images to the vectors used in the
selection lemma.
Let $b_e'$ be the concatenation of the $q$ images under $U_i$
of the $t$-dimensional parts of $b_e$. Consequently
$\alpha_e\|b_e'\|_\infty\le t\eta$. Set
\[
 f=qh,\qquad v_e=(v_e^0,b_e')\in\R^p,\qquad
 E=\max(1,\lceil tM\eta\rceil),\qquad \chi=\nu/(4L).
\]
Throughout the next three steps we use only moves of
nondesignated blocks. Apply the choice of constants and grouping
from Lemma~\ref{lem:si-select} with these data. In particular
$\theta=1/(32M)$.

\paragraph{Finding a suitable scale.}
For each move let $\lambda_e$ be the value in~\eqref{eq:si-leverage}
for the vectors $v_e$ with unit weights. Thus for every functional $w$
we have
\[
 \sum_e\lambda_e\le p,\qquad
 |w(v_e)|\le\lambda_e\sum_b|w(v_b)|.
\]
Set $\delta_0=\theta/(2pC)$. We choose $\gamma$ satisfying the
group and upper bounds in~\eqref{eq:si-small}, and additionally
\begin{equation}\label{eq:si-heavy}
 \gamma\left|\{e:\lambda_e>\delta_0\gamma\}\right|
       \le 1/(8M),\qquad \gamma p\le1/4 .
\end{equation}
The number of moves in the set on the left need not be bounded
independently of $\gamma$. It is their total mass we control.

Take integers
\[
 K=\lceil1/\zeta\rceil^G,\quad
 T_1\ge K\max(16MqL,4p),\quad T_2>\max(2,AK/\zeta),
 \qquad N_0>G+16MKp/\delta_0 .
\]
For $w_j=1/(T_1T_2^j)$, $0\le j\le N_0$, each group excludes
at most one index from the alternatives
$Kw_j n_g\le\zeta$ or $w_j n_g\ge A$. Also
\[
 \sum_{j=0}^{N_0} w_j
       \left|\{e:\lambda_e>\delta_0 w_j\}\right|
 \le\sum_e 2\lambda_e/\delta_0\le 2p/\delta_0 ,
\]
since the numbers smaller than $\lambda_e/\delta_0$ form a
geometric tail. At most $16MKp/\delta_0$ indices have a summand
greater than $1/(8MK)$. Choose an index passing both tests.
Simultaneous approximation of the numbers $w_j n_g$ over all
groups gives $1\le k\le K$ with each $kw_j n_g$ within $\zeta$
of an integer. Put $\gamma=kw_j$. The set of moves in
\eqref{eq:si-heavy} can only shrink when $w_j$ increases to
$\gamma$, so all the requirements hold. All possibilities have
common denominator
\begin{equation}\label{eq:si-Q}
 Q=T_1 T_2^{N_0}.
\end{equation}
All constants may be chosen by integer rounding and rational
arithmetic, taking the tolerances down to reciprocal integers
if necessary.

\paragraph{Reserving a few directions for exact corrections.}
Set
\[
 S_e=\min\{C\alpha_e,\ \theta\gamma/(2p\lambda_e)\},
\]
using $1/0=+\infty$. From the vectors $S_e v_e$ choose a basis
of their span of maximum absolute determinant in fixed coordinates.
Write $J$ for its index set. Thus $|J|\le p$ and every $S_e v_e$
has coefficients of magnitude at most one in this basis. Put
\[
 H=\{e\notin J:\lambda_e>\delta_0\gamma\},
 \qquad F=\{e\notin J:\lambda_e\le\delta_0\gamma\}.
\]
On $F$ we have $S_e=C\alpha_e$ since $\alpha_e\le1$.
By~\eqref{eq:si-heavy} the excluded moves $J\cup H$ have total
mass $\gamma |J\cup H|\le1$. These conventions include an empty basis.

We can choose scalars $a_e$ with
$(1-\theta)\gamma\le a_e\le(1+\theta)\gamma$ so that
\[
   \sum_e a_e v_e+\sum_{e\in J} S_e v_e=\gamma\sum_e v_e .
\]
Indeed, for every linear functional $w$,
\[
 \left|w\left(\sum_{e\in J}S_e v_e\right)\right|
 \le (\theta\gamma/2)\sum_e |w(v_e)|.
\]
The right side is at most the support function of the centrally
symmetric set $\{\sum_e z_e v_e:|z_e|\le\theta\gamma\}$.
Separation now proves the claim. Use the resulting amounts
$\theta_e=a_e+S_e$ for $e\in J$ and $q_e=a_e$ for $e\in F$.

For $e\in H$ replace $a_e$ by a vertex $h_e$ of
\[
  \sum_{e\in H}h_e v_e=\sum_{e\in H}a_e v_e,\qquad
  h_e\ge0,\qquad\sum_{e\in H}h_e/\alpha_e\le1/2.
\]
Feasibility follows from
$\sum_{e\in H}a_e/\alpha_e\le 2M\gamma |H|\le1/4$.
At most $p+1$ entries of this vertex are positive, by the rank
bound. Write $H'$ for these indices. In particular we have
\begin{equation}\label{eq:si-baseline}
 \sum_{e\in J}\theta_e v_e+\sum_{e\in H} h_e v_e+
 \sum_{e\in F}q_e v_e=\gamma\sum_e v_e .
\end{equation}

\paragraph{Constructing $L$ successive changes.}
Apply Lemma~\ref{lem:si-select} with the eligible set $F$ to obtain
sets $S_1,\ldots,S_L$. Here $S_l$ is a set of moves, while $S_e$ is the positive scalar reserved for move $e$.

In step $l$ we prescribe a short interval for every move in
$F$. A selected move receives a coefficient near one, all others
a coefficient near zero. We choose the endpoints so that each
is an integer multiple of $\alpha_e$. More precisely, for each
$1\le l\le L$ consider variables $t_e^l$ on $F$ and put
\[
 b_e^l=
 \begin{cases}
  1-R\alpha_e & \text{if }e\in S_l,\\
  0 & \text{otherwise}.
 \end{cases}
\]
We can impose
\begin{equation}\label{eq:si-step}
 b_e^l\le t_e^l\le b_e^l+\alpha_e,\qquad
 \sum_{e\in F}t_e^l v_e=\sum_{e\in F}q_e v_e .
\end{equation}
For any functional $w$, the minimum over these intervals is
at most
\[
 (1-1/M)\sum_{e\in S_l}|w(v_e)|
       -\sum_{e\in F}\alpha_e\max\{0,-w(v_e)\}
       \le \sum_{e\in F} q_e w(v_e).
\]
The last step follows from~\eqref{eq:si-select-norm} and
$2q_e\le\alpha_e$, since $(1-\theta)\gamma\le q_e\le 2\gamma$.
Indeed the coefficient of a positive evaluation is bounded by
$(1-\theta)\gamma\le q_e$. For a negative evaluation its
absolute value has coefficient at most
$(1-\theta)\gamma-\alpha_e\le-q_e$. This proves the assertion by separation.

Take a vertex of~\eqref{eq:si-step} and move its at most $p$
interior coordinates to their lower endpoints. Every resulting
$t_e^l$ on $F$ is an integer multiple of $\alpha_e$.
The resulting error has every coefficient of magnitude at most
$p/C$ in the basis on $J$, because $S_e=C\alpha_e$ on $F$.
For $e\in J$ start with $\theta_e$ and correct this error in the
basis by changing each $\theta_e$ by at most $(p/C)S_e$.
The resulting $t_e^l$ on $J$ are nonnegative and at most
$B\alpha_e$ by the choice of $C,B$.
To see the bound explicitly, each corrected coefficient is at
least $a_e+(1-p/C)S_e$ and at most
$2\gamma+(1+p/C)C\alpha_e\le B\alpha_e$, because
$2\gamma\le 1/M\le\alpha_e$ and $p<C$.
On $H$ set $t_e^l=h_e$ in every step. Thus for each step
\begin{equation}\label{eq:si-step-sum}
               \sum_e t_e^l v_e=\gamma\sum_e v_e .
\end{equation}
For designated origins, which were omitted from this equation,
set $t_e^l=\gamma$.

The sum of all the $t_e^l$ at one origin over all steps and shifts
is at most one. In fact at most one index of this origin is selected
in any of the sets, counting all steps together. Its coefficient in
that step is at most $1-(R-1)\alpha_i$. The sum of the other
coefficients is at most $qLB\alpha_i$. Without a selected index
the latter bound suffices by~\eqref{eq:si-rem}. For designated
origins the bound follows from~\eqref{eq:si-small}, since $(q-1)L\gamma\le 1/(16M)$.

\paragraph{Selecting a consecutive interval of steps.}
The exceptional indices are the designated indices and those in
$J\cup H'$, at most $aq+2p+1$ in all.
For $0\le b\le L$ take the fractional parts of the concatenation
of $\sum_{l=1}^b t_e^l d_e$ on these indices. Two of the $L+1$
points lie in the same box of side $1/\lceil1/\rho\rceil$.
Subtract the earlier partial sum from the later one. This gives
a nonempty interval $I$ of $k$ successive steps such that
\[
 t_e=\sum_{l\in I}t_e^l,\qquad
 \operatorname{dist}_\infty(t_e d_e,\Z^{qt})\le\rho
                         \quad\text{on exceptional indices}.
\]
Put $\beta=k\gamma$. This gives the range and denominator in the
lemma. Equation~\eqref{eq:si-output} defines points in the required
convex hulls. Equation~\eqref{eq:si-step-sum} gives
\eqref{eq:si-images}.

\paragraph{Bounding both rounding errors.}
On each exceptional index choose an integer vector $r_e$ within
$\rho$ of $t_e d_e$. On a nonexceptional index let $s_e$ be the
indicator of membership in some $S_l$ with $l\in I$. Take
\[
                   r_e=(t_e/\alpha_e)g_e+s_e b_e .
\]
This is integral and
$t_e d_e-r_e=(t_e-s_e)b_e$. If selected, then
$1-R\alpha_e\le t_e\le1$. If unselected, then $t_e\le L\alpha_e$.
Thus every individual error has norm at most $\max(\rho,R\eta)$.
For each $i$ take $(y_i^j)_j=(z_i^j)_j+\sum_{u=1}^{q-1}r_{iu}$.
These integer vectors have individual errors at most
$q\max(\rho,R\eta)\le\min(\tau,1/(2q))$. By
\eqref{eq:si-output} their sum over $j$ differs from the original
integer sum by norm less than one, hence agrees with it exactly.

To bound the aggregate error use the $b_e'$ coordinates in
\eqref{eq:si-step-sum}. On nondesignated origins,
\[
 \left\|\sum_e(t_e-s_e)b'_e\right\|_\infty
 =\left\|\sum_{l\in I}\left(\gamma\sum_e b'_e
                   -\sum_{e\in S_l} b'_e\right)\right\|_\infty
 \le L\chi ,
\]
where $s_e=0$ on $J\cup H'$ and the last bound follows from
\eqref{eq:si-select-sum}. To pass to the actual rounding
errors, omit the terms $t_e b'_e$ on $J\cup H'$ and add the actual
images of the errors at all exceptional indices, including the
designated ones. As the entries of $U_i$ have magnitude at most one,
the resulting norm is bounded by
\[
 L\chi +(2p+1)LBt\eta+(aq+2p+1)t\rho\le\nu .
\]
This proves~\eqref{eq:si-errors} and~\eqref{eq:si-conserve}.
\end{proof}

\section*{AI Disclosure}
The authors used ChatGPT Astra to obtain the results and to draft the paper.

\clearpage
\begingroup
\small
\raggedright
\setlength{\emergencystretch}{3em}
\bibliographystyle{plainurl}
\bibliography{references}
\endgroup
\end{document}